\documentclass[aps,reprint,amsmath,amssymb,nofootinbib,floatfix]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{lmodern,graphicx,booktabs,xcolor,amsthm,microtype}
\definecolor{sea}{HTML}{00685F}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={What Does It Mean for a Quantum Particle to Escape?},pdfsubject={Quantum propagation at prescribed times.}}
\newtheorem{theorem}{Theorem}

\newtheorem*{fullcurrent}{Theorem~\ref{thm:current}}
\newtheorem*{fullline}{Theorem~\ref{thm:line}}
\newtheorem*{fullchains}{Theorem~\ref{thm:chains}}
\newtheorem*{fullannulus}{Theorem~\ref{thm:annulus}}
\newtheorem*{fullplanar}{Theorem~\ref{thm:planar}}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ac}{\mathrm{ac}}
\newcommand{\sing}{\mathrm{s}}
\newcommand{\one}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\KK}{\mathcal K}
\newcommand{\A}{\mathcal A}
\newcommand{\LL}{\mathcal L}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Mbar}{\overline M_2}
\newcommand{\Fbar}{\overline F}
\newcommand{\Sbar}{\overline S}
\newcommand{\hs}[1]{\left\|#1\right\|_{\rm HS}}
\newcommand{\av}{\mathcal A}
\newcommand{\deficit}{\mathcal D}
\DeclareMathOperator{\Dom}{Dom}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}

\allowdisplaybreaks[1]
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\weakbound}{\lesssim_{\!*}}
\newcommand{\standdev}{\operatorname{sd}}
\begin{document}
% All references are supplied inline, so no external BibTeX database is needed.
\makeatletter
\let\auto@bib@innerbib\@empty
\let\auto@bib\@empty
\let\write@bibliographystyle\@empty
\makeatother

\title{What Does It Mean for a Quantum Particle to Escape?}

\author{Bruce A. Bassett}

\affiliation{Wits MIND Institute and School of Computer Science and Applied Mathematics, University of the Witwatersrand, Johannesburg, South Africa}
\affiliation{School for Data Science and Computational Thinking, University of Stellenbosch, South Africa}
\affiliation{Capitec, Technopark, Stellenbosch, South Africa}

\date{\today}

\begin{abstract}
A quantum wave packet can travel without spreading. It can also exhibit a linearly growing mean-square displacement while every particle remains confined. How, then, should we characterise quantum transport? We prove five theorems by tracking the probability beyond an expanding boundary. (1) Disorder decides ballistic escape: on the line, an absolutely continuous wave packet in a bounded real potential escapes every interval that expands sublinearly about the origin. (2) In the Anderson model, by contrast, nondegenerate i.i.d.\ disorder of any fixed nonzero strength, however weak, almost surely eliminates ballistic escape in every dimension, so the zero-disorder limit is singular. The current then has no conserved component, which answers a question posed by Klein and M\"uller in 2008. (3) Diffusive escape survives: for $d\ge3$ and sufficiently weak uniform disorder of fixed strength $\lambda>0$, a positive fraction of the disorder-averaged probability lies at distances of order $\sqrt{t}/\lambda$ at every time $t\ge41\lambda^{-8}$, with no time averaging and no upper time cutoff. (4) A linear mean-square displacement does not by itself imply such escape. In a stationary ensemble of finite chains every particle stays confined, yet the ensemble mean square grows linearly, and a vanishing fraction of detections carries the entire linear term. A Fermi sea on these chains has a positive linear-response conductivity, while its long-time average current vanishes at every fixed nonzero electric field. (5) In a single disordered crystal the mean square displacement can be trusted. On the square lattice with Gaussian disorder, the rescaled position law of almost every sample, together with its full second moment, converges to that of a Gaussian mixture, uniformly over a growing weak-disorder time window. A vanishing fraction of detections can then carry only a vanishing share of the mean square, even at a time chosen after inspecting the sample. The nearest $99\%$ of detections carry an asymptotically vanishing share of the mean square on the chains, but about $93.25\%$ of it in the plane.
\end{abstract}
\maketitle
\hyphenation{lim-its}
\setlength{\dbltextfloatsep}{11pt plus 2pt minus 2pt}
\setlength{\textfloatsep}{11pt plus 2pt minus 2pt}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{\abovedisplayskip}
\setlength{\abovedisplayshortskip}{\abovedisplayskip}
\setlength{\belowdisplayshortskip}{\abovedisplayskip}

\section{Introduction}
\label{sec:intro}

When we say that a quantum particle moves ballistically, diffuses or is
localized, we are making a claim about where it will be found. The
quantities normally used to certify that claim are of a different kind:
the spectral type of the Hamiltonian, the growth of the mean-square
displacement, and the linear-response conductivity. None of them is a
statement about where particles are detected, and, as we show, each can
point the wrong way. We therefore pose the operational question
directly. Launch a particle at one site and measure its position once at
time $t$. How fast can a boundary $r(t)$ grow while a nonvanishing
fraction of detections still lies beyond it?

The question sits at the centre of the physics of disorder. Anderson
showed that static disorder can halt quantum diffusion~\cite{Anderson,AndersonLecture},
Mott described the mobility edge separating localised and extended states~\cite{MottLecture},
and scaling theory predicts a diffusive metal at weak disorder only in
three dimensions and higher~\cite{Scaling,LeeRama,EversMirlin}.
Experiments now watch waves spread in real
space~\cite{Schwartz,Billy,Roati,Kondov,ColdAtoms,Semeghini,Chabe},
and diffusion is usually read from the linear growth of a cloud's squared
width~\cite{ColdAtoms,Zhong,SNG}. On the
mathematical side, Simon's Problems~1 and~3~\cite{SimonProblems} ask for
absolutely continuous spectrum and for linear growth of the mean-square
displacement. The first has been established for weak uniform disorder in
$d\ge3$~\cite{OAI,Xu}, but spectral type carries no
length scale: absolutely continuous spectrum is compatible even with
subdiffusion~\cite{BSB}. Rigorous diffusion is
known only in joint weak-disorder scaling
limits~\cite{ESY,Hernandez,EK,Margarint} or
after time averaging~\cite{BDH}. The mean-square displacement has its
own weakness. It is governed by the tail of the position distribution, so
rare distant detections can dominate it, as in classical transport
through disordered media~\cite{Bouchaud,Barkai,Lapeyre}
and in Brownian yet non-Gaussian
diffusion~\cite{Wang,Chubynsky,Chechkin}.

\begin{figure*}[t]
\centering
\includegraphics[width=.985\textwidth]{figure1.pdf}
\caption{\textbf{Probability and its contribution to the mean square.} At distance $\ell$, teal gives $p_t(\ell)$ and orange gives $\ell^2p_t(\ell)/M_2(t)$ on a common clipped logarithmic scale. Time increases upwards. Percentages give the totals beyond 64 sites at $t=128$. Dashed curves mark $\sqrt{32t}$. (a) Free line. (b) One binary Anderson sample, $\lambda=0.70$. (c) Clean finite chains, averaged before normalisation. (d) Symmetric random walk with the same asymptotic mean-square slope as (c). See Appendix~\ref{sec:figure}.\label{fig:two}}
\end{figure*}

To answer the question we study the Anderson model on $\mathbb{Z}^d$,
\begin{equation}
  \mathrm{i}\,\partial_t\psi_t(x) = (H_\lambda\psi_t)(x)
  = \sum_{|y-x|=1}\psi_t(y) + \lambda\,\omega_x\,\psi_t(x),
  \label{eq:model-anderson}
\end{equation}
with static i.i.d.\ real $\omega_x$ and $\hbar$, lattice spacing and
hopping set to one, together with related models. Unless stated otherwise
$\psi_0=\delta_0$. We measure its position once, at time $t$, obtaining a random outcome
$X_t$ distributed according to the Born rule,
$\Pr(X_t=x)=|\psi_t(x)|^2$. $R_t=|X_t|$ has
moments $M_j(t)$, and a bar denotes the disorder average. The exterior
probability~\cite{DT} is
\begin{equation}
  F_t(r) = \sum_{|x|>r}|\psi_t(x)|^2, \qquad
  \overline{F}_t(r) = \mathbb{E}_\omega F_t(r).
  \label{eq:exterior}
\end{equation}
Ketzmerick \emph{et al.}~\cite{KKKG97} followed the radius enclosing a
fixed fraction of the wave packet. Guarneri and Schulz-Baldes~\cite{GSB99}
studied the analogous cutoff for a time-averaged distribution.
Killip, Kiselev and Last~\cite{KKL03} bounded from below the exponentially
time-averaged probability inside a growing box.
Here we prescribe the radius and ask how much probability lies outside
it at every sufficiently late time.
We say the particle escapes on the scale $r(t)$ if
$\liminf_{t\to\infty}F_t(r(t))>0$. The scale $r=vt$ is ballistic and
$r=a\sqrt{t}$ diffusive. The criterion uses no time average and assigns
no trajectory between measurements.

For Eq.~\eqref{eq:model-anderson} in $d\ge3$, two concurrent preprints
extend the diffusion results cited above. Fu and Wang~\cite{FW} treat
Gaussian disorder at polynomial times. A very recent preprint by Goel~\cite{Goel} reports a
diffusion limit for an energy-filtered launch without an upper time
cutoff and a transport bound at fixed weak uniform disorder.
We discuss both in Sec.~\ref{sec:mainIV}.

Use $\sqrt t$ as the vertical axis in Fig.~\ref{fig:two} and the dashed
curves become straight lines. On a line, plot position $x$ against
a strictly increasing scale $\tau=L(t)>0$ for $t>0$. The two boundaries
$x=\pm qL(t)$, $q>0$, are the rays of a cone. In light-cone coordinates
\[
 x^- = q\tau-x,\qquad x^+ = q\tau+x,
\]
the rays lie along the two axes. A detection lies outside precisely when one
coordinate is negative. For $L(t)=t$, $q$ is the speed we choose for
the boundary. The cone imposes no speed limit on the particle.

Figure~\ref{fig:comoving} illustrates three equivalent
representations of the same escape criterion.
\begin{figure}[t]
\centering
\begingroup
\setlength{\unitlength}{.00396\columnwidth}
\definecolor{cut}{HTML}{00776E}
\definecolor{event}{HTML}{BC470C}
\definecolor{axes}{HTML}{526374}
\newcommand{\plotaxes}[4]{%
  {\color{axes}\linethickness{.36pt}%
   \put(0,-25){\line(0,1){51}}\put(0,0){\line(1,0){64}}%
   \put(#3,-1.8){\line(0,1){3.6}}\put(56,-1.8){\line(0,1){3.6}}}%
  \put(0,31){\makebox(0,0){$#1$}}\put(70,0){\makebox(0,0){$#2$}}%
  \put(#3,-6.6){\makebox(0,0){\scriptsize $1$}}%
  \put(56,-6.6){\makebox(0,0){\scriptsize $#4$}}}
\newcommand{\hitpoint}[2]{\put(#1,#2){\color{event}\circle*{4.3}}}
\newcommand{\cutline}{\color{cut}\linethickness{.94pt}}
\footnotesize
\begin{picture}(250,64)(0,-26)
 \put(7,0){\begin{picture}(0,0)
   \plotaxes{x}{t}{14}{4}
   {\cutline\qbezier(0,0)(0,11.137)(63,22.274)%
    \qbezier(0,0)(0,-11.137)(63,-22.274)}
   \hitpoint{14}{14}\hitpoint{56}{14}
 \end{picture}}
 \put(89,0){\begin{picture}(0,0)
   \plotaxes{x}{\sqrt t}{28}{2}
   {\cutline\qbezier(0,0)(31.5,11.8125)(63,23.625)%
    \qbezier(0,0)(31.5,-11.8125)(63,-23.625)}
   \put(23,23){\makebox(0,0){\scriptsize\color{cut}$x^-=0$}}
   \put(23,-23){\makebox(0,0){\scriptsize\color{cut}$x^+=0$}}
   \hitpoint{28}{14}\hitpoint{56}{14}
 \end{picture}}
 \put(174,0){\begin{picture}(0,0)
   \plotaxes{x/\sqrt t}{t}{14}{4}
   {\cutline\put(0,15){\line(1,0){63}}\put(0,-15){\line(1,0){63}}}
   \put(70,15){\makebox(0,0){\scriptsize $3$}}
   \put(70,-15){\makebox(0,0){\scriptsize $-3$}}
   \hitpoint{14}{20}\hitpoint{56}{10}
 \end{picture}}
\end{picture}
\endgroup

\caption{\label{fig:comoving}
\textbf{Three coordinate systems for measuring diffusive escape.}
The boundary $|x|=3\sqrt{t}$ appears as a parabola in
physical time (left), a straight-sided cone in rescaled
time (centre), and two stationary boundaries in comoving
coordinates (right). The orange dots represent detections
at $x=4$ in independent measurements at $t=1$ and $t=4$.
The first lies outside the boundary and the second inside.
Dividing $x$ by $\sqrt{t}$ fixes the boundaries at $\pm3$.
}
\end{figure}

In any dimension we can use the \emph{comoving radius}
\[
 \xi_t=\frac{R_t}{L(t)},\qquad \Pr(\xi_t>q)=F_t\big(qL(t)\big).
\]
The shell $aL(t)<R_t\le A L(t)$ is now a fixed interval
$a<\xi_t\le A$. How much probability stays in this interval at
every late time?

We also ask how much of the mean square survives if we discard
the most distant fraction $\varepsilon$ of detections, keeping the
other weights unchanged (Sec.~\ref{sec:close}). If a fraction
$p>\varepsilon$ lies beyond radius $S$, at least
$(p-\varepsilon)S^2$ survives.
Figures~\ref{fig:two} and~\ref{fig:rare} illustrate why this matters.

\begin{figure*}[t]
\centering
\includegraphics[width=.977\textwidth]{figure2.pdf}
\caption{\textbf{Equal slopes, different tails.} (a) Mean-square displacement for Fig.~\ref{fig:two}(c,d). The walk has total jump rate $c=168\zeta(3)/\pi^5$. (b) At $t=128$, $0.3156\%$ of chain detections lie beyond 64 sites. (c) Discarding the farthest $0.3156\%$ removes $84.55\%$ of the chain mean square and $3.35\%$ of the walk's. The cut splits the weight at 27 sites for the walk. Retained weights are unchanged.\label{fig:rare}}
\end{figure*}

We obtain five results, summarised in Table~\ref{tab:results}.
We begin with a boundary moving at constant speed.

\noindent\textbf{Theorem~\ref{thm:line}.} On a line with a bounded real potential, an absolutely continuous packet escapes every sublinearly expanding interval centred at the origin. More generally, if the absolutely continuous weight is $\alpha$, the lower limit of the exterior probability is at least $\alpha$. On the natural moment domains this answers Open Question~4 of Ref.~\cite{DMY} for these scalar models in the sense of ballistic norm growth.

\noindent\textbf{Theorem~\ref{thm:current}.} In the Anderson model in any dimension, independent site potentials drawn from any common nondegenerate law rule out ballistic escape almost surely at any fixed nonzero disorder strength. No localisation is assumed. The zero-disorder limit is singular, and the conserved part of the current vanishes, answering a question of Klein and M\"uller~\cite{KM}.

\noindent\textbf{Theorem~\ref{thm:annulus}.} How far can the packet still travel? In $d\ge3$ at fixed, sufficiently weak uniform disorder, a positive fraction $p$ of the disorder-averaged probability lies in a shell of radii proportional to $\sqrt t/\lambda$ at every $t\ge41\lambda^{-8}$. There is no time average or upper time cutoff. Two independent launches from the same site in the same crystal can also give detections separated by a distance of this order (Corollary~\ref{cor:centre}).

A positive fraction of detections at distances of order $\sqrt t$ contributes at least linearly to the mean-square displacement. \emph{Does the converse hold?}

\noindent\textbf{Theorem~\ref{thm:chains}.} In a stationary ensemble of finite chains, every particle remains confined to its own chain, yet the ensemble-averaged mean-square displacement grows as $ct$, with $c=168\zeta(3)/\pi^5$. A vanishing fraction of detections carries the entire linear term. Discarding the most distant $1\%$ eliminates it. A Fermi sea on the same chains has positive linear-response conductivity $c/8$, yet the long-time average current vanishes at every fixed nonzero field (Proposition~\ref{prop:field}).

\noindent\textbf{Theorem~\ref{thm:planar}.} How much of the mean square do the farthest $1\%$ carry in a single crystal? On the square lattice with Gaussian disorder the limiting share is about $6.75\%$ in a growing weak-disorder time window. We prove convergence of both the rescaled position law and its second moment in almost every sample. Even if we choose the time and the fraction to discard after seeing the sample, a vanishing fraction can carry only a vanishing share.

Spectral type, moment growth and escape are thus distinct, and the order of limits (disorder versus time, field versus time) changes the answer. The same images of an expanding cloud that give its width also give the fraction outside a chosen radius and the contribution of the nearest $99\%$. For the Anderson model in $d\ge3$ at fixed weak disorder, controlling the contribution of the most distant detections to the full mean-square displacement remains the obstacle to Simon's Problem~3.

Sections~\ref{sec:ballistic}--\ref{sec:mainV} present the five theorems in order. Section~\ref{sec:close} compares them under a common cut. The appendices give the full statements and proofs, the scope of the formal verification and the numerical methods.

\begin{table*}[t]
\caption{\label{tab:results}Five questions about escape. Theorems~\ref{thm:line}--\ref{thm:planar} appear in Secs.~\ref{sec:ballistic}--\ref{sec:mainV}, respectively. The disorder strength stays fixed in Theorems~\ref{thm:current} and~\ref{thm:annulus} and tends to zero in Theorem~\ref{thm:planar}.}
\centering
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}p{.147\textwidth}p{.225\textwidth}p{.302\textwidth}p{.256\textwidth}@{}}
\toprule
\textbf{Question} & \textbf{System and dimension} & \textbf{Main result} & \textbf{Physical significance} \\
\midrule
\raggedright When is escape ballistic? (Theorem~\ref{thm:line}) &
\raggedright Scalar Schr\"odinger operator on $\Z$ or $\R$ with bounded real potential. &
\raggedright An absolutely continuous packet escapes every interval $[-r(t),r(t)]$ with $r(t)=o(|t|)$. &
\raggedright Nonzero absolutely continuous weight forces a positive fraction beyond some fixed speed. \tabularnewline[4pt]
\raggedright What destroys ballistic escape? (Theorem~\ref{thm:current}) &
\raggedright Anderson model in any dimension, nondegenerate i.i.d.\ site law, fixed $\lambda\ne0$. &
\raggedright Almost surely, $F_t(vt)\to0$ for every $v>0$. The conserved part of the current is zero. &
\raggedright Arbitrarily weak disorder rules out ballistic escape even without assuming localisation. \tabularnewline[4pt]
\raggedright How far does the packet spread? (Theorem~\ref{thm:annulus}) &
\raggedright Anderson model, $d\ge3$, uniform sites on $[-1,1]$, sufficiently small fixed $\lambda>0$. &
\raggedright For $s=\sqrt t/\lambda$, $\Fbar_t(as)-\Fbar_t(As)\ge p$ with fixed $0<a<A$ and $p>0$ for all $t\ge41\lambda^{-8}$. &
\raggedright For some $b>0$, even the best ball of radius $bs$ in each sample misses a positive fraction on average (Corollary~\ref{cor:centre}). \tabularnewline[4pt]
\raggedright Can confinement mimic diffusion? (Theorem~\ref{thm:chains}) &
\raggedright Stationary ensemble of finite chains with length law $\propto n^{-3}$ (Sec.~\ref{sec:experiment}). &
\raggedright Every site launch stays confined, yet $\Mbar(t)\sim ct$. Rare long chains carry the linear term. &
\raggedright Removing the farthest $1\%$ of detections eliminates the linear term. Even a positive linear response is possible (Proposition~\ref{prop:field}). \tabularnewline[4pt]
\raggedright What survives the same test? (Theorem~\ref{thm:planar}) &
\raggedright Square lattice with Gaussian disorder, $g\downarrow0$, $g^2T\to\infty$, $T\le g^{-2-\gamma}$, $0<\gamma<2/5$. &
\raggedright In almost every sample the rescaled law and its second moment converge uniformly in time to those of a Gaussian mixture. &
\raggedright The nearest $99\%$ retain about $93.25\%$ of the mean square in the limit. A vanishing fraction carries a vanishing share. \tabularnewline
\bottomrule
\end{tabular}
\end{table*}

\section{When is escape ballistic?}\label{sec:ballistic}
An absolutely continuous packet on a lattice leaves every fixed ball. Each amplitude tends to zero by the Riemann--Lebesgue lemma. Could the packet still spread so slowly that the probability beyond $v|t|$ tends to zero for \emph{every} speed $v>0$?

On a scalar line the answer is no. For a bounded real potential $U$, the discrete and continuum Schr\"odinger equations are, respectively,
\begin{align*}
 \ii\,\partial_t\psi_t(j)&=\psi_t(j-1)+\psi_t(j+1)+U(j)\psi_t(j),\\
 \ii\,\partial_t\psi_t(x)&=-\partial_x^2\psi_t(x)+U(x)\psi_t(x),
\end{align*}
where $j\in\Z$ and $x\in\R$. We use the unitary evolution for arbitrary normalised initial states and the differential equations on the operator domains. Let $P_{\ac}$ denote the absolutely continuous spectral projection.

\begin{theorem}[Escape on a line]\label{thm:line}
\label{overview:line-legacy-II}
For either model and every normalised initial state,
\begin{equation}
 \liminf_{|t|\to\infty}\Pr(R_t>r(t))\ge\|P_{\ac}\psi_0\|^2
 \quad\text{if }0\le r(t)=o(|t|).
\end{equation}
\end{theorem}
In the coordinate $\xi_t=R_t/|t|$, the interval shrinks to the origin. For a purely absolutely continuous packet, the probability in every such interval tends to zero.

This holds even for $r(t)=|t|/\log(2+|t|)$. A diagonal argument gives a fixed positive speed with a positive exterior fraction whenever $P_{\ac}\psi_0\ne0$. On the natural moment domains this answers Open Question 4 of Damanik, Malinovitch and Young~\cite{DMY} for these scalar models in the sense of ballistic norm growth.

The bounds of Guarneri, Combes and Last already give quadratic growth of the time-averaged second moment here~\cite{G89,G93,C93,Last,DMY}. Special classes admit unaveraged ballistic exponents~\cite{ZZ}. Under a positive commutator estimate and suitable regularity assumptions, Hunziker, Sigal and Soffer~\cite{HSS99} proved that for suitably prepared states the probability inside a ball growing at a fixed positive speed tends to zero. Here a late return would have to defeat a simple restriction on a local measurement. On a discrete half-line, tests supported in the first $n$ sites become polynomials of degree below $n$ in energy. Even a test chosen after $t$ is known cannot follow the oscillations of $\e^{-\ii tE}$ if $n=o(|t|)$. Clipping the polynomial controls its variation, and a Taylor approximation gives a continuum version. We restore the line by scattering theory in Appendix~\ref{sec:line}. Higher-dimensional operators with absolutely continuous spectra can have subdiffusive transport~\cite{BSB}.

On a line the spectral hypothesis therefore has a direct consequence for a position measurement. What happens to the fast part of the packet if we introduce independent randomness at each site?

\section{What destroys ballistic escape?}\label{sec:main1}
\subsection{A singular limit}
Release the particle in a clean cubic crystal. At late times it outruns a sphere expanding at half a lattice spacing per unit time with probability above $99.5\%$. What if we change every site energy by an amount too small to resolve during the experiment?

\begin{theorem}[Loss of ballistic escape]\label{thm:current}
\label{overview:current-legacy-I}
In any dimension, fix $\lambda\ne0$ and let the i.i.d.\ site law have at least two points in its support. Then, as $t\to+\infty$,
\begin{equation}\label{eq:fast}
 F_t(vt)\longrightarrow0 \quad\text{almost surely for every }v>0 .
\end{equation}
\end{theorem}
This holds on one full-probability event for all unit initial states. For each fixed initial state the disorder-averaged exterior probability also tends to zero. The event and the waiting time can depend on the coupling.

\begin{figure*}[t]
\centering
\includegraphics[width=.978\textwidth]{figure3.pdf}
\caption{\label{fig:escape}\textbf{A finite observation window.} (a),(b) Probability per site after a central launch on a line, with clean hopping and with a single static binary potential. Dashed lines mark $|x|=t$. (c) The exterior probability at integer times for three amplitudes of the same sign pattern. At $t=64$ it is $0.6631$, $0.1646$ and $0.000475$, respectively. A finite record alone cannot determine the long-time limit. Panels show one-dimensional illustrations of Theorem~\ref{thm:current}.}
\end{figure*}

For a site launch, each axis carries an independent free quantum walk~\cite{Konno}. With unit hopping the limiting velocity has components $-2\sin k_j$, with independent uniform $k_j$ on $[-\pi,\pi]$. For $0<v<2$ the ball of speed $v$ is contained in a cube, giving
\begin{equation}
 \lim_{t\to\infty}\Pr_0(R_t\le vt)
 \le \left[\frac{2}{\pi}\arcsin(v/2)\right]^d .
\end{equation}
For $d=3$ and $v=1/2$ the upper bound is below $0.0042$. In a crystal with any fixed nonzero disorder the limit of the same probability is one.

Choose a small $v$ and keep one bit of the position measurement. Call the crystal clean if the particle lies outside. Both error probabilities can be made arbitrarily small by first choosing $v$ and then waiting sufficiently long. The wait can depend on the coupling and the sample. Conversely, for $|\omega_x|\le1$ the total variation distance between the clean and perturbed position laws is at most $2|\lambda|T$ throughout $0\le t\le T$. For the disorder-averaged distance $d_\lambda(t)$, defined as the distance of the averaged law from the free one, the two limits are
\begin{align}
 \lim_{\lambda\to0}\lim_{t\to\infty}d_\lambda(t)&=1, &
 \lim_{t\to\infty}\lim_{\lambda\to0}d_\lambda(t)&=0 .
\end{align}
Figure~\ref{fig:escape} returns to the two lines in Fig.~\ref{fig:two}(a,b). The dashed rays are $x^-=0$ and $x^+=0$ for $q=1$ and $L(t)=t$. Panel~(c) measures the probability outside this cone. By Eq.~\eqref{eq:fast}, $R_t/t$ tends to zero in probability in almost every sample. This leaves room for both confinement and spreading on the scale $\sqrt t$. The proof also allows unbounded site distributions (Appendix~\ref{sec:test}).

\subsection{Can any current survive?}
A packet moving equally in opposite directions can have zero mean velocity. The relevant question concerns the current operator $J_j=\ii[H_\lambda,X_j]$, which is itself unchanged by the site potential. Let $Q_0$ project onto the time-invariant operators in the Hilbert space of the trace per unit volume. In integrable many-body systems, overlaps of the current with conserved quantities yield lower bounds on the charge stiffness~\cite{ZNP97}. Vanishing overlap with one such quantity alone would leave open the possibility of overlap with others. In 2008 Klein and M\"uller~\cite{KM} noted that randomness destroys conservation of the full current and asked what becomes of its invariant component in the extended regime. We obtain
\begin{equation}
 Q_0J_j=\begin{cases}J_j,&\lambda=0,\\0,&\lambda\ne0.\end{cases}
\end{equation}
The second line assumes that the site distribution is supported on more than one value. For a bounded, compactly supported single-site density, the conductivity formalism of Ref.~\cite{KM2} gives a vanishing zero-frequency atom at all positive temperatures and chemical potentials and, at zero temperature, for almost every chemical potential. This argument leaves the regular dc response open. In a band of the weakly disordered uniform model for $d\ge3$, Goel~\cite{Goel} reports a lower bound on the regularised Kubo--Greenwood conductivity and zero diagonal mass of the current--current measure.

Pure point spectrum already excludes ballistic motion under familiar locality hypotheses~\cite{Simon90}. On the Anderson line one also has localisation~\cite{Bucaj}. The challenge in higher dimensions is to exclude a ballistic component without supposing localisation. Even a small component would contradict Eq.~\eqref{eq:fast}.

The proof compares two samples differing at one site. Stationarity gives the same limiting velocity in the distant past and future. States invisible at the chosen site evolve identically in the two samples. If velocity coupled them to states visible there, the resulting waves would have to match in both time directions, on every energy interval. Integrating their overlap and using the rank-one change rules this out. Within the remaining cyclic subspace the spectral multiplicity is one. A self-adjoint conserved operator there is even under complex conjugation, whereas velocity is odd. Appendix~\ref{sec:zero} makes the argument for a larger class of stationary real finite-range operators.

Together the two results explain a special feature of the line. In a bounded one-dimensional Anderson sample, any absolutely continuous component would force a positive fraction beyond a fixed-speed boundary by Theorem~\ref{thm:line}. Theorem~\ref{thm:current} rules this out almost surely. This recovers absence of absolutely continuous spectrum in that case, consistent with the stronger known localisation results~\cite{Bucaj}.

\section{How far does the packet spread?}\label{sec:mainIV}
\subsection{A diffusive shell at every late time}
In three or more dimensions, weak uniform disorder allows absolutely continuous spectrum~\cite{OAI} even though ballistic escape is absent. This leaves a wide range of possible distances between a fixed radius and one growing linearly in time. How much of a packet released at one site reaches a shell whose radii grow as $\sqrt t$? Could the shell empty at exceptional late times?

\begin{theorem}[A diffusive shell at every late time]\label{thm:annulus}
\label{overview:annulus-legacy-IV}
Let $d\ge3$ and take independent uniform site variables on $[-1,1]$ in Eq.~\eqref{eq:model-anderson}. Launch the particle at the origin and put $s_t=\sqrt t/\lambda$. There are $0<a<A$, $p>0$ and $\lambda_*>0$, depending only on dimension. For \emph{every} $0<\lambda<\lambda_*$,
\begin{equation}\label{eq:slow}
 \Fbar_t(a s_t)-\Fbar_t(A s_t)\ge p
 \qquad(t\ge 41\lambda^{-8}).
\end{equation}
\end{theorem}
We average only over disorder. The initial state is a single site with no energy filter. In units of $t$ the shell shrinks towards zero. In the comoving radius $\xi_t=\lambda R_t/\sqrt t$ it occupies the fixed interval $(a,A]$, which holds at least a fraction $p$ of the pooled detections at every late time.

At the same fixed coupling, Theorem~\ref{thm:current} makes the probability beyond $vt$ vanish for every $v>0$. In particular,
\begin{equation}\label{eq:both}
 a^2p\,t/\lambda^2\le \Mbar(t)=o(t^2)
 \qquad(t\to\infty).
\end{equation}
The lower bound comes from a finite fraction of the packet. The upper bound still allows rare, faster detections to dominate the second moment.

\subsection{Is the packet moving or spreading?}\label{sec:centre}
Imagine a narrow packet travelling in a different direction in each crystal. Pool the detections and the cloud looks broad. Has the packet itself spread? Give an observer the entire position law $\mu_t^\omega$ in each crystal and let them place a ball wherever it captures the most probability.

\begin{corollary}[A freely chosen centre]\label{cor:centre}
Under the assumptions of Theorem~\ref{thm:annulus}, there are constants $0<b<B$ and $h>0$ depending only on $d$ such that $\E_\omega H_t^\omega\ge h$ for every sufficiently small $\lambda>0$ and every $t\ge41\lambda^{-8}$, where
\[
 H_t^\omega=\inf_{z\in\R^d}\mu_t^\omega
 \big\{x:|x|\le Bs_t,\ |x-z|>bs_t\big\}.
\]
\end{corollary}
We choose the centre \emph{before} averaging over disorder. We count only the missed probability within $Bs_t$ of launch. At each prescribed time at least a fraction $h/(2-h)$ of the samples have $H_t^\omega\ge h/2$. The samples may change with time.

There is a direct experimental test. Launch twice from the same site in the same crystal, preparing the two runs independently. With probability at least $h^2$ after averaging over crystals, both detections lie within $Bs_t$ of launch and are more than $bs_t$ apart. Indeed, the first lands in the outer ball with probability at least $H_t^\omega$. Centre the smaller ball on that detection. The second lands inside the outer ball and outside the smaller one with probability at least $H_t^\omega$. Now use $\E_\omega[(H_t^\omega)^2]\ge h^2$.

The proof in Appendix~\ref{sec:IV} uses the estimates behind Theorem~\ref{thm:annulus}. By reciprocity, a displacement test at $2t$ bounds a two-detection test at $t$ after disorder averaging. A separate bound on the outer tail keeps both detections on the prescribed scale.

\subsection{Comparison with diffusion limits}
Numerical studies of the time-dependent Anderson model go back decades~\cite{DeRaedt}. Zhong \emph{et al.}~\cite{Zhong} reported a Gaussian wave-packet front in the three-dimensional metallic regime. Steinigeweg, Niemeyer and Gemmer~\cite{SNG} studied the crossover between ballistic and diffusive transport as a function of length scale. Near a mobility edge, slowly spreading mobile components can contribute to the central column density for a long time~\cite{MDS16}. The shell measurement instead counts detections at a distance that grows with time.

There is also a rigorous precedent for the shell measurement. In three dimensions, Erd\H{o}s, Salmhofer and Yau~\cite{ESY} derive a heat equation in the joint limit $t=T\lambda^{-2-\kappa}$, $\lambda\downarrow0$. A smooth nonnegative spatial test supported inside a shell already detects positive mass on the scale $\sqrt t/\lambda$ in that limit. The heat equation gives much more information about the profile. Black, Drogin and Hern\'andez~\cite{BDH} obtain time-averaged dynamical bounds for Gaussian disorder over a growing time window. Fu~\cite{Fu} treats a block crossover in a weak-disorder limit.

A recent Gaussian-disorder preprint~\cite{BL} studies mobility edges via time-averaged transport exponents. Other results concern trees~\cite{AW} or potentials fluctuating in time~\cite{KS}. Damanik and Tcheremchantsev~\cite{DT} obtained individual-time bounds for outside probabilities on a line.

Two concurrent results bear directly on this question. For Gaussian site disorder in $d\ge3$, Fu and Wang~\cite{FW} obtain a spatial profile and second-moment asymptotics at a prescribed launch site when $\lambda\downarrow0$, $t\lambda^2\to\infty$ and $t\le\lambda^{-A}$ for any fixed $A>2$. In the uniform model of Theorem~\ref{thm:annulus}, Goel~\cite{Goel} states convergence in probability to a Gaussian mixture for a packet filtered to a fixed energy band whenever $\lambda\downarrow0$ and $t\lambda^2\to\infty$, with no upper time cutoff.

After completing this work, we became aware of a preprint
by Goel~\cite{Goel}, who independently obtained a stronger
diffusion result for energy-filtered wave packets in the
same model. Our proofs of Theorem~\ref{thm:annulus} and
Corollary~\ref{cor:centre} were completed independently
and make no use of Goel's results.

Goel's Theorem~1.1 would imply both Theorem~\ref{thm:annulus} and Corollary~\ref{cor:centre} here. In units of $s_t$, test the limiting law in balls of radius $1/4$ about $\pm2e_1$. Both have positive limiting mass and boundaries of zero mass, so both tests succeed together with probability tending to one. The filtered launch norm stays bounded below by Lemma~4.1 of Ref.~\cite{Goel}. Choose the filter bounded by one. Enlarge each radius to $1/2$. The polynomial approximation in Appendix~\ref{sec:centreproof} transfers a fixed positive mass to each enlarged ball for the unfiltered launch. Both lie in $3/2\le |x|/s_t\le5/2$, and every unit ball misses at least one. The failure probability tends to zero uniformly in the prescribed time, since any violating sequence with $\lambda\downarrow0$ and $t\ge41\lambda^{-8}$ would satisfy $t\lambda^2\to\infty$.

Our argument starts from two-sided spatial bounds at discrete resolutions derived from Ref.~\cite{OAI}. It uses one fixed energy filter and requires no limiting profile.

Our approach requires substantially less information about
the evolving wave packet. In particular, neither convergence
to a limiting spatial profile nor identification of a
diffusion coefficient is required to establish diffusive
escape and internal spreading.

\subsection{From resolvents to a prescribed time}
Absolute continuity alone supplies no diffusive length scale. Two ingredients of Ref.~\cite{OAI} supply the missing information. One compares spatial energies. The other records which site potentials have already been sampled. At imaginary energy $\eta$, the comparison puts the crossover in wave number at $|k|^2\sim\lambda^2\eta$. Taking $\eta=1/(2T)$ gives a length of order $\sqrt T/\lambda$. Two difficulties separate this observation from Eq.~\eqref{eq:slow}.

\begin{figure*}[t]
\centering
\includegraphics[width=.95\textwidth]{figure4.pdf}
\caption{\label{fig:shell}\textbf{The clean packet outruns a detector growing as $\sqrt t$.}
(a),(b) At $t=100$ the two spheres have radii 20 and 60 lattice spacings. Each cloud shows 180,000 sampled positions with the same viewing angle, scale and colour map. Darker blue indicates more overlapping points in projection. The outlines locate the detector. All counts use the three-dimensional probabilities before projection.
(c) Probability in $2\sqrt{t}<R_t\leq6\sqrt{t}$ on a logarithmic vertical scale. Open circles mark $t=64$ and $100$. The disordered curve averages 16 static realisations. Pointwise 95\% intervals are mostly narrower than the line. The arrow marks the ratio at $t=100$.
(d) Probability in radial bins of width five. The shaded bins sum to the shell probability.
The disordered simulation uses $\lambda=1$. The illustrated coupling and radii are independent of the existential constants in Eq.~\eqref{eq:slow}.}
\end{figure*}

First, can one ignore a small fraction of sites? For a scalar $V$ uniform on $[-1,1]$, the event $|V|<\eta$ has probability $\eta$, yet
\begin{equation}
 \E\!\left[\one_{\{|V|<\eta\}}\frac{\eta}{V^2+\eta^2}\right]
 =\frac{\pi}{4},\qquad 0<\eta<1 .
\end{equation}
Deleting rare sites can therefore discard finite spectral weight. We record the risk of removal while part of each site's potential is still independent. Averaging over that remaining randomness and bounding the effect of removing sites gives the desired estimate for the full resolvent.

Second, the resolvent controls time averages. For an energy-filtered packet, let $p_s(x)$ denote its disorder-averaged mass with the missing weight placed at the origin. Define
\begin{align}
 \deficit(s,k)&=\sum_x[1-\cos(k\cdot x)]p_s(x),\\
 \av(T,k)&=\int_0^\infty \deficit(s,k)\e^{-s/T}\frac{\dd s}{T}.
\end{align}
The cosine deficit $\deficit$ is small if the packet stays well inside the length $1/|k|$. Even a large exponential average $\av$ can coexist with an exact return at $s=T$ (Fig.~\ref{fig:kernel}).

\begin{figure*}[t]
\centering
\includegraphics[width=.86\textwidth]{figure5.pdf}
\caption{\label{fig:kernel}\textbf{Why compare two averaging times?}
(a) A two-site system with hopping $\pi/T$ and opposite phases at the two sites gives $\deficit(s)=1-\cos(2\pi s/T)$. At $s=T$ it returns exactly, although its exponential average is near one.
(b) A spectral mode with $u=T|E_i-E_j|$ contributes $h(u)=u^2/(1+u^2)$ to one average. The difference $h(4u)-2h(u)$ is positive only at low frequencies. The return mode in (a) contributes negatively to this difference. The factor four illustrates the method. The proof chooses a larger factor if needed.}
\end{figure*}

For a nonnegative filter, a spectral expansion pairs energies with positive weights. At fixed $k$ the resulting inequality for $t\le T\le4t$ and $L\ge1$ is
\begin{align}
 \deficit(t,k)&\le4\av(T,k),\nonumber\\
 \av(LT,k)-2\av(T,k)&\le48L^2\deficit(t,k).
 \label{eq:readout}
\end{align}
At the \emph{same} $k$ we make the later average appreciable and the earlier one small. The second inequality then excludes a return at $t$. Averaging the first along each coordinate axis limits escape beyond the outer radius. Appendix~\ref{sec:IV} removes the energy filter by spatial locality. The full shell bound \eqref{eq:slow} has also been proved in Lean, building on Xu's formalisation~\cite{Xu} of Ref.~\cite{OAI}.

\subsection{What the detector sees at finite times}
Put the same detector in two cubic crystals, one clean and one with $\lambda=1$ and uniform $\omega_x$ on $[-1,1]$. Count detections in the fixed interval $2<R_t/\sqrt t\le6$. At $t=4$ the shell between radii 4 and 12 contains about $85\%$ of either packet. By $t=100$ both radii have grown fivefold, to 20 and 60. The shell now contains $40.55\%$ of the disordered packet and only $0.361\%$ of the clean one (Fig.~\ref{fig:shell}).

Where did the clean packet go? Already $99.63\%$ of its probability lies beyond the outer sphere. A detector counting everything outside the inner sphere would rank the crystals in the opposite order.

The ratio of the two shell probabilities rises from $57.9$ at $t=64$ to $112.4$ at $t=100$, even as the disordered fraction falls from $41.51\%$ to $40.55\%$. The clean shell probability decays as $O(t^{-3/2})$ (Appendix~\ref{sec:figure}). The growing contrast largely reflects how quickly the clean packet leaves. Theorem~\ref{thm:annulus} bounds the \emph{absolute} probability in the disordered crystal. The sufficient time $41\lambda^{-8}$ comes from the scales of the proof. We have no numerical value of $\lambda_*$ or $p$ and cannot infer that $\lambda=1$ or these radii qualify.

At each late time, at least a fraction $p/(2-p)$ of samples have shell probability at least $p/2$. In a typical crystal the same lower bound holds for the spatial density of successful launch sites at each such time (Appendix~\ref{sec:IV}). Which launch sites succeed may change with time.

\section{Can a confined particle imitate diffusion?}\label{sec:experiment}
\subsection{What can a second moment tell us?}
A positive fraction at distances of order $\sqrt t$ contributes at least a term of order $t$ to the mean-square displacement. Can we reverse the argument? If all we measured were linear growth, would we know that a positive fraction had travelled that far? It helps to ask first why the analogous inference works at the ballistic scale.

For a site launch on a lattice with bounded finite-range hopping, $M_4(t)\le K^2t^4$ for $t\ge1$ (Appendix~\ref{sec:bounds}). Apply Cauchy--Schwarz outside a ball to find
\begin{equation}
 v^2 F_t(vt)\le\frac{M_2(t)}{t^2}
 \le v^2+K\sqrt{F_t(vt)} .
\end{equation}
The same bound holds after averaging. A positive quadratic coefficient forces a finite fraction of the packet to keep up with some constant speed. Repeating this reasoning at radius $b\sqrt t$ would require a fourth moment of order $t^2$. The chains in Fig.~\ref{fig:two}(c) show what can happen when this stronger estimate fails.

\subsection{A linear term carried by rare chains}
Cut the line into independent chains of length $n$ with law $n^{-3}/\zeta(3)$. Inside each chain the equation is
\begin{equation*}
\begin{aligned}
 \ii\,\partial_t\psi_t(j)&=\psi_t(j-1)+\psi_t(j+1)+V_j\psi_t(j),\\
 \psi_t(0)&=\psi_t(n+1)=0 .
\end{aligned}
\end{equation*}
Take the stationary version of this ensemble. A chain twice as long offers twice as many launch sites. The chain containing the origin therefore has length law
\[
 \pi_n=\frac{1}{\zeta(2)n^2}
\]
and the launch site is uniform along it. Figures~\ref{fig:two}(c) and~\ref{fig:rare} use $V_j=0$. The probability of lying on a chain with length between $t$ and $2t$ is of order $1/t$. Such chains allow squared distances of order $t^2$.

\begin{theorem}[Confinement and linear growth]\label{thm:chains}
\label{overview:chains-legacy-III}
For both clean chains and independent fair signs $V_j=\pm n^{-2}$ on a chain of length $n$,
\begin{equation}\label{eq:chainmain}
 \Mbar(t)\sim ct,\qquad c=\frac{168\zeta(3)}{\pi^5}\simeq0.65991 .
\end{equation}
For every diverging $r(t)=o(t)$ the fraction beyond $r(t)$ tends to zero while its share of the mean-square displacement tends to one.
\end{theorem}

For $L(t)=\sqrt t$, the pooled law thus satisfies
\[
 \xi_t\xrightarrow{\ \mathrm{prob.}\ }0,
 \qquad \E[\xi_t^2]\longrightarrow c>0 .
\]
The linear term comes from detections beyond every fixed threshold in $\xi_t$.

Take $r(t)=\sqrt{32t}$, the dashed curve in Fig.~\ref{fig:two}(c). At $t=128$, only $0.316\%$ of detections lie outside it, yet they account for $84.55\%$ of the mean-square displacement. Appendix~\ref{sec:chains} compares the chains with the random walk and shows that the total variation distance between their position laws tends to one.

This suggests a simple test. Rank the pooled detections by distance and discard the farthest $1\%$, leaving the weights of the other detections unchanged. Eventually the discarded fraction contains the entire tail beyond $r(t)$. The contribution of the nearest $99\%$ is therefore $o(t)$. In fact any fixed positive percentage would do.

The distinction between spectral localisation and bounds on moments is well established~\cite{delRio}. For random polymers, Jitomirskaya and Schulz-Baldes~\cite{JSB07} obtained transport exponents that depend on the order of the moment when averaging over both time and disorder. Rare large gaps can dominate classical averages even with perfect reflection~\cite{Barkai,Lapeyre}. In the classical model of Vollmer \emph{et al.}~\cite{VRTGM21}, a stopping time with a $1/t$ survival tail gives linear growth of the mean-square displacement even though almost every particle eventually stops. Here the quantum slope $c$ has a second, electrical interpretation. If the displacement is misleading, could a current measurement settle the issue?

\subsection{The same chains in a uniform field}\label{sec:fieldmain}
We change the preparation. Fill the chains with noninteracting spinless fermions at zero temperature and Fermi energy $|\mu|<2$. With unit charge magnitude, switch on a field at time zero by replacing $H_n$ on each chain by $H_n-FX$. Write $\bar j_F(s)$ for the current per site averaged over the stationary ensemble. Measure it with an exponential waiting time of mean $1/\eta$,
\begin{equation}
 \mathcal J_\eta(F)=\eta\int_0^\infty \e^{-\eta s}\bar j_F(s)\dd s .
\end{equation}
This part of the experiment explicitly averages over time. Both orders of limits use the same ensemble and the same initial occupation. Proposition~\ref{prop:field} gives
\begin{align}
 \lim_{\eta\downarrow0}\lim_{F\to0}\frac{\mathcal J_\eta(F)}F&=\frac c8,\label{eq:fieldfirst}\\
 \lim_{F\to0}\lim_{\eta\downarrow0}\frac{\mathcal J_\eta(F)}F&=0.\label{eq:timefirst}
\end{align}
The first value, about $0.08249$, is independent of the Fermi energy throughout the band interior.

\begin{figure*}[t]
\centering
\includegraphics[width=.977\textwidth]{figure6.pdf}
\caption{\textbf{The order of the field and time limits matters.} (a) Exponentially averaged current per unit field on the clean chain ensemble at $\mu=0$. The solid curve is the zero-field derivative. The fixed-field curves decay. Lines show midpoints of numerical bounds, with shading for omitted terms and spectral binning. (b) Symbols give two-sided optical window averages with lengths $n\le N=4096$ and $N\epsilon/(2\pi)=1.3,3,9$. Curves give the finite-cutoff scaling prediction. The dotted level is $c/8$ in both panels.\label{fig:response}}
\end{figure*}

At fixed field the time integral of the current is a change in polarisation. Multiplying it by the field gives the change of the original energy per site, bounded independently of chain length. A current sustained indefinitely would violate that bound. The weak-field derivative, by contrast, probes transitions at arbitrarily small frequencies on successively longer chains.

For the two-sided optical measure $\Sigma_\mu$ of Appendix~\ref{sec:field}, one finds
\begin{equation}\label{eq:optical}
 \lim_{\epsilon\downarrow0}
 \frac{\Sigma_\mu([-\epsilon,\epsilon])}{2\epsilon}=\frac c8 .
\end{equation}
The optical measure has no atom at zero. Its mass accumulates through transitions of ever smaller frequency. Fehrenbacher~\cite{Fehrenbacher} studied optical absorption in segments separated by oxygen vacancies. Rigol and Shastry~\cite{Rigol} and Bellomia and Resta~\cite{Bellomia} related open-boundary spectral weight to the Drude peak. Here the length law fixes the coefficient. Faster carriers strengthen each transition but require longer, rarer chains to enter the frequency window. For $\pi_n\propto n^{-2}$ these effects cancel exactly. No current crosses a cut.

\section{What survives in a single crystal?}\label{sec:mainV}
\subsection{Choosing the time after seeing the sample}
Return to the position measurement. On the finite chains the nearest $99\%$ of detections lose the entire linear term. Could the same thing happen on a connected lattice? The shell bound in Theorem~\ref{thm:annulus} guarantees a positive contribution after removing any fraction smaller than $p$ from the pooled detections. We do not know whether $p$ exceeds $1\%$. Corollary~\ref{cor:centre} lets us choose the centre after seeing the sample. Can we also choose the observation time?

Fix one crystal and one launch site. Repeat the preparation over a range of times and find the instant when the farthest $1\%$ of detections account for the largest share of the mean-square displacement. How large can that share be?

We can answer this in two dimensions in a different limit. Draw standard independent Gaussian site energies $V_x$ once and use $gV_x$ in Eq.~\eqref{eq:model-anderson} for every $g>0$. Release the particle at the origin. Let $T$ be a reference time and measure at $uT$, using the same length $S=\sqrt T/g$ for every $u$. At the kinetic time $g^{-2}$ the ballistic and diffusive lengths coincide. We work beyond that time, with
\begin{equation}\label{eq:clock}
 g\downarrow0,\quad g^2T\to\infty,\quad
 T\le g^{-2-\gamma},\qquad 0<\gamma<2/5 .
\end{equation}
The exponent is fixed. The lower divergence can be arbitrarily slow. This limit leaves open the fate of the packet as $t\to\infty$ at fixed $g$~\cite{Scaling,Barez,YY}. For the separate fixed-coupling problem, Theorem~1 of Ref.~\cite{Barez} states a localisation result that includes the pure Gaussian law.

\subsection{A distribution for a single sample}
The free dispersion is $\Omega(p)=2\cos p_1+2\cos p_2$. Let $\rho(E)$ be its density under uniform momentum measure $\dd p/(2\pi)^2$ and $\nu(E)$ the density with weight $(\partial_1\Omega)^2$. Either component gives the same answer by symmetry. Define
\begin{align}
 D(E)&=\frac{\nu(E)}{2\pi\rho(E)^2},\label{eq:Dmain}\\
 \mathcal P_u&=\int_{-4}^4\rho(E)\,\mathcal N(0,2uD(E)I_2)\dd E .
 \label{eq:mixture}
\end{align}
Write $\mathcal P=\mathcal P_1$ and $\mathcal P_0=\delta_0$. The mean diffusivity is $\overline D=\int_{-4}^4\rho(E)D(E)\dd E\simeq2.45899$. A point launch samples slow and fast energy surfaces with their full density-of-states weight. Neither band edge nor the saddle energy $E=0$ carries mass. A related superposition appears in Shapiro's continuum model of an expanding condensate~\cite{Shapiro07}, where the diffusivity depends on momentum. In Eq.~\eqref{eq:mixture} the lattice dispersion and the site launch fix both the diffusivities and their weights.

\begin{samepage}
\begin{theorem}[Diffusion in one sample]
Let $P_{g,T,u}^\omega(\varphi)$\label{thm:planar}\label{overview:planar-legacy-V} be the expectation of $\varphi(X_{uT}/S)$ in the chosen sample. On \emph{one event of probability one}, for every sequence in Eq.~\eqref{eq:clock}, every finite $U\ge0$ and every bounded continuous $\varphi$,
\begin{equation}\label{eq:samplemain}
 \sup_{0\le u\le U}
 |P_{g,T,u}^\omega(\varphi)-\mathcal P_u(\varphi)|
 \longrightarrow0 .
\end{equation}
On the same event the full mean-square displacement satisfies
\begin{equation}\label{eq:uncutV}
 \sup_{0\le u\le U}\left|
 \frac{g^2}{T}M_2^\omega(uT)-4u\overline D\right|
 \longrightarrow0 .
\end{equation}
Both limits also hold for the disorder-averaged law.
\end{theorem}
\end{samepage}
At time $uT>0$ the comoving unit is $L(uT)=\sqrt u\,S$. Measuring distance in this unit absorbs the expansion by $\sqrt u$ in Eq.~\eqref{eq:mixture}. Write $\Psi(r)=\mathcal P\{|x|>r\}$. For any lower cutoff $b(g)\to\infty$, on every nonempty window,
\begin{equation}\label{eq:radialmain}
 \sup_{\substack{b(g)\le g^2t\le g^{-\gamma}\\r\ge0}}
 \left|F_t^\omega(r\sqrt t/g)-\Psi(r)\right|\longrightarrow0 .
\end{equation}
Here $F_t^\omega$ is Eq.~\eqref{eq:exterior} at coupling $g$. Thus the entire tail curve of $\xi_t=gR_t/\sqrt t$ approaches $\Psi$ in one sample, uniformly in time. We may look for the largest discrepancy while measuring position only once per preparation.

Why do we need a separate statement about the second moment? Give a fixed law of finite second moment weight $1-1/n$ and put the remaining mass at scaled radius $\sqrt n$. The change in any exterior probability is at most $1/n$, yet the second moment increases by one in the limit. Equation~\eqref{eq:uncutV} rules out even this finite excess. Together the two limits determine the share of the mean square carried by the nearest $99\%$ (Sec.~\ref{sec:close}). They also give uniform convergence in quadratic Wasserstein distance, including at $u=0$ (Appendix~\ref{sec:Wtwo}).

Let $Q_p^\omega(t)$ be the least radius containing a fraction $p$ of the probability, and define $q_{1-p}$ by $\Psi(q_{1-p})=1-p$. For $p=0.50$ and $p=0.99$, Appendix~\ref{sec:quantilerad} gives
\[
 \sup_{1\le u\le4}
 \left|\frac{Q_p^\omega(uT)}{S}-\sqrt u\,q_{1-p}\right|\to0 .
\]

For example, the radius containing half the probability is asymptotic to $q_{0.50}\sqrt t/g\simeq 2.446\sqrt t/g$. The radius containing $99\%$ is asymptotic to $q_{0.01}\sqrt t/g\simeq 7.286\sqrt t/g$. Both double in the limit between $T$ and $4T$, and the same square-root law holds asymptotically at every intermediate time. Figure~\ref{fig:planar}(e) displays four such radii.

\begin{figure*}[t]
\centering
\includegraphics[width=.906\textwidth]{figure7.pdf}\par
\vspace{1pt}
\includegraphics[width=.906\textwidth]{figure8.pdf}
\caption{\textbf{Where the probability goes in one sample.}
(a),(b) The square-lattice diffusivity as a function of momentum and energy. (c) Limiting area density in units of $S=\sqrt T/g$ at time $T$, on a logarithmic colour scale. (d) The annulus between $1.877S$ and $5.349S$ contains $57.95\%$ of the mixture and $64.44\%$ of a single Gaussian with the same mean-square radius. (e) Radii enclosing four fixed fractions at $t=uT$. Shading spans the central $80\%$ of radii. Dots mark the median at $T$ and $4T$. (f) The count changes for fixed circles and stays constant for radii scaled by $\sqrt u$. All panels evaluate the limiting law. Convergence of annulus probabilities and scaled quantiles for a single disorder array is uniform over the displayed positive times as $g$ decreases in Eq.~\eqref{eq:clock}.\label{fig:planar}}
\end{figure*}

\subsection{A test with two circles}
Where is the discrepancy from a Gaussian of the same width largest?

For $Y$ with law $\mathcal P$, write
\begin{equation}\label{eq:Phi}
 \Psi(r)=\Pr(|Y|>r)=\int_{-4}^4\rho(E)\e^{-r^2/(4D(E))}\dd E .
\end{equation}
The mixture puts more probability near the origin and far out in the tail. It must give up probability somewhere in between. The two radial densities in Fig.~\ref{fig:planar}(d) cross at $r_1\simeq1.87693$ and $r_2\simeq5.34914$. At time $T$ the probabilities in $r_1<|Y|<r_2$ are
\begin{align*}
 \Psi(r_1)-\Psi(r_2)&\simeq0.57950,\\
 \e^{-r_1^2/(4\overline D)}-\e^{-r_2^2/(4\overline D)}&\simeq0.64443
\end{align*}
for the mixture and the matched Gaussian, respectively.

No other yes-or-no position test gives a larger absolute probability difference between these two limiting laws (Appendix~\ref{sec:conseq}). The gap is $6.49$ percentage points. Keep the circles fixed until $4T$ and the predicted mass of the mixture falls to $43.91\%$. Move them out with $\sqrt u$ and the mass stays at $57.95\%$ throughout Fig.~\ref{fig:planar}(f). Equation~\eqref{eq:radialmain} controls even the most unfavourable choice of observation time in the window. It gives no rate at a particular finite disorder strength.

\begin{figure*}[t]
\centering
\includegraphics[width=.977\textwidth]{figure9.pdf}
\caption{\textbf{Where does the mean square come from?} (a) After removal of the farthest $1\%$ from each law in Fig.~\ref{fig:rare}, the contributions at $t=128$ are $4.02$ and $77.30$ sites$^2$. (b) For the planar limiting variable $Y$, the area above a $10\%$ cut under the survival curve of $|Y|^2$ is $6.19$. (c) The nearest $99\%$ contribute $9.17$ in units of $t/g^2$. Equation~\eqref{eq:uncutV} identifies the dotted line with the limiting coefficient for the full packet. (d) Shares of the mean square for the pooled chains as $t\to\infty$ and for a single planar sample in the limit~\eqref{eq:clock}. We keep the original weights of the retained detections.\label{fig:trim}}
\end{figure*}

{\interlinepenalty=10000\relax\emph{Can one tell $T$ from $4T$?} Suppose the two times are equally likely. Draw a circle of radius $4S$ before the time is chosen. Guess $4T$ if the particle is detected outside the circle and $T$ otherwise. In comoving units this radius falls from $4$ to $2$, as in the sketch in Sec.~\ref{sec:intro}. In the limit~\eqref{eq:clock}, Eq.~\eqref{eq:samplemain} at $u=1,4$ gives, for almost every sample,
\[
 P_{\rm correct}\longrightarrow\tfrac12[1-\Psi(4)+\Psi(2)]\simeq 0.7091 .
\]
\par}\penalty-200
The circle stays fixed while the limiting probability outside it rises from $19.67\%$ at $T$ to $61.50\%$ at $4T$. The gain over guessing is half the limiting probability in the annulus $2<|Y|\le4$. For the finite chains, the probability outside $4\sqrt T$ tends to zero at both times, so the success probability tends to~$1/2$.

\subsection{Why uniformity requires another argument}
Hern\'andez~\cite{Notes} anticipated the energy mixture for a site launch. Individual-time diffusion limits are known for weak lattice disorder in three dimensions~\cite{ESY}, for continuum disorder including two dimensions~\cite{Hernandez} and for random band matrices~\cite{EK,Margarint}. In the three-dimensional kinetic limit Chen~\cite{Chen} proved higher-moment convergence and Butz~\cite{Butz} proved almost-sure convergence uniform in time for WKB initial states. Here the hopping range is one, the initial state is a single site in two dimensions and the kinetic clock $g^2T$ diverges.

Our direct proof uses the Gaussian resolvent approach of Black, Drogin and Hern\'andez~\cite{BDH} and is related to Fu's block-model estimates~\cite{Fu}. We test one Fourier mode at a time. Comparing the two resolvents cancels the common random potential before any error is estimated. A velocity factor survives. It both reduces the error and determines $D(E)$. A trace identity then controls short time increments, turning exponential averages into a law at a prescribed time.

Intermediate estimates in Yang and Yin~\cite{YY}, taken as inputs, give an alternative route to the disorder-averaged limit for bounded spatial tests at prescribed times. Section~\ref{sec:yy} spells out this implication. Our proof of Theorem~\ref{thm:planar} uses neither those estimates nor the multiscale construction used for Theorem~\ref{thm:annulus}.

A prescribed-time law could miss a large return in every sample. A pulse of height one and width $1/n$ centred uniformly in $[0,1]$ disappears in mean square at each fixed time. Its maximum is always one. We bound how long the outgoing state and a state propagated back from the detector can occupy the same sites. This controls the sensitivity to site energies and gives concentration on a fine grid of times and couplings. Continuity fills the gaps.

\begin{table*}[t]
\caption{\label{tab:law}\textbf{What the same cut measures.} The first four rows use a fixed $0<\varepsilon<1$. In the ensemble rows we pool the position probabilities before cutting. The last two rows use a site launch without an energy filter and hold uniformly in time and in $0\le\varepsilon\le1$, including the full moment at $\varepsilon=0$. The last row permits a separate ranking in each sample.}
\centering
\setlength{\tabcolsep}{5.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{.995\textwidth}{@{\extracolsep{\fill}}llcl@{}}
\toprule
Setting & Probability law & Length $S$ & Retained contribution $M_{2,\varepsilon}/S^2$\\
\midrule

\ref{thm:line}. Scalar line & Given potential & $t$ & Positive lower limit if $\varepsilon<\|P_{\ac}\psi_0\|^2$\\
\ref{thm:current}. Anderson, $\lambda\ne0$ & Almost every sample & $t$ & Tends to zero\\
\ref{thm:annulus}. $d\ge3$, small fixed $\lambda$ & Uniform disorder, pooled & $\sqrt t/\lambda$ & At least $a^2(p-\varepsilon)_+$ at all late times\\
\ref{thm:chains}. Isolated chains & Stationary ensemble & $\sqrt t$ & Tends to zero despite $\Mbar(t)/t\to c$\\
\ref{thm:planar}. Plane, Eq.~\eqref{eq:clock} & Gaussian disorder, pooled & $\sqrt t/g$ & Tends to $K(\varepsilon)$, with $K(0)=4\overline D$\\
\ref{thm:planar}. Same window & One Gaussian sample & $\sqrt t/g$ & Same limit almost surely\\
\bottomrule
\end{tabular*}
\end{table*}

\subsection{Accounting for the farthest detections}
Put $Z=|X_{uT}/S|^2$ and average over position in one sample. For a Gaussian window, $a\,\E[1-\e^{-Z/a}]$ increases to $\E Z$ as $a\to\infty$. Doubling $a$ measures what the next scale adds. Equation~\eqref{eq:samplemain} controls each fixed window. What controls the sum over all scales?

A phase on each horizontal hop records net displacement. Squaring the derivative of the amplitude produces two current factors. Reflection cancels a diagonal term in the disorder average. In one sample we resolve the wave by energy and velocity direction to control a detector weighted by squared distance throughout the propagation region (Appendix~\ref{sec:momentV}).

\section{What remains after removing rare detections?}\label{sec:close}
We can now repeat the experiment of Fig.~\ref{fig:rare} in all five settings. Remove the most distant fraction $\varepsilon$ of the detections, splitting any tie at the boundary. Keep the original weights of those that remain. The contribution to the mean square is
\begin{equation}\label{eq:trim}
 M_{2,\varepsilon}(t)=
 \inf_{\substack{0\le w\le1\\ \E w\ge 1-\varepsilon}}
 \E[wR_t^2] .
\end{equation}
Here $\E$ refers to the law being tested. In the chains we pool outcomes over the stationary ensemble. In the connected model one must distinguish pooling over disorder from ranking outcomes within a single sample.

Set $S=L(t)$ and plot $\Pr(\xi_t^2>u)$ against $u$. The area under this curve and above height $\varepsilon$ gives the retained contribution in units of $S^2$. With $[x]_+=\max(x,0)$,
\begin{equation}\label{eq:layer}
 \frac{M_{2,\varepsilon}(t)}{S^2}
 =\int_0^\infty\!\left[\Pr\{R_t^2>u S^2\}-\varepsilon\right]_+\dd u .
\end{equation}
Each tail can lose at most $\varepsilon$. Taking the farthest detections first attains that bound until the tail is empty. This choice of retained mass is the bathtub principle~\cite{LL01} applied to $R_t^2$, with ties split at the cutoff. Figure~\ref{fig:trim}(b) shows the area for the planar limit.

\subsection{A common comparison}

Fix $0<\varepsilon<1$. At the ballistic scale $S=t$, Theorem~\ref{thm:line} gives a positive lower limit for the retained coefficient whenever the cut is smaller than the absolutely continuous weight. In Theorem~\ref{thm:current} the coefficient tends to zero. In both cases one may rank detections in a single sample.

In the connected Anderson crystal of Theorem~\ref{thm:annulus}, the shell alone guarantees, after pooling over disorder,
\begin{equation}
 \frac{\lambda^2}{t}M_{2,\varepsilon}(t)
 \ge a^2(p-\varepsilon)_+\qquad(t\ge t_0(\lambda)).
\end{equation}
Thus no removal of a vanishing fraction can erase this lower bound in the limit. For a specified cut such as $1\%$, positivity by this argument would require $p>0.01$.

In the chains, for \emph{every} fixed positive cut,
\begin{equation}
 \lim_{t\to\infty}\frac{M_{2,\varepsilon}(t)}t=0,\qquad
 \lim_{t\to\infty}\frac{\Mbar(t)}t=c .
\end{equation}

\subsection{How much can the farthest one per cent carry?}
For the square lattice put
\begin{equation}\label{eq:K}
 K(\varepsilon)=\int_0^\infty 2r[\Psi(r)-\varepsilon]_+\dd r .
\end{equation}
Almost surely, on every nonempty window of Eq.~\eqref{eq:radialmain},
\begin{equation}\label{eq:allcuts}
 \sup_{\substack{b(g)\le g^2t\le g^{-\gamma}\\0\le\varepsilon\le1}}
 \left|\frac{g^2}{t}M_{2,\varepsilon}(t)-K(\varepsilon)\right|
 \longrightarrow0 .
\end{equation}
Pooling before cutting gives the same limit. The supremum includes $\varepsilon=0$. The proof controls the area between survival curves (Appendix~\ref{sec:quantiles}). Table~\ref{tab:law} compares all five settings.

The full coefficient is $K(0)=4\overline D\simeq9.83595$. The nearest $99\%$ contribute $K(0.01)\simeq9.17224$ in units of $t/g^2$. The farthest $1\%$ contribute $0.66371$ to the same precision. Their share of the mean square tends to
\[
 1-\frac{K(0.01)}{4\overline D}\simeq 6.75\%.
\]
The limit is the same if we search the sample for the time of greatest relative loss.

Now let the cut tend to zero. On the chains we can still lose the entire linear term. In the plane the loss must vanish by Eq.~\eqref{eq:allcuts} and continuity of $K$, even when the sample determines the time and the cut. Taking the cut to zero before or after the transport limit gives the same answer in the plane and different answers on the chains.

\subsection{What remains open at fixed disorder?}
Can the same crystal pass the moving-centre test at every late time? With the launch site and weak disorder strength fixed, is $\liminf_{t\to\infty}H_t^\omega>0$ almost surely for some $0<b<B$? Corollary~\ref{cor:centre} allows the successful samples to change with time.

Could rare detections still dominate the mean square? For $Z_t=\lambda^2R_t^2/t$ the question for the pooled law is
\[
 \lim_{B\to\infty}\limsup_{t\to\infty}
 \E\!\left[Z_t\one_{\{Z_t>B\}}\right]\stackrel{?}{=}0 .
\]
A cut of size $\varepsilon$ costs at most $B\varepsilon$ plus this tail expectation in the same units. A positive answer would give a linear upper bound in Eq.~\eqref{eq:both}. Together with the shell lower bound it would force the share lost under a vanishing cut to tend to zero. Convergence of the linear coefficient in Simon's Problem~3~\cite{SimonProblems} would still be open.

Moving the centre tests whether a packet spreads within one sample. Removing the farthest detections reveals which part of the packet accounts for the mean square. The nearest $99\%$ retain none of the linear coefficient on the chains and about $93.25\%$ in the plane.

\section{Conclusions and outlook}

How far does a quantum wave packet spread? A mean-square
displacement proportional to time suggests a distance of order
$\sqrt{t}$. Yet almost all detections can lie much closer to the
launch site, while almost the entire mean square comes from much
farther away. How fast, then, can a boundary recede while a
positive fraction of the packet remains outside it?

On the line with a bounded real potential, a purely absolutely
continuous packet escapes every sublinearly expanding interval
about the origin with probability tending to one. In the Anderson
model the zero-disorder limit is singular. Nondegenerate i.i.d.\
disorder of any fixed nonzero strength, however weak, almost
surely eliminates ballistic escape in every dimension. The
current loses its entire conserved component, answering a
question posed by Klein and M\"uller in 2008~\cite{KM}. For weak
uniform disorder in $d\geq3$, where an interval of absolutely
continuous spectrum is now known to exist~\cite{OAI,Xu}, absolute
continuity and ballistic escape thus part company. On the line,
the first forces the second.

At the same fixed, sufficiently weak disorder strength
$\lambda>0$, a positive fraction of the disorder-averaged
probability lies at distances of order $\sqrt{t}/\lambda$ at
every sufficiently late time, without time averaging or an upper
time cutoff. Could a narrow packet simply travel in a different
direction in each crystal? Launch twice, independently, from the
same site in the same crystal and measure both positions at time
$t$. Any common displacement cancels from their separation.
Averaged over crystals, the probability that this separation is
itself of order $\sqrt{t}/\lambda$ stays bounded away from zero.

In the stationary ensemble of finite chains, every particle
remains confined, yet the ensemble mean-square displacement grows
linearly. Beyond $\sqrt{t}$ the detection probability tends to
zero while the share of the mean square tends to one. Moving the
boundary out to $t/\log(2+t)$ changes neither limit. A Fermi sea
on these chains has a positive linear-response conductivity, yet
its long-time average current vanishes at every fixed nonzero
field. The field and time limits fail to commute here, just as
the disorder and time limits do for ballistic escape.

The position measurements used to compute the mean square also
tell us how much survives if we discard a vanishing fraction of
the most distant detections. On the chains the entire linear term
can disappear. For weak uniform disorder in $d\geq3$, a positive
linear lower bound survives after disorder averaging. On the
square lattice with Gaussian disorder, the lost share must itself
vanish in the weak-disorder limit. In almost every sample the
rescaled position law and its second moment converge together to
those of a Gaussian mixture, uniformly over a growing time
window. The nearest $99\%$ retain asymptotically none of the mean
square on the chains and about $93.25\%$ in the plane, even at
the time chosen to maximise the loss.

In $d\geq3$ a positive fraction of crystals pass the two-launch
test at each late time. The set of such crystals may change with
time. Can we fix the crystal as well as the launch site? Does
almost every crystal pass the test at all sufficiently late
times? A separate challenge is to control the far tail and
determine whether the disorder-averaged mean square divided by
time converges to a finite, positive limit at fixed weak
disorder, as asked in Simon's Problem~3~\cite{SimonProblems}.

The finite chains show that a linear mean-square displacement
cannot by itself establish diffusive escape. The Anderson crystal
shows that we can establish diffusive escape without first
proving a linear law for the mean-square displacement.

\onecolumngrid
\vspace{1.7ex}
\begingroup\small\setlength{\parskip}{2pt}
\noindent\rule{0pt}{2.65\baselineskip}\textbf{Origin of this research.} 
This work forms part of a broader research programme on AI conjecture creation harness capable of identifying, formulating and resolving significant open problems in mathematics and theoretical physics. In this sense it represents a significant advance over the work in \cite{bassett}. Central to this programme is the question of whether the processes underlying mathematical discovery itself can be systematically understood and automated.  Can a system recognise when apparently unrelated problems share a common mathematical structure? Can it identify which conjectures, if resolved, would have the greatest scientific consequences? And can it discover questions whose importance was previously unrecognised?

The present work emerged from an initial seed conjecture around novel MCMC algorithms and evolved through  an investigation around the discovery of conservation laws in coupled dynamical systems which led to an apparently simple question: how can one know when to stop searching for additional invariants? Following the mathematical connections between coupled oscillators and stationary Schrödinger equations led us to Anderson localisation, and ultimately to a broader investigation of the relationships between conservation laws, ballistic propagation, diffusion and the spatial distribution of quantum probability

\par
\noindent\textbf{Lean verifications, data and code.} Theorems~\ref{thm:line}, \ref{thm:current} and
\ref{thm:annulus} have been formally verified in Lean 4.
The precise scope of each formalisation is described in
Appendices~\ref{sec:line}, \ref{sec:zero} and~\ref{sec:IV},
respectively. Research artefacts and Lean sources records are available at https://github.com/bruc314/quantum-escape.
\par
\noindent\textbf{AI use and verification.} OpenAI's GPT-6.3 Astra and Anthropic's Fable 5.2 were used extensively for mathematical development, formalisation, literature searches, writing and figures. AI reviews examined the Lean proofs for the line, current and shell (Appendices~\ref{sec:line}, \ref{sec:zero} and~\ref{sec:IV}). The moving-centre, chain and planar results have analytic proofs outside these formal checks.\par
\endgroup
\clearpage
\raggedbottom
\normalsize
\appendix

\section{A common estimate for lattice motion}\label{sec:bounds}
\noindent\textbf{Conventions.}
The inner product is linear in its second variable. We take $\hbar=1$,
use unit lattice spacing and measure position from the origin.
For a unit vector $\psi$, write $\psi_t=\e^{-\ii tH}\psi$.
The position operator is $X=(X_1,\ldots,X_d)$, with Euclidean radius $|X|$.
On the line $X$ denotes multiplication by the coordinate.
A single measurement of $|X|$ in $\psi_t$ gives a random variable $R_t$ with
\begin{equation}\label{eq:def}
 F_t(r)=\Pr(R_t>r)=\|\one_{\{|X|>r\}}\psi_t\|^2,\qquad
 M_k(t)=\E_{\rm pos}R_t^k=\||X|^{k/2}\psi_t\|^2 .
\end{equation}
The last expression may be infinite. An overbar averages over the static
environment as well. Every boundary is tested at the indicated time, with
equality counted inside. No first-passage probability is involved.

Let $H=D+T$ on $\ell^2(\Z^d;\C^m)$, $d,m<\infty$. The diagonal $D$ has
finite real entries, with no bound imposed on their size. The self-adjoint
hopping $T$ has zero diagonal, finite range and bounded norm. We take common
range and norm bounds whenever we consider an ensemble. The multiplication
domain $\{u:Du\in\ell^2\}$ is the domain of $H$, by bounded perturbation.
Finite-support vectors form a core, by truncation. We will use the same
estimates on finite intervals with open ends.

\subsection{Position and its domain}
Temporarily write $X$ for $X_j$. Define $J=\ii[H,X]$ first on finite
supports. Its matrix entries between cells $x,y$ are
$\ii(y_j-x_j)T_{xy}$. Hence $J$ extends to a bounded self-adjoint
operator. The same finite number of displacement diagonals bounds
$[X,J]$. Choose constants $b_j,d_j$ bounding the two norms, respectively.
These bounds are independent of $D$.

With $X_R=\max(-R,\min(X,R))$, the operator $X_R$ preserves $\Dom H$.
Differentiating on this domain and extending by continuity gives
\[
 \e^{\ii tH}X_R\e^{-\ii tH}-X_R
 =\int_0^t \e^{\ii sH}\ii[T,X_R]\e^{-\ii sH}\dd s.
\]
The clipped coordinate is 1-Lipschitz, so the commutators are uniformly
bounded and converge strongly to $J$, first on finite supports and then on
all vectors. For $u\in\Dom X$ the identity therefore gives norm convergence
of $X_R\e^{-\ii tH}u$. Coordinate evaluation identifies the limit as
$X\e^{-\ii tH}u$. Applying this at both signs of $t$ proves invariance
of $\Dom X$ and, on that domain,
\begin{equation}\label{eq:position}
 X(t)u=Xu+tA_t(J)u,\qquad X(t)=\e^{\ii tH}X\e^{-\ii tH},\qquad
 A_t(B)=\frac1t\int_0^t\e^{\ii sH}B\e^{-\ii sH}\dd s
\end{equation}
for $t\ne0$. The operator integral is taken on vectors.

\subsection{What quadratic growth forces}
For a unit launch in the origin cell, the preceding argument gives
$\|X_j\psi_t\|\le b_j|t|$. On a finite box with compressed hopping,
\[
 \ii[H,X_j^2]=J_jX_j+X_jJ_j=2J_jX_j+[X_j,J_j].
\]
The box commutators are compressions of the corresponding full ones.
Integrating once more gives
$\|X_j^2\psi_t\|\le b_j^2t^2+d_j|t|$.
To pass to the full space, keep $D$ fixed and replace $T$ by
$P_LT P_L$ with $P_L$ the projection onto increasing boxes. The hopping
converges strongly with a common bound. The Duhamel integral for the difference
of the evolutions on a fixed vector tends to zero by dominated convergence.
Fatou's lemma in the position basis now gives the same second-power norm
bound on the full lattice. In particular, for $|t|\ge1$,
\begin{equation}\label{eq:four}
 M_4(t)^{1/2}=\||X|^2\psi_t\|\le Kt^2,\qquad
 K=\sum_{j=1}^d(b_j^2+d_j).
\end{equation}
Split the second moment at $v|t|$ and use Cauchy--Schwarz on the exterior.
For every $v>0$,
\begin{equation}\label{eq:window}
 v^2F_t(v|t|)\le \frac{M_2(t)}{t^2}
              \le v^2+K\sqrt{F_t(v|t|)}.
\end{equation}
The same inequalities hold with bars by applying the argument to the joint
law. Thus a positive lower limit of $M_2(t)/t^2$ is equivalent to a positive
lower limit of $F_t(v|t|)$ for some $v>0$. For the less immediate direction,
choose $v^2$ strictly below the lower limit and use the upper bound.
Replacing $t^2$ by $|t|$ in this argument would require control of
$M_4(t)/t^2$, which \eqref{eq:four} does not give.
\section{Eliminating the conserved part of the current}\label{sec:zero}

A zero mean displacement would allow equally large left- and right-moving
packets. We instead average the \emph{operator} $J_j$ in time, and only
then take its norm on a packet. This retains both directions of motion.

\begin{fullcurrent}[Zero ballistic current]\label{full:current}
In the lattice setting of Appendix~\ref{sec:bounds}, assume that the matrix
is real and that its law is invariant under translations of $\Z^d$.
For each basis vector $e=\delta_{x,a}$ assume that the conditional law of
$\ip e{He}$ given every other matrix entry is almost surely not a point mass.
Write $Q_0$ for orthogonal projection onto the invariant vectors of the
Heisenberg group in the trace Hilbert space defined below. Then $Q_0J_j=0$
for every $j$. On a single event of probability one, for every coordinate,
\begin{equation}\label{eq:zero}
 \underset{t\to\pm\infty}{\mathrm{s}\!-\!\lim}\, A_t(J_j)=0,\qquad
 \lim_{t\to\pm\infty}\frac{\|X_j(t)u\|}{|t|}=0
 \quad (u\in\Dom X_j).
\end{equation}
Consequently $F_t(v|t|)\to0$ for every unit vector and every $v>0$.
For initial states of finite second moment, $M_2(t)=o(t^2)$, also after
averaging for a fixed initial state.
\end{fullcurrent}

In particular this applies, at each fixed $\lambda\ne0$, to
\begin{equation}\label{eq:anderson}
 (H_\lambda u)(x)=\sum_{|y-x|=1}u(y)+\lambda\omega_x u(x)
 \quad\text{on }\ell^2(\Z^d)
\end{equation}
with independent identically distributed real $\omega_x$ of any nonconstant
law. No moments, density or spectral localisation are required. The event
may depend on $\lambda$. In the general theorem the hopping is among the
entries held fixed. A nonconstant marginal at each site would be insufficient,
as a random constant potential illustrates.

\subsection{A limit in the trace per cell}

Use the canonical space of matrices with its law $\Prob$. This is a standard
Borel setting since there are countably many real entries. Let $S_x$ translate
a vector by $x$ and let $\theta_x$ translate the environment so that
$H_{\theta_x\omega}=S_xH_\omega S_x^*$. We call a field $B$ covariant when
it obeys the same rule. The bounded measurable covariant fields, identified
up to null sets, form a von Neumann algebra $\A$. Indeed, on
$L^2(\Prob;\HH)$, where $\HH=\ell^2(\Z^d;\C^m)$, they are the decomposable
operators commuting with the simultaneous shifts of sample and cell.
Write $\chi_x$ for the projection onto cell $x$ and put
\[
 \tau(B)=\frac1m\E\Tr(\chi_0 B\chi_0),\qquad
 \langle B,C\rangle_2=\tau(B^*C),\qquad \|B\|_2^2=\tau(B^*B).
\]
Here and below $\langle B,C\rangle_2$ means the inner product in the completion
$L^2(\tau)$, and $\|B\|_\infty$ is the essential operator norm.
Stationarity and the Hilbert--Schmidt norm give
\[
 m\tau(B^*B)
 =\sum_x\E\|\chi_x B\chi_0\|_{\rm HS}^2
 =\sum_x\E\|\chi_0 B\chi_{-x}\|_{\rm HS}^2
 =m\tau(BB^*).
\]
Polarisation proves traciality. Vanishing of the first sum kills every
translated column almost surely, proving faithfulness. Normality follows
because $\tau$ is a finite sum of vector functionals.

Although $X_j$ is not covariant, translating it adds a scalar, which cancels
in $J_j$. The unitaries $\e^{\ii sH}$ are measurable covariant fields. To
see measurability, clip $D$ to bounded diagonals, use the power series there
and pass to the strong resolvent limit on the common finite-support core.
Thus $\alpha_s(B)=\e^{\ii sH}B\e^{-\ii sH}$ preserves $\tau$ and is unitary
on $L^2(\tau)$. Strong continuity on that Hilbert space follows by dominated
convergence on the origin columns of bounded fields and then density. The
same column calculation identifies the integral in \eqref{eq:position}
with the Hilbert-space average.

Fix one coordinate and abbreviate $J=J_j$. Let $Q_0$ be projection onto
$\{B:\alpha_s(B)=B\text{ for all }s\}$ in $L^2(\tau)$. Then
\begin{equation}\label{eq:mean}
 \|A_t(J)-V\|_2\longrightarrow0,\qquad V=Q_0J,\qquad t\to\pm\infty.
\end{equation}
Indeed, on invariant vectors the average is the identity. On
$B-\alpha_h(B)$ its norm is bounded by $2|h|\|B\|_2/|t|$. These differences
span a dense subspace of the orthogonal complement, as is seen by taking
orthogonals. Contraction of the averages gives both limits by density.

The limit has a bounded self-adjoint representative with
$\|V\|_\infty\le\|J\|_\infty$. Take a weak-star cluster point of the averages
in this bounded ball of $\A$ and test against $B\mapsto\tau(C^*B)$ for
$C\in\A$. Equation~\eqref{eq:mean} identifies it uniquely.
Invariance at rational times, followed by strong continuity in each sample,
implies that $V_\omega$ commutes with every spectral projection of $H_\omega$
on a full event.

\subsection{From a trace limit to all times in one sample}\label{sec:max}

Trace convergence alone would leave room for sample-dependent exceptional times. We use the one-sided almost uniform conclusion of Junge and Xu~\cite{JX} (Corollary 6.4) at $p=4$. For each sign $\epsilon=\pm1$, apply the result to the trace-preserving automorphism $\alpha_\epsilon$ and the bounded field $\int_0^1\alpha_{\epsilon s}(J)\dd s$. The discrete averages are precisely $A_{\epsilon N}(J)$. Convergence in measure identifies their limit with $V$ by \eqref{eq:mean}. There exist projections $P_k$ with
\[
 \tau(I-P_k)<2^{-k},\qquad
 \|(A_{\epsilon N}(J)-V)P_k\|_\infty\longrightarrow0 .
\]
For each column $e$ one has $\sum_k\E\|(I-P_k)e\|^2\le m\sum_k2^{-k}$. Intersecting the events for the countable basis gives strong convergence of $P_k$ to $I$ almost surely. On the common full event first take $N\to\infty$ on $P_ku$ and then $k\to\infty$, using the uniform operator bound. Fractional intervals cost at most $2\|J\|_\infty/|t|$. Taking both signs and all coordinates gives
\begin{equation}\label{eq:strong}
 A_t(J)_\omega u\longrightarrow V_\omega u
 \quad\text{for every }u\in\HH,\qquad t\to\pm\infty .
\end{equation}
Only stationarity has been used among the probabilistic assumptions.

\subsection{The velocity as a function of scaled position}
Suppress $\omega$ on this common event. By \eqref{eq:position},
$Y_t=X(t)/t$ converges to $V$ on $\Dom X$. For $z=\pm\ii$ and
$u\in\Dom X$,
\[
 \big[(Y_t-z)^{-1}-(V-z)^{-1}\big](V-z)u
       =(Y_t-z)^{-1}(V-Y_t)u\longrightarrow0 .
\]
The test inputs are dense since $V-z$ is boundedly invertible, and the
resolvents have norm at most one. Approximating continuous functions
vanishing at infinity by the algebra generated by these two resolvent
functions gives
\begin{equation}\label{eq:calc}
 \e^{\ii tH}f(X/t)\e^{-\ii tH}\ \longrightarrow\ f(V)
 \quad\text{strongly for }f\in C_0(\R),\qquad t\to\pm\infty.
\end{equation}
Now use reality. Complex conjugation $\KK$ fixes $H$ and $X$ and takes
$J$ to $-J$. Therefore $\KK A_t(J)\KK=-A_{-t}(J)$. The common limit
satisfies
\begin{equation}\label{eq:odd}
 \KK V\KK=-V .
\end{equation}
The equality of the forward and backward limits will enter once more,
when we integrate an overlap over the entire time axis.

\subsection{Changing a single site}\label{sec:pair}

We isolate the deterministic step. In this subsection the subscripts
$1,2$ label two samples, both of which may be disordered.

\begin{lemma}[Two-sided comparison]\label{lem:pair}
Let $H_2=H_1+b|e\rangle\langle e|$ for a real unit vector $e$ and
$b\in\R\setminus\{0\}$. Suppose that the $H_k$ are real self-adjoint operators
and that each bounded self-adjoint $V_k$ commutes with all spectral
projections of $H_k$. Assume \eqref{eq:calc} for the same position operator $X$ in
both samples and \eqref{eq:odd} for both velocities. Then $V_1$ and $V_2$
vanish on the common cyclic subspace generated by $e$.
\end{lemma}

\begin{proof}
Write $E_k(B)=\one_B(H_k)$ for a Borel set $B$ and define
\[
 \CC=\overline{\operatorname{span}}\{E_1(B)e:B\text{ Borel}\},\qquad
 P=\operatorname{proj}_{\CC},\qquad L=\CC^\perp.
\]
The projection $P$ commutes with the perturbation and reduces $H_1$,
hence reduces $H_2$ on the common domain. The $H_2$ cyclic space is therefore
contained in $\CC$. Reversing the argument gives equality. On $L$ the
restrictions of the two Hamiltonians and all their spectral projections
agree. In fact $\psi\in L$ exactly when the amplitude
$\ip e{\e^{-\ii tH_1}\psi}$ vanishes for every $t$, by uniqueness of the
Fourier transform of the finite measure $\ip e{E_1(\cdot)\psi}$.
At this stage we do not know that $\CC$ reduces either $V_k$.

\smallskip
\noindent\emph{Step 1. Any mixing has to match at every energy.}
For $\psi\in L$ let $u_k=PV_k\psi$. Choose a real $f\in C_0(\R)$ with
$f(s)=s$ on an interval containing both velocity spectra. Multiply
\eqref{eq:calc} on the left by $P\e^{-\ii tH_k}$ and apply it to $\psi$.
The result is
\[
 \left\|\e^{-\ii tH_k}u_k-Pf(X/t)\e^{-\ii tH_1}\psi\right\|\to0
 \quad(t\to\pm\infty).
\]
The second vector is the same for both samples. Apply this reasoning to
the common input $E_1(B)\psi=E_2(B)\psi\in L$. Since $P$ and $V_k$ each
commute with $E_k(B)$, the resulting outputs are
\begin{equation}\label{eq:match}
 w_k(t)=\e^{-\ii tH_k}E_k(B)u_k,\qquad
 \|w_1(t)-w_2(t)\|\longrightarrow0\quad(t\to\pm\infty).
\end{equation}
In particular, equality of their constant norms defines a common measure
$\eta(B)=\|E_k(B)u_k\|^2$. This argument works for every Borel set on the
already fixed pair of samples. Since $u_k\in\CC$,
$\eta\ll\mu_k$ for both site measures $\mu_k(B)=\ip e{E_k(B)e}$.

\smallskip
\noindent\emph{Step 2. The singular parts cannot carry this measure.}
Here is the rank-one separation argument~\cite{Simon}. For $\Im z>0$ put
$m_k(z)=\ip e{(H_k-z)^{-1}e}$. Applying the resolvent identity between
two copies of $e$ gives $m_2=m_1-bm_1m_2$, whence
\begin{equation}\label{eq:rank}
 m_2=\frac{m_1}{1+bm_1},\qquad
 \Im m_2=\frac{\Im m_1}{|1+bm_1|^2}
 \le\frac{1}{b^2\Im m_1}.
\end{equation}
Write $\mu_{k,\sing}$ for the part singular to Lebesgue measure.
At $\mu_{k,\sing}$-almost every $E$, differentiation of Lebesgue measure
with respect to $\mu_k$ gives $2r/\mu_k([E-r,E+r])\to0$. But
\[
 \Im m_k(E+\ii r)=\int\frac{r}{(x-E)^2+r^2}\dd\mu_k(x)
 \ \ge\ \frac{\mu_k([E-r,E+r])}{2r}.
\]
Thus the two singular measures are carried by disjoint divergence sets
by \eqref{eq:rank}. Any singular part of $\eta$ would be dominated in the
sense of absolute continuity by both singular measures. Hence
$\eta=q(E)\dd E$.

\smallskip
\noindent\emph{Step 3. The absolutely continuous parts cannot match twice.}
In the cyclic representation of $H_k$ on $L^2(\mu_k)$ the vector $e$
is $1$ and $u_k$ is a function $g_k$ vanishing on the singular part.
Writing $\rho_k=\mathrm d\mu_{k,\ac}/\mathrm dE$ gives
\[
 q=|g_1|^2\rho_1=|g_2|^2\rho_2\quad\text{almost everywhere}.
\]
Fix $N$ and any Borel subset $B$ of
$D_N=[-N,N]\cap\{\rho_1\le N,\ \rho_2\le N\}$, using Borel versions.
For $w_k$ in \eqref{eq:match},
\[
 h_k(t)=\ip e{w_k(t)}=\int_B\e^{-\ii tE}g_k(E)\rho_k(E)\dd E,\qquad
 \int_B |g_k\rho_k|^2\dd E\le N\eta(B).
\]
The Fourier integrands are also in $L^1$ by Cauchy--Schwarz for the finite
measure $\mu_k$. Plancherel gives $\int_\R|h_k|^2\dd t\le2\pi N\eta(B)$.
The bounded energy cut puts both $w_k(t)$ in the common operator domain.
Differentiation with our inner-product convention yields
\begin{equation}\label{eq:overlap}
 \frac{\mathrm d}{\mathrm dt}\ip{w_1(t)}{w_2(t)}
 =-\ii\ip{w_1(t)}{(H_2-H_1)w_2(t)}
 =-\ii b\,\overline{h_1(t)}h_2(t).
\end{equation}
The derivative is integrable. By \eqref{eq:match} the complex overlap
tends to $\eta(B)$ at \emph{both} ends, since its difference from
$\|w_1(t)\|^2$ is bounded by $\sqrt{\eta(B)}\|w_2(t)-w_1(t)\|$.
Integrate \eqref{eq:overlap} and apply Plancherel again to obtain
\[
 0=2\pi\int_B\overline{g_1(E)\rho_1(E)}\,g_2(E)\rho_2(E)\dd E.
\]
This holds for every subset $B$ of $D_N$. It forces the complex integrand
to vanish there almost everywhere, even if its phase varies with $E$.
The sets $D_N$ exhaust the line up to a null set. The modulus of the
integrand is $q\sqrt{\rho_1\rho_2}$, strictly positive almost everywhere
on $\{q>0\}$. Hence $\eta=0$.

\smallskip
\noindent\emph{Step 4. On the remaining channel, reality decides the sign.}
We have proved $PV_k(I-P)=0$. Self-adjointness gives the other off-diagonal
block, so $\CC$ reduces $V_k$. A bounded operator on $L^2(\mu_k)$ commuting
with every indicator is multiplication by its value on $1$. Indeed this
holds first on simple functions, and testing indicators bounds the multiplier
by the operator norm. Self-adjointness makes that multiplier real. Since
$e$ and the spectral projections are real, conjugation on $\CC$ corresponds
to ordinary complex conjugation of functions. Thus $\KK V_k\KK=V_k$ on
$\CC$. Equation~\eqref{eq:odd} forces $V_k|_{\CC}=0$.
\end{proof}

\paragraph{Scope of the formal check.}
The Lean declaration \texttt{TransportI.zero\_ballistic} covers the general result in this appendix, including the almost-sure statement in both time directions. The scalar specialisation \texttt{Ballistic.physical\_iid} uses the law of $\lambda\omega_x$ for the diagonal, with fixed hopping. For $\lambda\ne0$ this law remains nondegenerate. The scalar specialisation and the separate dominated-convergence argument for the averaged exterior probability lie outside the general target used for the independent statement comparison.

\subsection{Returning to the random operator}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:current}]
Take the single full event constructed above, with versions fixed for
the bounded fields. All required strong limits can be tested on a countable
basis and at rational times by continuity. Fix $e$ and disintegrate the law
over all entries except $\ip e{He}$. For almost every fixed remainder the
section of the event has conditional probability one. Since the conditional
law is not a point mass, this section contains at least two distinct values.
For each good value choose a different good value in the same section.
Lemma~\ref{lem:pair} kills $V_je$ at the first value for every $j$.
This is a statement about every value in that section, so no measurable
selection of a partner is necessary. It also covers a law with just two atoms.

Integrate back and intersect over the countably many $e$. The bounded fields
$V_j$ vanish almost surely, hence also in $L^2(\tau)$. Equations
\eqref{eq:strong} and \eqref{eq:position} prove \eqref{eq:zero}.
Sum the squared coordinate norms to get $M_2(t)/t^2\to0$.
For a fixed initial vector with finite second moment, the bound
$\|X_j\psi_t\|/|t|\le\|X_j\psi\|/|t|+b_j\|\psi\|$ permits disorder
averaging. For such vectors Markov's inequality gives the exterior result.
For arbitrary $\psi$, approximate it in norm by finite-support vectors.
The projected evolution has norm at most one, uniformly in $v,t$.
This proves the assertion simultaneously for all states and speeds.
\end{proof}

\section{One position measurement and the conductivity atom}\label{sec:test}

\subsection{A binary decision from a site launch}
For the launch $\delta_0$ in \eqref{eq:anderson} write
$P_t^0,P_t^{\lambda,\omega}$ for the two position laws. We take
$d_{\rm TV}(P,Q)=\sup_B|P(B)-Q(B)|$, with maximum value one, and put
\[
 D_t^{\lambda,\omega}=d_{\rm TV}(P_t^0,P_t^{\lambda,\omega}),\qquad
 \bar D_t^\lambda=d_{\rm TV}(P_t^0,\E_\omega P_t^{\lambda,\omega}).
\]
The latter average is taken before the supremum.

\begin{corollary}\label{cor:test}
For every fixed $\lambda\ne0$, as $t\to+\infty$,
$D_t^{\lambda,\omega}\to1$ almost surely and $\bar D_t^\lambda\to1$.
Given $\epsilon>0$ there is a fixed $v>0$ such that choosing the clean
lattice exactly when $R_t>vt$ eventually gives both error probabilities
below $\epsilon$ for almost every sample. Moreover,
\begin{equation}\label{eq:limits}
 \lim_{\lambda\to0,\,\lambda\ne0}\lim_{t\to\infty}\bar D_t^\lambda=1,
 \qquad
 \lim_{t\to\infty}\lim_{\lambda\to0}\bar D_t^\lambda=0 .
\end{equation}
\end{corollary}
\begin{proof}
Use the Fourier transform $\widehat u(k)=\sum_x u(x)\e^{-\ii k\cdot x}$
on the torus with normalised Lebesgue measure $\dd k/(2\pi)^d$.
The initial transform is constant and the free dispersion is
$\varepsilon(k)=2\sum_j\cos k_j$. Multiplication by
$\e^{\ii\xi\cdot X/t}$ translates the argument of the transform by $-\xi/t$.
The free characteristic function of position divided by $t$ is
\[
 \int_{[-\pi,\pi]^d}
 \exp\{\ii t[\varepsilon(k)-\varepsilon(k-\xi/t)]\}
 \,\frac{\mathrm d k}{(2\pi)^d}
 \longrightarrow
 \int_{[-\pi,\pi]^d}\e^{\ii\xi\cdot\nabla\varepsilon(k)}
 \,\frac{\mathrm d k}{(2\pi)^d}.
\]
Dominated convergence and the continuity theorem give the limiting
velocity law. Its speed has no atoms, by conditioning on all but the first
coordinate. In this representation $J_j$ is multiplication by
$\partial_j\varepsilon$, hence commutes with $H_0$. Thus $A_t(J_j)=Q_0J_j=J_j$
at zero disorder. Parity gives zero mean displacement while differentiating
the evolved transform gives the exact free
second moment $t^2\int|\nabla\varepsilon|^2\dd k/(2\pi)^d=2dt^2$.

In the clean sample the limiting error at $0<v<2$ is
\begin{equation}\label{eq:free}
 \Pr(|\nabla\varepsilon(k)|\le v)
 \le\prod_{j=1}^d\Pr(2|\sin k_j|\le v)
 =\left[\frac2\pi\arcsin(v/2)\right]^d.
\end{equation}
The implication is from the ball to the coordinate box, and the product
uses independence of the uniform coordinates. For $d=3$, $v=1/2$ the
bound is $0.0041625004\ldots$, so the limiting exterior probability
exceeds $99.5\%$. In any dimension $v=0.03$ already gives an error
bound below $0.00955$. In the disordered sample
the error is $F_t^{\lambda,\omega}(vt)$, which tends to zero by
Theorem~\ref{thm:current}, also in expectation by bounded convergence.
Choose $v$ first to make \eqref{eq:free} strictly below $\epsilon$.
The required time may depend on $v$, $\lambda$ and the sample. Evaluating
the total variation supremum on the exterior gives a lower bound of one
minus the sum of the two errors. Letting $v\downarrow0$ after the time
limit proves both separations. For the averaged law the resulting time
threshold is deterministic.

For the other order of limits fix a configuration with finite diagonal
entries. On each finite-support vector $u$ we have $H_\lambda u\to H_0u$.
The resolvent test used before \eqref{eq:calc}, now on
$(H_0-z)u$ for this core, proves strong resolvent convergence.
In particular $\e^{-\ii tH_\lambda}\delta_0\to\e^{-\ii tH_0}\delta_0$
in norm at fixed $t$. To see this using only $C_0$ calculus, multiply the
exponential by a continuous compactly supported cutoff equal to one on
the free spectrum. The omitted vector has norm tending to zero by the
same cutoff convergence. For any projection $P$ and unit vectors $u,w$,
$|\ip u{Pu}-\ip w{Pw}|\le2\|u-w\|$. This bound is uniform over all
position regions. Bounded convergence therefore proves the second limit.
For $|\omega_x|\le1$ Duhamel's formula gives the explicit bound
$D_t^{\lambda,\omega}\le 2|\lambda||t|$ on any finite interval.
\end{proof}

\subsection{Which part of the conductivity vanishes?}
Let $\alpha_s=\e^{\ii s\LL}$ on $L^2(\tau)$ and use $J=J_1$.
The current spectral measure $\sigma(B)=\|\one_B(\LL)J\|_2^2$ satisfies
\[
 \sigma(\{0\})=\|Q_0J\|_2^2=0 .
\]
This identity holds under the assumptions of Theorem~\ref{thm:current}.
To relate it to the convention in Klein and M\"uller~\cite{KM} (Remark 6),
specialise to the scalar i.i.d.\ Anderson model with a bounded, compactly
supported single-site density. On bounded covariant fields their
Hilbert norm squared is $\E\|B_\omega\delta_0\|^2$. The time averages of
$J$ thus have exactly the same Hilbert-space limit there. In particular
the projection of $J$ onto their invariant subspace is zero by the mean
ergodic theorem.

For clarity, the conductivity formula we use from
Ref.~\cite{KM2}, Eqs.~(1.29)--(1.33), is the following. Write $H_L$ for left
multiplication by $H$, $f_\mu^\theta(E)=(1+\e^{(E-\mu)/\theta})^{-1}$
for $\theta>0$, and
\[
 \Psi(B)=\pi\ip{J}{Q_0\one_B(H_L)J}_2,\qquad
 \Sigma_\mu^\theta
 =\left(\int -(f_\mu^\theta)'(E)\dd\Psi(E)\right)\delta_0
    +\Gamma_\mu^\theta,\qquad
 \Gamma_\mu^\theta(\{0\})=0 .
\]
Here $\delta_0$ is a frequency atom. At zero temperature the coefficient
is the Lebesgue density of $\Psi$ at $\mu$, with the corresponding
almost-everywhere qualification, and $\Gamma_\mu^0(\{0\})=0$.
Moving the orthogonal projection $Q_0$ to the first slot gives $\Psi=0$.
Thus the zero-frequency atom vanishes for every $\mu$ at positive
temperature and for Lebesgue-almost every $\mu$ at zero temperature.
This deduction concerns the atom alone. For a lower bound on a regularised response under additional hypotheses, see Ref.~\cite{Goel}, Eq.~(1.10).

\section{Escape from every sublinear interval on a scalar line}\label{sec:line}

For a self-adjoint $H$,
write $\HH_{\ac}(H)$ for the subspace of vectors whose scalar spectral
measures are absolutely continuous with respect to Lebesgue measure, and
$P_{\ac}$ for the orthogonal projection onto it.

What room does Theorem~\ref{thm:current} leave for an absolutely continuous
packet? Fix a sample of \eqref{eq:anderson} on the event of
Theorem~\ref{thm:current} with $\lambda\ne0$. For a unit vector $\psi\in\HH_{\ac}(H_\lambda)$ each site amplitude tends to zero by the Riemann--Lebesgue lemma applied to its cross
spectral measure with that site. This measure is absolutely continuous by
spectral Cauchy--Schwarz. A fixed ball contains finitely many sites and
$\Pr(R_t\ge v|t|)\le F_t(v|t|/2)$. Consequently, for every fixed $L,v>0$,
\begin{equation}\label{eq:shell}
 \Pr(L<R_t<v|t|)\longrightarrow1 .
\end{equation}
This argument by itself gives no existence statement. On a scalar line with bounded potential,
the next theorem rules out such behaviour without a randomness assumption.

\begin{fullline}[Escape at individual times]\label{full:line}
Let $U$ be bounded and real. On $\ell^2(\Z)$ take
$(Hu)(x)=u(x-1)+u(x+1)+U(x)u(x)$. On $L^2(\R)$ take
$H=-\partial_x^2+U$ on $H^2(\R)$, with $U$ measurable.
For every $a\in\HH_{\ac}(H)$ and every $r(t)\ge0$ with $r(t)=o(|t|)$,
\begin{equation}\label{eq:escape}
 \lim_{|t|\to\infty}\|\one_{\{|X|\le r(t)\}}\e^{-\ii tH}a\|=0 .
\end{equation}
For a unit vector $\psi$ let $\alpha=\|P_{\ac}\psi\|^2$. Then
\begin{equation}\label{eq:mixed}
 \liminf_{|t|\to\infty}F_t(r(t))\ge\alpha .
\end{equation}
If $\alpha>0$, some $v>0$ satisfies $F_t(v|t|)\ge\alpha/2$ for all
sufficiently large $|t|$. In particular $\liminf M_2(t)/t^2>0$.
If also $\psi\in\Dom X$ and, in the continuum, $\psi\in H^1(\R)$,
then $M_2(t)/t^2$ is bounded above for large $|t|$.
\end{fullline}

\paragraph{Scope of the formal check.}
The Lean declaration \texttt{FinishII.finished} proves \texttt{TargetII.TheoremII}, the archived statement for the two scalar models above. It includes the lower bound for arbitrary absolutely continuous weight and the stated moment conclusions on their respective domains. The code retains its original numbering.

The issue in \eqref{eq:escape} is uniformity. A vector detecting a return
at time $t$ can be chosen after seeing the entire evolved packet at that
time. Vanishing of inner products against each fixed vector would not
exclude such returns. We first prove an estimate that permits a different
test at every time.

\subsection{Uniform cancellation in energy}

\begin{lemma}[Polynomial tests]\label{lem:poly}
Let $\dd\nu=w(E)\dd E$ be finite and positive on a compact interval $I$,
where $w\ge0$ may vanish. If $h\in L^2(\nu)$ and $n(t)=o(|t|)$ is a
nonnegative integer, then
\begin{equation}\label{eq:poly}
 \sup_{\substack{\deg p\le n(t)\\\|p\|_{L^2(\nu)}\le2}}
 \left|\int_I\e^{-\ii tE}h(E)\overline{p(E)}\dd\nu(E)\right|
 \longrightarrow 0 .
\end{equation}
The polynomials may have complex coefficients.
\end{lemma}
\begin{proof}
For $L>0$ clip the real and imaginary parts of $p$ separately to
$[-L,L]$, obtaining $p_L$. Then
$|p-p_L|\le |p|\one_{\{|p|>L\}}$ and $\nu\{|p|>L\}\le4/L^2$.
Cauchy--Schwarz bounds the clipping error by
\[
 2\left(\int_{\{|p|>L\}}|h|^2\dd\nu\right)^{1/2}.
\]
This tends to zero uniformly in $p$ by absolute continuity of the integral.
The estimate is with respect to $\nu$ itself, so even very small values
of the weight cause no loss.

Each real component has at most $n+1$ intervals of monotonicity, by
counting the zeros of its derivative and treating constants separately.
Clipping preserves monotonicity on each interval. Thus
$\|p_L\|_\infty\le\sqrt2 L$ and $\Var_I(p_L)\le4L(n+1)$.
Since $hw\in L^1(I,\dd E)$, replace it by $g\in C^1(I)$ at cost at most
$\sqrt2L\|hw-g\|_1$. Integration by parts against $g\overline{p_L}$ costs
at most
\[
 \frac L{|t|}
 \left(2\sqrt2\|g\|_\infty+\sqrt2\|g'\|_1+
                         4(n+1)\|g\|_\infty\right).
\]
The first term accounts for both endpoints. Choose $L$ to control the
clipping error, then $g$ at that fixed $L$, and finally $|t|$ large.
These choices are independent of the test polynomial.
\end{proof}

\subsection{How many oscillations can a local test resolve?}

Cut the line into two half-lines. We first work on one of them, with the
coordinate measured outwards from the cut. Write $H_+$ for the half-line
operator and $\mathcal U$ for its endpoint spectral transform. We need
a scalar measure $\mu$ such that $\mathcal U$ is an isometry into
$L^2(\mu)$ and carries spectral projections to multiplication by indicators.
We give both constructions to fix the normalisation.

\paragraph{Lattice.}
Number the sites $0,1,\ldots$ and put $\delta_{-1}=0$. The identity
\[
 \delta_{j+1}=(H_+-U(j))\delta_j-\delta_{j-1}
\]
shows inductively that $\delta_j=p_j(H_+)\delta_0$ with $p_j$ monic of
degree $j$. Therefore $\delta_0$ is cyclic and its spectral measure
provides $\mu$. Every test supported on the first $n+1$ sites has transform
a polynomial of degree at most $n$.

\paragraph{Continuum.}
Use the Dirichlet domain $H^2(0,\infty)\cap H_0^1(0,\infty)$.
For $z\in\C$ solve
\[
 -s''+Us=zs,\quad s(z,0)=0,\quad s'(z,0)=1,\qquad
 s(z,x)=x+\int_0^x(x-y)(U(y)-z)s(z,y)\dd y .
\]
On compact $x$-intervals and $z$-disks, successive Volterra iterates
converge uniformly by the factorial bound for ordered integrals. In
particular $s$ is entire in $z$. The first-order system for $(s,s')$
has coefficient matrix bounded by a constant $C_B$ on $|z|\le2B$.
Gronwall's inequality gives $|s(z,x)|\le C_B\e^{C_B x}$ there.
For a compactly supported test $v$ set
\begin{equation}\label{eq:endpoint}
 (\mathcal Uv)(z)=\int_0^\infty s(z,x)v(x)\dd x .
\end{equation}

We construct the measure for \eqref{eq:endpoint} directly. For the regular
endpoint theory see~Ref.~\cite{Teschl}, Sec.~9.3. Impose a second Dirichlet
condition at $L$ and call the resulting interval operator $H_L^D$.
Its resolvent is compact by the compact embedding on a bounded interval.
The normalised eigenfunctions are $s(E_j,\cdot)/\|s(E_j,\cdot)\|_{(0,L)}$
up to sign, by uniqueness of the initial-value problem. Put
\[
 \mu_L=\sum_j\|s(E_j,\cdot)\|_{L^2(0,L)}^{-2}\delta_{E_j}.
\]
For $v$ supported inside $[0,L]$, its interval spectral measure is
$|\mathcal Uv|^2\mu_L$. Extend $H_L^D$ by a decoupled Dirichlet operator
on $(L,\infty)$. The extended operators converge to $H_+$ in strong
resolvent sense. Indeed they eventually agree on each member of the core
of compactly supported smooth functions on $[0,\infty)$ vanishing at zero.
This is a core by odd extension, smooth approximation and cutoff in $H^2$,
since $U$ is bounded. The resolvent calculation before \eqref{eq:calc}
applies on that core.

Fix a compact energy interval $I$. There is a compactly supported test $v_0$ whose
transform is bounded away from zero on a neighbourhood of $I$.
The integral equation gives $s(E,x)=x+O_I(x^3)$ uniformly near zero, so
one can use the indicator of a sufficiently short interval next to zero.
For each continuous $\phi$ supported in that neighbourhood with compact
support, the finite-interval spectral identity gives
\[
 \int\phi\dd\mu_L
 =\int\frac{\phi}{|\mathcal Uv_0|^2}\dd\mu^{v_0}_{H_L^D}
 \longrightarrow
 \int\frac{\phi}{|\mathcal Uv_0|^2}\dd\mu^{v_0}_{H_+},
\]
where $\mu_C^v(B)=\ip v{\one_B(C)v}$. The right-hand sides define
locally finite measures that agree on overlaps by uniqueness of the
limit. Denote the resulting measure by $\mu$. For any compactly supported test $v$,
pass to the limit with $\phi|\mathcal Uv|^2$ to obtain
$\mu_{H_+}^v=|\mathcal Uv|^2\mu$. Exhaustion gives the isometry, which
extends by density. Polarisation gives
$\mathcal U^*\one_B\mathcal U=\one_B(H_+)$ for all Borel $B$.
In particular $\|\one_B\mathcal Uv-\mathcal U\one_B(H_+)v\|^2=0$
on expanding the square. This proves exactly the intertwining needed here.

\paragraph{Uniform polynomial approximation.}
Take $I\subset[-B,B]$ with $B>1$. For any unit test $v$ supported on
$[0,R]$, \eqref{eq:endpoint} and Cauchy--Schwarz give
\[
 \sup_{|z|\le2B}|(\mathcal Uv)(z)|
 \le C_B\sqrt{1+R}\,\e^{C_B R}.
\]
For its Taylor polynomial $p$ at zero through degree $n$, Cauchy's
coefficient bound and the geometric tail on $I$ give
\begin{equation}\label{eq:taylor}
 \sup_{E\in I}|(\mathcal Uv)(E)-p(E)|
 \le C_B\sqrt{1+R}\,\e^{C_B R}2^{-n}.
\end{equation}
For $R=o(|t|)$ take $n=\lceil D(1+R)+\sqrt{|t|}\rceil$ with
$D>C_B/\log 2$. Then $n=o(|t|)$ and the right-hand side tends to zero
uniformly in $v$, even when $R$ stays bounded.

\subsection{From half-lines to arbitrary spectral mixtures}
\begin{proof}[Proof of Theorem~\ref{thm:line}]
First take $a\in\HH_{\ac}(H_+)$ with spectral support in a compact
interval $I$. Write $\nu=\mu_{\ac}|_I$, $h=\mathcal Ua$ on its absolutely
continuous part. The transform of $a$ vanishes $\mu$-almost everywhere on
the singular component because its spectral measure is $|\mathcal Ua|^2\mu$.
For a unit test $v$ supported within distance $R$ of the endpoint,
\[
 \ip v{\e^{-\ii tH_+}a}=
 \int_I\e^{-\ii tE}h(E)\overline{(\mathcal Uv)(E)}\dd\nu(E).
\]
The transformed test has $L^2(\nu)$ norm at most one. In the lattice case apply
Lemma~\ref{lem:poly} directly with degree $\lfloor R\rfloor$.
In the continuum, \eqref{eq:taylor} and finiteness of $\nu$ give
$\|\mathcal Uv-p\|_{L^2(\nu)}=o(1)$ uniformly. Hence $\|p\|_{L^2(\nu)}\le2$
eventually and the pairing error is bounded by $\|h\|_{L^2(\nu)}o(1)$.
For $R=o(|t|)$ the supremum of these pairings in modulus tends to zero.
By duality that supremum is exactly the norm of the evolved vector in the
interval. Removing the energy cutoff costs at most
$\|\one_{I^c}(H_+)a\|$, uniformly in time and radius. Exhaust the energy
line by compact intervals.

For the full lattice delete the bond between $-1$ and $0$. In the continuum
impose a Dirichlet condition at zero on both sides. Denote the direct sum
by $H_D$. For $c$ large enough that $H+c,H_D+c\ge I$,
\begin{equation}\label{eq:cut}
 \operatorname{rank}\big[(H+c)^{-1}-(H_D+c)^{-1}\big]\le2 .
\end{equation}
On the lattice this follows from the resolvent identity and the rank of
the deleted bond. In the continuum, every vector in the range solves
$-u''+(U+c)u=0$ on each open half-line and belongs to $H^2$ separately
there. Any two such solutions on one side have constant Wronskian. Along
a sequence tending to that infinity, both solutions and their first
derivatives tend to zero by square integrability. The Wronskian vanishes,
so there is at most one independent solution on each side. This proves
\eqref{eq:cut}.

The resolvent difference at $\ii$ is also of finite rank by the resolvent identity. The trace-class scattering theorem for resolvent differences~\cite{Scattering} (Sec.~1, Eq.~(1.3)), applied in both time directions, gives for
each sign a vector $a_\pm\in\HH_{\ac}(H_D)$ whose evolution differs from
$\e^{-\ii tH}a$ by $o(1)$ in norm in that direction. Each component of
$a_\pm$ is absolutely continuous on its half-line, since the full spectral
measure is the sum of the two positive component measures. The part of
$[-r(t),r(t)]$ on either side lies within $r(t)+1$ of its endpoint.
The half-line result and contractivity of the spatial projection prove
\eqref{eq:escape}.

For a general state write $a=P_{\ac}\psi$, $a_t=\e^{-\ii tH}a$ and
$Q_t=\one_{\{|X|>r(t)\}}$. Spectral components need not be orthogonal
after spatial projection. Instead use
\[
 \ip{Q_ta_t}{Q_t\psi_t}
 =\ip a\psi-\ip{(I-Q_t)a_t}{(I-Q_t)\psi_t}
 \longrightarrow\|a\|^2 .
\]
The modulus on the left is at most $\|a\|\sqrt{F_t(r(t))}$.
This proves \eqref{eq:mixed}, including the trivial case $a=0$.

Suppose $\alpha>0$ and every $v>0$ fails the asserted eventual bound.
Choose $t_j$ with strictly increasing $|t_j|\to\infty$ and
$F_{t_j}(|t_j|/j)<\alpha/2$. Set $r(t_j)=|t_j|/j$ and set $r(t)=0$
elsewhere. This is a sublinear radius, contradicting \eqref{eq:mixed}.
For the resulting fixed $v$ we have
$M_2(t)/t^2\ge v^2F_t(v|t|)\ge v^2\alpha/2$ at all late times.

The lattice upper bound follows from \eqref{eq:position}. In the continuum
write
\[
 B_\psi^2=\|\psi'\|^2+\int_\R(U+\|U\|_\infty)|\psi|^2\dd x .
\]
This nonnegative quadratic form is conserved by the spectral theorem,
so $\|\partial_x\psi_t\|\le B_\psi$. For the bounded clipped coordinate
$X_R$ of Appendix~\ref{sec:bounds}, differentiating first on $H^2$ and
integrating by parts gives
\[
 \left|\frac{\mathrm d}{\mathrm dt}\|X_R\psi_t\|^2\right|
 \le 4\|X_R\psi_t\|\|\partial_x\psi_t\|.
\]
Indeed the real potential and the $X_R^2|\partial_x\psi_t|^2$ term
have zero imaginary part, and $|X_R'|\le1$ almost everywhere.
Integrate for $(\|X_R\psi_t\|^2+\delta^2)^{1/2}$ and let $\delta\downarrow0$.
Approximation in $H^1$ at fixed $R$ extends the estimate to the form domain.
Monotone convergence as $R\to\infty$ yields
$\|X\psi_t\|\le\|X\psi\|+2|t|B_\psi$, as required.
\end{proof}

\paragraph{Scope of the conclusion.}
For purely absolutely continuous spectrum and a nonzero normalised state
on the stated domains, $\|X\psi_t\|$ is bounded above and below by positive
multiples of $|t|$ for all large $|t|$. The upper and lower second-moment exponents
$\limsup$ and $\liminf$ of $\log M_2(t)/(2\log|t|)$ both equal one.
This gives the norm-growth and second-moment exponent conclusions in the setting of Open Question~4
of Damanik, Malinovitch and Young~\cite{DMY}. There is no time average in
\eqref{eq:escape}. Neither convergence of $M_2(t)/t^2$ nor a limiting
velocity operator follows from these estimates alone.

\paragraph{Where the two theorems meet.}
For a bounded i.i.d.\ Anderson potential on $\Z$ at fixed nonzero coupling,
Theorem~\ref{thm:current} gives $M_2(t)/t^2\to0$ for each site launch on a
single full event. Theorem~\ref{thm:line} then forces $P_{\ac}\delta_x=0$
at every site, hence $P_{\ac}=0$. This argument leaves singular continuous
spectrum undecided. In higher dimensions there is no scalar endpoint
recursion of the kind used here.

\section{Linear mean square from finite chains}\label{sec:chains}

The first two theorems concern what a packet does in a given sample.
Here we change the order of operations. Each sample will confine every
site launch, and we ask what one sees after averaging the measurements
over samples.

\begin{fullchains}[Confinement and linear growth]\label{full:chains}
Cut $\Z$ into finite chains with unit hopping inside and zero hopping
across cuts. Use the stationary version of independent chain lengths
with law $\mu_n=n^{-3}/\zeta(3)$ for $n\ge1$, and launch at the origin.
The diagonal is either zero or random. In the latter case, conditional
on all lengths, choose independent fair signs at all sites and multiply
each sign by $n^{-2}$ in a chain of length $n$. Hold these values fixed. In both cases
the law is stationary and ergodic. Every site launch is confined for all
time almost surely, yet
\begin{equation}\label{eq:slope}
 \lim_{t\to\infty}\frac{\Mbar(t)}{t}=c,\qquad
 c=\frac{168\zeta(3)}{\pi^5}.
\end{equation}
When $\Mbar(t)>0$, define the fraction of the joint second moment
contributed by distances greater than $r$ by
\[
 \Sbar_t(r)=\frac{\E[R_t^2\one_{\{R_t>r\}}]}{\Mbar(t)} .
\]
For every $r(t)\to\infty$ with $r(t)=o(t)$,
\begin{equation}\label{eq:split}
 \Fbar_t(r(t))\longrightarrow0,\qquad
 \Sbar_t(r(t))\longrightarrow1.
\end{equation}
The signed model satisfies the conditional hypothesis of
Theorem~\ref{thm:current}.
\end{fullchains}
The cuts are essential to this construction. The result makes no assertion
of linear growth for the connected Anderson Hamiltonian.

For example, taking $r(t)=\sqrt{32t}$ in Eq.~\eqref{eq:split} gives the two quantities displayed above Fig.~\ref{fig:two}(c).

\subsection{The chain containing a typical site}
Let $\mathcal P$ be the product law of a two-sided sequence of chains
$\xi=(\xi_j)_{j\in\Z}$, carrying lengths $n_j$ and, when present, their sign
lists. Write $\sigma$ for the left shift of the sequence. Mark a site
$k\in\{1,\ldots,n_0\}$ of chain zero and use the probability measure
\begin{equation}\label{eq:mark}
 \frac{\mathcal P(\mathrm d\xi)}{\E_{\mathcal P}n_0}
       \sum_{k=1}^{n_0}\delta_k(\mathrm dk).
\end{equation}
Moving the origin one site to the right sends $(\xi,k)$ to $(\xi,k+1)$
for $k<n_0$ and to $(\sigma\xi,1)$ at $k=n_0$. In the integral of a
test function the latter term restores exactly the missing first mark,
by shift invariance of $\mathcal P$. This proves stationarity.
The indicator of an invariant event is constant along the marks of each
chain and at mark one is invariant under $\sigma$. Independence makes
the chain shift ergodic, so the event has probability zero or one.
The matrix field is a factor of this process, hence also ergodic.

Now $\E_{\mathcal P}n_0=\zeta(2)/\zeta(3)$. The chain length $N$ at the
origin therefore has the size-biased law
\begin{equation}\label{eq:size}
 \pi_n=\Pr(N=n)=\frac{n\mu_n}{\E_{\mathcal P}n_0}
               =\frac1{\zeta(2)n^2},
\end{equation}
and the mark is uniform given $N=n$. All chains are finite almost surely.
The Hamiltonian is a direct sum over chains, so $R_t<N$ at every time.
In the signed model the bonds determine the entire partition. Conditional
on it the signs are independent. Even after fixing every other entry, the
remaining diagonal takes the two values $\pm N^{-2}$ with equal probability
at the origin, and similarly at every other site.

\subsection{The clean finite chain}
Let $H_n$ be the adjacency matrix on $\{1,\ldots,n\}$ with open ends and
$X$ its coordinate matrix. Average over the launch site $y$,
\[
 m_n(t)=\frac1n\sum_{x,y=1}^n(x-y)^2
               |\ip{\delta_x}{\e^{-\ii tH_n}\delta_y}|^2 .
\]
The numerator is the squared Hilbert--Schmidt norm of
$[X,\e^{-\ii tH_n}]$, equivalently of $X(t)-X$.
With $h=n+1$, the orthonormal eigenvectors and eigenvalues are
\[
 \phi_j(x)=\sqrt{2/h}\sin(\pi jx/h),\qquad E_j=2\cos(\pi j/h),
 \qquad 1\le j\le n .
\]
Indeed the sine vanishes at both fictitious endpoints $0,h$ and the
addition formula gives the eigenvalue. Summing the squared sine gives
$h/2$ and the eigenvalues are distinct. Put $X_{jk}=\ip{\phi_j}{X\phi_k}$.
In this basis
\begin{equation}\label{eq:hs}
 m_n(t)=\frac2n\sum_{j,k=1}^n |X_{jk}|^2
                    [1-\cos((E_j-E_k)t)] .
\end{equation}

For $j\ne k$ write $q=|j-k|$ and
$C_\ell=\sum_{x=1}^{h-1}x\cos(\pi\ell x/h)$.
The product of sines gives $X_{jk}=(C_q-C_{j+k})/h$.
For $z=\e^{\ii\pi\ell/h}\ne1$, differentiating the geometric sum gives
\[
 \sum_{x=1}^{h-1}xz^x=\frac{z-hz^h+(h-1)z^{h+1}}{(1-z)^2}.
\]
Using $z^h=(-1)^\ell$, $\Re(1-z)^{-1}=1/2$ and
$z/(1-z)^2=-\tfrac14\csc^2(\pi\ell/(2h))$ gives
$C_\ell=-h/2$ for even $\ell$ and
$C_\ell=h/2-\tfrac12\csc^2(\pi\ell/(2h))$ for odd $\ell$.
Thus $X_{jk}=0$ for even nonzero $q$, whereas for odd $q$,
\begin{equation}\label{eq:xjk}
 X_{jk}=\frac1{2h}\left[
 \csc^2\!\left(\frac{\pi(j+k)}{2h}\right)
 -\csc^2\!\left(\frac{\pi q}{2h}\right)\right].
\end{equation}
The diagonal $h/2$ drops out of \eqref{eq:hs}. Since both $j+k$ and
$2h-j-k$ are at least $q$, the first cosecant square in \eqref{eq:xjk}
is no larger than the second. Using $\sin(\pi q/(2h))\ge q/h$ gives
\begin{equation}\label{eq:qbound}
 |X_{jk}|/n\le h/(2nq^2)\le q^{-2}.
\end{equation}

\subsection{Taking the two scaling limits in order}
First let $n\to\infty$ with $t/n\to s\in(0,\infty)$. For fixed odd
$q>0$ set $k=j+q$. Along $j/h\to u\in(0,1)$ one has
\[
 \frac{X_{j,j+q}}n\to-\frac2{\pi^2q^2},\qquad
 n(E_j-E_{j+q})=
 4n\sin\!\left(\frac{\pi(2j+q)}{2h}\right)
       \sin\!\left(\frac{\pi q}{2h}\right)\to2\pi q\sin(\pi u).
\]
The convergence is uniform away from the endpoints in $u$. In the
normalised sum \eqref{eq:hs} the missing endpoint strips have arbitrarily
small contribution by \eqref{eq:qbound}, and each fixed $q$ contributes
at most $8/q^4$, including both orders of $j,k$. Riemann summation in $j$
and then dominated summation in $q$ give
\begin{align}
 \frac{m_n(t)}{n^2}&\longrightarrow f(s)
    =\frac{16}{\pi^4}\sum_{\substack{q\ge1\\ q\ {\rm odd}}}
               \frac{1-J_0(2\pi q s)}{q^4}, \label{eq:profile}\\
 J_0(z)&=\int_0^1\cos(z\sin(\pi u))\dd u .\nonumber
\end{align}
Here $J_0$ is the Bessel function of order zero. The factor $16$ comes
from the factor two in \eqref{eq:hs}, the two orders of the indices and
the square of $2/\pi^2$. The series converges uniformly and $f$ is continuous.

For the second limit, the bounds $R_t<n$ and
$\|\ii[H_n,X]\|\le2$ imply
\begin{equation}\label{eq:envelope}
 0\le m_n(t)\le\min(n^2,4t^2).
\end{equation}
Indeed \eqref{eq:position} gives
$\|(X(t)-X)\delta_y\|\le2|t|$ at each launch. With $y=n/t$, \eqref{eq:size} gives
\[
 \frac{\Mbar(t)}t=\frac1{\zeta(2)}\frac1t
            \sum_{n\ge1}\frac{m_n(t)}{n^2}.
\]
On $0<a\le y\le b<\infty$ the summand tends uniformly to $f(1/y)$.
Failure of uniformity would give a violating sequence with a convergent
subsequence of ratios $n/t$, contradicting \eqref{eq:profile} and
continuity. After multiplication by $1/t$, the sum over $n<at$ is at
most $a$ and that over $n>bt$ is bounded by $4t\sum_{n>bt}n^{-2}$.
Taking the limit on the compact interval and then sending $a\downarrow0$,
$b\uparrow\infty$ proves
\begin{equation}\label{eq:int}
 \lim_{t\to\infty}\frac{\Mbar(t)}t
  =\frac1{\zeta(2)}\int_0^\infty f(1/y)\dd y
  =\frac1{\zeta(2)}\int_0^\infty\frac{f(s)}{s^2}\dd s .
\end{equation}

To evaluate this integral use $x^{-2}=\int_0^\infty u\e^{-ux}\dd u$
for $x>0$. Tonelli's theorem and the Laplace transform of a cosine give
\[
 \int_0^\infty\frac{1-\cos(ax)}{x^2}\dd x
 =\int_0^\infty\frac{a^2}{u^2+a^2}\dd u=\frac{\pi|a|}{2}.
\]
Taking $a=\sin(\pi u)$ and averaging $0\le u\le1$ gives
$\int_0^\infty(1-J_0(x))x^{-2}\dd x=1$.
The summands in \eqref{eq:profile} are nonnegative. A second application
of Tonelli and the change of variable $x=2\pi q s$ turn
\eqref{eq:int} into
\begin{equation}\label{eq:c}
 c=\frac{32}{\pi^3\zeta(2)}\sum_{q\ {\rm odd},\,q\ge1}q^{-3}
  =\frac{32}{\pi^3}\frac{6}{\pi^2}\frac78\zeta(3)
  =\frac{168\zeta(3)}{\pi^5}.
\end{equation}

\subsection{Adding the signs and locating the moment}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:chains}]
Fix any signs in an $n$-chain. Write $m_n^\xi$ for the resulting uniform
launch average. The added diagonal has norm $n^{-2}$, so by Duhamel the
two propagators differ by at most $t/n^2$ in operator norm for $t\ge0$.
At launch site $y$ the observable $(X-y)^2$ has norm at most $(n-1)^2$.
Subtracting the two expectations costs at most $2t$. Both lie in $[0,n^2]$,
hence
\begin{equation}\label{eq:sign}
 |m_n^\xi(t)-m_n(t)|\le\min(n^2,2t).
\end{equation}
This bound is uniform in the signs. After averaging with \eqref{eq:size},
the error is at most
$\zeta(2)^{-1}(\sum_{n\le\sqrt t}1+2t\sum_{n>\sqrt t}n^{-2})=O(\sqrt t)$.
This proves \eqref{eq:slope} in both models.

The two assertions in \eqref{eq:split} follow from different consequences
of the same deterministic bound $R_t<N$. For every $r\ge1$,
\begin{align}
 \Fbar_t(r)&\le \Pr(N>r)
       =\frac1{\zeta(2)}\sum_{n>r}n^{-2}=O(r^{-1}),\label{eq:mass}\\
 \E[R_t^2\one_{\{R_t\le r\}}]&\le\E\min(N^2,r^2)
 =\frac1{\zeta(2)}\left(\lfloor r\rfloor+r^2\sum_{n>r}n^{-2}\right)
 =O(r).\label{eq:inside}
\end{align}
The constants are independent of time. Divide \eqref{eq:inside} by
$\Mbar(t)\sim ct$. This proves the exterior moment assertion along every
sublinear radius. Equation~\eqref{eq:mass} proves the probability assertion
for every diverging radius.
\end{proof}

Thus $R_t^2/t\to0$ in probability but its expectation tends to $c>0$.
These nonnegative variables fail uniform integrability. Indeed for each
fixed $L>0$ the expected contribution from $R_t^2/t\le L$ is
$O(\sqrt{L/t})$ by \eqref{eq:inside}. The order of normalisation matters.
$\Sbar_t$ is the ratio of two joint expectations. Averaging the
sample-specific ratios would assign very different weights to long chains.

\subsection{A comparison with the same mean-square slope}
Let $Y_t$ be a symmetric continuous-time walk on $\Z$ starting at zero,
with total jump rate $c$ and steps $\pm1$. Conditioning on the Poisson
number of jumps gives $\E Y_t^2=ct$ and characteristic function
$\exp[-ct(1-\cos k)]$. At $k=\xi/\sqrt{ct}$ this tends to
$\exp(-\xi^2/2)$. Thus
\[
 \Pr(|Y_t|>\sqrt{ct})\longrightarrow
 2[1-\Phi(1)]\simeq0.31731,\qquad
 \Fbar_t(\sqrt{ct})\longrightarrow0 ,
\]
where $\Phi$ is the standard normal distribution function.
For a single measurement with vanishing errors use a smaller radius.
By Fourier inversion and $1-\cos k\ge2k^2/\pi^2$ on $[-\pi,\pi]$,
\[
 \sup_{j\in\Z}\Pr(Y_t=j)
 \le\frac1{2\pi}\int_{-\pi}^{\pi}\exp[-2ct k^2/\pi^2]\dd k
 =O(t^{-1/2}).
\]
Summing over $|j|\le t^{1/4}$ bounds the walk's interior probability by
$O(t^{-1/4})$. Equation~\eqref{eq:mass} gives the same order for the
chains' exterior probability. The two endpoint laws therefore have
total variation distance tending to one despite their common slope.

\subsection{A reflected classical comparison}
To identify what is genuinely sensitive to the quantum model, take a classical particle in a unit interval with reflecting ends, a uniform starting point and velocity $V=2\sin K$ for an independent $K$ uniform on $[-\pi,\pi]$. For a signed free displacement $z$, set $b=\operatorname{dist}(z,2\Z)$. Integrating the squared displacement gives
\[
 G(z)=(1-b)b^2+\int_{1-b}^1(2-2x-b)^2\dd x=b^2-\tfrac23 b^3 .
\]
Reflection symmetry reduces the integral to a rightward displacement $b\in[0,1]$. Twice integrating by parts and then integrating the linear second derivative gives the absolutely convergent period-two cosine series
$G(z)=16\pi^{-4}\sum_{q\ge1,\ q\ \mathrm{odd}}(1-\cos(\pi qz))/q^4$.
Thus $\E G(sV)=f(s)$ in \eqref{eq:profile}. Both the leading scaling profile and the slope agree with this classical comparison. The quantum result concerns the limit of the finite-chain propagators, including the stability under the specified diagonal perturbations.

\section{Low-frequency weight and field response of the chains}\label{sec:field}
The case $s=1$ below is the stationary ensemble of Theorem~\ref{thm:chains}. We keep the length exponent variable to identify the cancellation specific to that case.
Choose the lengths of successive disconnected chains independently with probability proportional to $n^{-2-s}$ for $0<s<2$. A uniformly sampled site sees
\[
 \pi_n=\frac{n^{-1-s}}{\zeta(1+s)}
\]
and is uniform along the selected chain. Let $A_n$ be its open unit-hopping adjacency, $H_n=A_n+D_n$, $X=\diag(1,\ldots,n)$ and $J=\ii[H_n,X]$. Allow $D_n=0$ or diagonal entries $\pm n^{-2}$ with arbitrary sign probabilities. Write $\E$ for that sign average. Here $\|H_n\|\le3$ and $\|J\|\le2$.
\subsection{From a site launch to an equilibrium occupation}
Use noninteracting spinless fermions with charge magnitude, lattice spacing and $\hbar$ set to one. For eigenvalues $E_a$ and occupation $0\le f\le1$ nonincreasing, define the even positive measure
\[
 W_{n,f}=\frac1n\sum_{a\ne b}|J_{ab}|^2
 \frac{f(E_b)-f(E_a)}{E_a-E_b}\,\delta_{E_a-E_b},
 \qquad W_f=\sum_n\pi_n\E W_{n,f},\qquad \Sigma_f=\pi W_f.
\]
The $\pi$ in $\Sigma$ fixes the two-sided real conductivity convention. The spatial trace per site is taken before either limit. Every chain has simple spectrum by the open three-term recurrence. The commutator has zero diagonal. Expanding the double commutator yields
\[
 W_{n,f}(\R)=n^{-1}\Tr f(H_n)[X,[H_n,X]]
 =-n^{-1}\Tr f(H_n)A_n\le2 .
\]
Thus $W_f$ is finite and purely atomic with no atom at zero. Its support may accumulate at zero.

At time zero switch the Hamiltonian to $H_n-FX$, leaving the initial density matrix $f(H_n)$ unchanged. Put $U_F(t)=e^{-\ii t(H_n-FX)}$. Measure the current averaged over an exponential observation time of mean $1/\eta$,
\[
 j_{n,F}(t)=\frac1n\Tr\big(JU_F(t)f(H_n)U_F(t)^*\big),\qquad
 \mathcal J_\eta(F)=\eta\!\int_0^\infty e^{-\eta t}\sum_n\pi_n\E j_{n,F}(t)\dd t.
\]

\begin{proposition}[Response of isolated chains]\label{prop:field}
At zero temperature take $f_\mu(E)=\one_{\{E\le\mu\}}$ with $|\mu|<2$ and set $\theta=\arccos(\mu/2)$. Write $W_\mu=W_{f_\mu}$ and $\Sigma_\mu=\pi W_\mu$. For each $0<s<2$,
\begin{equation}\label{eq:Wchain}
 W_\mu([-\epsilon,\epsilon])\sim K_s(\sin\theta)^{1-s}\epsilon^s,\qquad
 K_s=\frac{16(1-2^{-2-s})\zeta(2+s)}{s\,2^s\pi^{3+s}\zeta(1+s)} .
\end{equation}
For $s=1$, Eqs.~\eqref{eq:fieldfirst}, \eqref{eq:timefirst} and \eqref{eq:optical} hold at each fixed interior Fermi energy.
\end{proposition}
Here $K_1=42\zeta(3)/\pi^6=c/(4\pi)$, where $c=168\zeta(3)/\pi^5$ is the original ensemble mean-square displacement slope. The two-sided window average $\Sigma_\mu([-\epsilon,\epsilon])/(2\epsilon)$ tends to $c/8$. This is an integrated spectral statement. The dynamics in a field will give it operational meaning.

\subsection{Open-chain matrix elements}
In decreasing order the clean energies are $E_a^0=2\cos\theta_a$ with $\theta_a=\pi a/(n+1)$. The standing waves are $\sqrt{2/(n+1)}\sin(j\theta_a)$. For $b=a+r>a$, $|J^0_{ab}|=0$ when $r$ is even and for odd $r$,
\[
 |J^0_{ab}|=\frac{2\sin\theta_a\sin\theta_b}
 {(n+1)\sin((\theta_a+\theta_b)/2)\sin((\theta_b-\theta_a)/2)} .
\]
Indeed the difference of the two neighbouring sine amplitudes gives $2\sin\theta_b\cos(j\theta_b)$, and summing the two sines of the sum and difference angles gives the formula. This is the open-chain selection rule in Rigol and Shastry~\cite{Rigol}.
\subsection{The scaling limit on a single long chain}
Hold $x=\lim n\epsilon\in(0,\infty)$ and $\mu$ fixed in the band. For a contributing pair $E_a>\mu\ge E_b$, both energies lie within $\epsilon$ of $\mu$. Weyl's bound $|E_j-E_j^0|\le n^{-2}$ puts the free angles near $\theta$. In this interval the derivative of $2\cos\theta$ is separated from zero, so $E_a-E_b\ge c_\mu r/n$ for large $n$. Thus only bounded $r$ contribute. For each fixed $r$ there are exactly $r$ pairs straddling the occupation cut for large $n$, including the convention at equality.

Near this cut the free spectral gaps exceed $c_\mu/n$. Project the perturbed eigenvalue equation onto the orthogonal complement of its free eigenvector. The restricted free inverse has norm $O_\mu(n)$, so after a phase choice the eigenvector error is $O_\mu(1/n)$. Since $J$ is unchanged and bounded, the limiting matrix element is $4\sin\theta/(\pi r)$ in magnitude for odd $r$ and zero for even $r$. Also $n(E_a-E_b)\to2\pi r\sin\theta$. Both orientations give, except at the thresholds,
\[
 W_{n,\mu}([-\epsilon,\epsilon])\longrightarrow
 \sum_{r>0\ {\rm odd}}\frac{16\sin\theta}{\pi^3r^2}
 \one_{\{x>2\pi r\sin\theta\}} .
\]
\subsection{Averaging over lengths}
Divide the ensemble sum by $\epsilon^s$ to obtain a Riemann sum with mesh $\epsilon$ and weight $x^{-1-s}/\zeta(1+s)$ at $x=n\epsilon$. At small $x$ the summand vanishes by the gap bound, with finitely many shorter chains handled by their finitely many simple spectra. At large $x$ it is bounded by $2x^{-1-s}/\zeta(1+s)$. Piecewise constant interpolation and dominated convergence give the integral. Each threshold contributes $(2\pi r\sin\theta)^{-s}/s$. Summing $r^{-2-s}$ over odd $r$ proves Eq.~\eqref{eq:Wchain}, uniformly with respect to the allowed choices of signs for each chain.
\subsection{Origin of the cancellation}
At fixed spacing $r$ the squared current supplies $\sin^2\theta$. Dividing by the energy gap removes one factor of $\sin\theta$. The length needed to enter the window scales as $\sin\theta/\epsilon$, so the stationary tail supplies $(\sin\theta)^{-s}$. The balance is exact at $s=1$. This argument is for each fixed interior $\mu$. It is not uniform as $\mu$ approaches a band edge.

\subsection{Holding the field fixed}
The time integral of $j_{n,F}$ is the change of the position expectation per site. Conservation of $H_n-FX$ identifies $F$ times this change with the change in the original energy per site. Its magnitude is at most $2\|H_n\|\le6$. Integration by parts gives $|\mathcal J_\eta(F)|\le6\eta/|F|$. This is uniform in $n$ and proves Eq.~\eqref{eq:timefirst}.
\subsection{Taking linear response first}
At zero field $j_{n,0}=0$. To justify differentiating the infinite sum, rotate $U_F$ to $e^{-\ii FtX}U_F$. Its generator and the rotated observable differ from $H_n$ and $J$ respectively by at most $2|F|t$ in norm, since the hopping picks up a phase on each bond. Duhamel gives a propagator difference at most $|F|t^2$. Hence $|j_{n,F}(t)/F|\le4t^2+2t$, integrable with the exponential weight for fixed $\eta>0$.

The field difference quotient may therefore pass through the sum and integral by dominated convergence. The first variation of the density matrix is $\ii\int_0^t e^{-\ii uH_n}[X,f(H_n)]e^{\ii uH_n}\dd u$. Pairing opposite gaps and using $J_{ab}=\ii(E_a-E_b)X_{ab}$ gives
\[
 \partial_F j_{n,0}(t)=\int\frac{\sin(\omega t)}{\omega}\dd W_{n,f}(\omega),
 \qquad \mathcal J_\eta'(0)=\int\frac{\eta}{\eta^2+\omega^2}\dd W_f(\omega).
\]
For $W_f([-r,r])\sim D_f r^s$ with $D_f>0$, integration by parts and $r=\eta u$ give
\[
 \mathcal J_\eta'(0)\sim D_f\eta^{s-1}\int_0^\infty\frac{2u^{s+1}}{(1+u^2)^2}\dd u
 =D_f\frac{\pi s}{2\sin(\pi s/2)}\eta^{s-1}.
\]
The global bound $W_f([-r,r])\le C r^s$ supplies domination. The response diverges for $s<1$, stays finite and positive for $s=1$, and vanishes for $s>1$.

At $s=1$ the coefficient is $(\pi/2)K_1=c/8$, proving Eq.~\eqref{eq:fieldfirst}. The energy bound at fixed field proved Eq.~\eqref{eq:timefirst}. This completes the proof of Proposition~\ref{prop:field}. \hfill$\square$

\subsection{The finite-length crossover}
Keep the terms $n\le N$ with their original probabilities, and let $\Sigma_\mu^{(N)}$ denote this partial sum. At any fixed $N$ there is a smallest nonzero transition frequency. As the window shrinks below it, the measured average becomes exactly zero.
When $\epsilon N\to z>0$, stop the length integral at $z$. The ratio of the truncated window mass to the full window mass approaches
\[
 \frac{\displaystyle\sum_{r>0\ {\rm odd}} r^{-2-s}
 [1-(2\pi r\sin\theta/z)^s]_+}
 {(1-2^{-2-s})\zeta(2+s)} .
\]
This predicts the energy dependence seen at accessible resolution even though the limiting interior value at $s=1$ is flat. Sending $N$ to infinity first recovers that value.
\subsection{Finite temperature and the original current spectrum}
Let $w=-f'$ be bounded and nonnegative for an absolutely continuous occupation. Integrate the zero-temperature formula over $\mu$ with weight $w(\mu)$. Every finite-chain spectrum is contained in $(-2,2)$ since $2-2\cos(\pi/(n+1))>n^{-2}$. For domination at small $x$ use $J_{ab}=\ii(E_a-E_b)X_{ab}$ to bound the weighted mass by $\|w\|_\infty\epsilon^2\Tr(X^2)/n\le\|w\|_\infty x^2$ at $x=n\epsilon$. The sum rule handles large $x$. Thus
\[
 \lim_{\epsilon\downarrow0}\epsilon^{-s} W_f([-\epsilon,\epsilon])
 =K_s\int_{-2}^2 w(E)(1-E^2/4)^{(1-s)/2}\dd E .
\]
For Fermi--Dirac occupations at $s=1$ the first field limit is $(c/8)[f(-2)-f(2)]$. Integrating the step measures with unit weight gives the unweighted current measure, with window mass $\sim(c/\pi)\epsilon$.

\section{Probability in a diffusive shell at a prescribed time}\label{sec:IV}

\begin{fullannulus}[Positive probability in a diffusive shell]\label{full:annulus}
For each integer $d\ge3$, let $H_\lambda$ be the Hamiltonian of Eq.~\eqref{eq:model-anderson} on $\ell^2(\Z^d)$ with independent uniform site variables $\omega_x$ on $[-1,1]$. There exist $0<a<A<\infty$, $p>0$ and $\lambda_*>0$ depending only on $d$ such that for every $0<\lambda<\lambda_*$ and every real $t\ge t_0(\lambda)=41\lambda^{-8}$,
\begin{equation}\label{eq:ann}
 \E_\omega\sum_{a\sqrt t/\lambda<|x|\le A\sqrt t/\lambda}
 |\langle\delta_x,\e^{-\ii tH_\lambda}\delta_0\rangle|^2\ \ge\ p .
\end{equation}
The norm is Euclidean. The inner boundary is excluded and the outer boundary included. The expectation is over disorder, with a single launch site, no energy filter and no average over observation times.
\end{fullannulus}

The proof proceeds in three steps. We first recover a spatial estimate for the resolvent of the full random Hamiltonian on a torus. We next compare two integrals of this estimate over nested energy intervals with the time average of a single filtered evolution. Finally we compare two averaging times at one spatial frequency, bound the probability in a shell at a prescribed time and remove the filter.

\paragraph{Hopping convention.} The construction of Ref.~\cite{OAI} uses negative hopping. The unitary $(Q_{\rm alt}\psi)(x)=(-1)^{\sum_j x_j}\psi(x)$ commutes with diagonal potentials, fixes $\delta_0$ and reverses the sign of every nearest-neighbour term. Conjugation thus preserves each site probability at every time. The same argument works on the even tori below. We use negative hopping during the proof. Constants $c,C>0$ may change from line to line. They are uniform in scale, energy in the chosen window and sufficiently small coupling.

\subsection{The physical torus estimate}\label{sec:H}
Write
\begin{equation}\label{eq:scale}
 n_0=\lfloor\log_4(3/\lambda^2)\rfloor,\quad u=(\lambda^2/3)4^{n_0}\in(1/4,1],\quad
 m\ge4n_0,\quad \eta=\eta_m=u4^{-m},\quad \tau_j=u(4^{-j}+4^{-m}).
\end{equation}
Thus $\tau_{n_0}=\lambda^2/3+\eta$ and $\tau_m=2\eta$. On the torus of side $M=4^{20m}$ and volume $N=M^d$, let $H_M$ be the physical Hamiltonian with the true i.i.d.\ potentials. Let $I=(-6+e_2/2,-6+e_2)$ for $d=3$, with the fixed sufficiently small $e_2\in(0,1/100)$ of Ref.~\cite{OAI}, Theorem~1.1 and Sec.~3.2, and $I=-2d+(1/200,1/100)$ for $d\ge4$, as in Ref.~\cite{OAI}. Write $G=(H_M-E-\ii\eta)^{-1}$. For reciprocal $k$ put $e_k(x)=\e^{\ii k\cdot x}$, $U=\operatorname{diag} e_k$ and
\begin{equation}
 \ell(k)=4\sum_i\sin^2(k_i/2),\qquad
 w_m(k)=\frac{\ell(k)}{\ell(k)+\lambda^2\eta_m},\qquad
 \mathcal J_k(B)=\frac{\eta_m}{2N}\hs{[U,B]}^2 .
\end{equation}

\begin{proposition}[Resolvent at a reciprocal frequency]\label{prop:torus}
There exist $c,C>0$ such that for every $\epsilon>0$ there is $\lambda_\epsilon>0$ with
\begin{equation}\label{eq:torus}
 c w_m(k)-\epsilon\ \le\ \E_\omega\mathcal J_k(G)\ \le\ Cw_m(k)+\epsilon
 \qquad(0<\lambda<\lambda_\epsilon,\ E\in I,\ m\ge4n_0,\ k\text{ reciprocal}).
\end{equation}
The expectation uses the full product law on the torus.
\end{proposition}

The essential uniformity is that the coupling threshold precedes the choices of energy, volume and frequency. Different energies may use different successful events in the construction. Sections below derive Eq.~\eqref{eq:torus} using intermediate estimates of Ref.~\cite{OAI} and tracking the sites omitted by the construction. The passage from this proposition to measured probabilities begins in Sec.~\ref{sec:AbelIV}.

\subsection{How the multiscale construction enters}
Fix one $E\in I$ at a time. Use the construction of Ref.~\cite{OAI}, Secs.~2--8, with auxiliary randomness. A site outside the active set has been eliminated at real energy $E$ using its full true potential. The converse need not hold. A site can have all its digits revealed and still be active. At fixed $E$ every true principal block of $H_M-E$ is invertible almost surely, by the nonzero determinant polynomial and the continuous law. The exceptional set can be chosen simultaneously for all masks in this finite system.

\paragraph{Spatial comparison (H1).}
Use the stage estimates on the actual histories of the construction up to the last sweep. At the start of scale $m$ on a history reaching it, at least $N/2$ sites are active. Write $\mathcal I$ for the active set, $\mathcal T$ for its complement, and $P,Q$ for the corresponding projections. We identify the active space with its image under zero extension. The diagonal coefficients obey $|r_i|\le C$ and $c\le p_i=\Im r_i\le C$. For the stage Laplacian of Ref.~\cite{OAI}, write $X_m$ for its inverse quadratic form on charges $y$ on $\mathcal I$ with $\sum_i y_i=0$. Denote by $\widetilde y$ the zero extension and by $\Lambda$ the full positive nearest-neighbour torus Laplacian. We use
\begin{equation}\label{eq:firstX}
 X_m(y)\asymp \|y\|^2+\tau_{n_0}\tau_m\langle\widetilde y,\Lambda^+\widetilde y\rangle .
\end{equation}
On success the last sweep leaves the mask unchanged, completes the true potentials and freezes $r,p$. If $S$ is the real Schur complement of $H_M-E$ on the active set, put
\begin{align}
 \widehat G&=(S-\eta\,\operatorname{diag}r)^{-1},&
 D(f)&=\frac{\eta}{2}\sum_{i,j\in\mathcal I}p_i p_j|\widehat G_{ij}|^2|f_i-f_j|^2 .
\end{align}
The kernel of $D$ consists of constants. With the same convention for inverse forms, the needed final estimate is
\begin{equation}\label{eq:reserve}
 D^+(y)=(1+O(\tau_m^{.10\delta}))
 \left[\tfrac12 X_m(y)+\tfrac12\sum_{i\in\mathcal I}|y_i|^2/p_i^2\right],\qquad\delta=.01 .
\end{equation}
The error here means upper and lower form bounds.

\paragraph{Checking the scale in H1.}
In Ref.~\cite{OAI}, Proposition 3.6 starts the induction, and Proposition 7.5 propagates Eq.~(7) of that reference on the surviving neutral charges. With its notation $b=\tau_{n_0}\tau_j$, use the first two comparisons $X\ge c b\Lambda^+$ and $X\le C_0 I+C b\Lambda^+$. The bounded weighted row sums give $X\ge cI$ on neutral charges. Combining the two lower bounds gives \eqref{eq:firstX}. The third comparison has a different low-frequency coefficient and would lose the uniform $\lambda^2$ scale. Errors accumulate per completed stage and $\sum_{j=n_0}^m\tau_j^{.10\delta}=O(4^{-.10\delta n_0})$.

For the last sweep, the still unused true remainder is uniform with variance $\eta$ and absolute value at most $\sqrt{3\eta}$. In the notation of Ref.~\cite{OAI}, Sec.~8.3, this is the bounded residual input with reserve fraction $\theta=1/2$. Proposition 5.8 with Eqs.~(30)--(32) and (154) there gives \eqref{eq:reserve}. More explicitly, restriction of the initial duplicated inverse form to reserve charges and multiplication by $\theta$ gives $\theta X_m+(1-\theta)\operatorname{diag}(p^{-2})$. The actual inverse changes only multiplicatively in the sweep. In physical coordinates the surviving normalisations are $h_{\rm cur}=\sqrt{\theta\tau_m}\widehat G$ and $p_{\rm cur}=\sqrt{\theta}\,p$, so the physical inverse form is $\theta$ times the surviving port inverse. There is no last diagonal reset. The identity $\eta\sum_j p_j|\widehat G_{ij}|^2=\Im\widehat G_{ii}$ supplies the correct row sums even when the latter differ from $p_i$.

\paragraph{Exposure and failure probabilities (H2).}
We spell out the probability inputs to prevent an implicit independence assumption about the terminal set. A coupled active site has a true prefix and an untouched suffix of the independent binary signs of its uniform potential. A pending site is an active site at which this is no longer guaranteed. Initially all sites are coupled. For $n_0<j\le J=\lfloor m/2\rfloor$ the following rules and bounds are used.
\begin{enumerate}
\item Before the sweep from $j-1$ to $j$, a coupled site has used $j-1-n_0$ digits. The first tile trial can read at most one further true digit there. A first failure marks the active tile sites pending, and retries use auxiliary signs. Rollback retains every answer and marks exposed pivots pending. At the snapshot just after this sweep the unqueried signs have their product law conditional on the retained history.
\item A first trial fails with probability at most $\exp(-4^{c j})$ conditionally on its pretrial history. Each fixed site has probability at most $\exp(-4^{c_{\rm h}j})$ of being pending at the end of stage $j$. The snapshot precedes clearing. Any site inspected, marked or removed during clearing is within $C4^{(8+\nu)j}$ of a snapshot pending site, where $\nu=10^{-5}\delta/d$. No terminal is created after $J$.
\item On success $\mathcal S$ the last sweep completes. The probability of failure is at most
\begin{equation}\label{eq:fail}
 f_m=[1+C(m+1)]\exp\{20dm\log4-4^{q(m/2-1)}\}
\end{equation}
for a fixed $q>0$. The bounds hold separately at each $E$ and uniformly in the stated parameters.
\end{enumerate}
The corresponding inputs we use from the construction are the retained-history rule and Lemma 2.2, the trial rules of Secs.~5 and 7.1, Lemma 7.2, Eq.~(155), Proposition 8.1 and Eqs.~(162)--(164) in Ref.~\cite{OAI}. In particular the clearing components have diameter at most $4^{8j}\tau_j^{-\nu}$ when attempted. The inspection distance adds at most $4^{4j}$, including the pivot at the first failure. The probability in \eqref{eq:fail} uses the union bound before the simplification to $\e^{-m}$ in that reference. We need $f_m/\eta_m\to0$, which that simplification alone would not imply. The diagonal certificate in its Proposition 2.1, considered by itself, supplies neither H1 nor H2.

\subsection{The spectral weight of removed sites}\label{sec:removed}
Let $G=(H_M-E-\ii\eta)^{-1}$ and $q_x=\Im G_{xx}$. We prove
\begin{equation}\label{eq:weight}
 N^{-1}\E\left[\one_{\mathcal S}\sum_{x\in\mathcal T}(1+q_x)\right]\le
 \rho(\lambda),\qquad \rho(\lambda)=o(\lambda^r)\ \text{for every fixed }r>0.
\end{equation}
For each $x,j$ let $B_{x,j}$ be the event that $x$ began the sweep into $j$ coupled and active, and that its post-sweep, pre-clearing snapshot has a pending site within distance $4^{10j}$ of $x$. An unreached stage contributes the empty event. On success every site outside the final active set satisfies one of these events. Indeed, consider the first loss of coupled active status. A tile failure puts the site itself in the snapshot, and a first loss at clearing must be near a snapshot component by H2. This argument includes a failed tentative elimination followed by a later permanent removal.

A fixed pending site in the snapshot was pending at the preceding stage end or belongs to a tile whose first trial failed. The first term is absent for $j=n_0+1$. H2 and a union bound give, for some $\gamma>0$ and large $n_0$,
\begin{equation}
 \Pr(B_{x,j})\le C4^{10dj}\big(\e^{-4^{c_{\rm h}(j-1)}}+\e^{-4^{cj}}\big)
 \le \e^{-4^{\gamma j}}.
\end{equation}
Drop the restrictions on later success and membership in the omitted set before estimating each $\E[\one_{B_{x,j}}q_x]$. Freeze every input except the true signs of $x$ after the first $j-n_0$. On any path realising $B_{x,j}$ these signs have not been queried before the snapshot. Changing them therefore leaves the history up to that moment unchanged. Thus every such fibre is either wholly inside the event or disjoint from it, up to null sets. This also explains why conditioning on all other true site potentials is legitimate.

The conditional density of the potential value $v_x=\lambda\omega_x$ on a contributing fibre is at most $2^{j-n_0}/(2\lambda)\le C2^j$. Holding the other potentials fixed gives $G_{xx}=(v_x-z_x)^{-1}$ with $\Im z_x>0$. The imaginary part integrates to $\pi$ over the real line. Hence $\E[\one_{B_{x,j}}q_x]\le C2^j\Pr(B_{x,j})$. Summation gives \eqref{eq:weight} with $\rho=C\sum_{j>n_0}(1+2^j)\e^{-4^{\gamma j}}$. The scalar example in the main text shows why applying this averaging directly to the final mask would be unsafe.

\subsection{From a restricted form to the physical resolvent}

Write $\mathcal J=\mathcal J_k$ at the selected frequency.

By \eqref{eq:firstX}--\eqref{eq:reserve} the inverse form is comparable on neutral charges to $\|y\|^2+b\langle\widetilde y,\Lambda^+\widetilde y\rangle$ with $b=(\lambda^2/3+\eta)\eta\asymp\lambda^2\eta$. Consequently
\begin{equation}\label{eq:form}
 D(f)\asymp W_b(f)=\min_{v\in\C^N}\big(\|f-Pv\|^2+b^{-1}\langle v,\Lambda v\rangle\big).
\end{equation}
Indeed, maximising $2\Re\langle y,f\rangle-W_b(f)$ over $f$ first puts $f=Pv+y$ and then gives the stated inverse by maximising over $v$ modulo constants. Taking the dual again proves the comparison, equivalently Lemma 3.1 of Ref.~\cite{OAI}. Real forms extend by separating real and imaginary parts.

For $f=Pe_k$ the full-space minimum without the mask is $N\ell(k)/(\ell(k)+b)$ by Fourier diagonalisation. Restriction only drops nonnegative terms. Conversely, clip a restricted minimiser into the unit disk. This fixes the target and contracts all edge differences. Restoring omitted terms costs at most $4|\mathcal T|$. Therefore
\begin{equation}
 c w_m(k)-C|\mathcal T|/N\le D(Pe_k)/N\le C w_m(k).
\end{equation}
Put $G_P=(S-\ii\eta)^{-1}$ on the active space, extended by zero, and set $\Delta=\eta\operatorname{diag}(r-\ii)$ there. Because $U$ commutes with $\Delta$,
\begin{equation}
 [U,\widehat G]=(I+\widehat G\Delta)[U,G_P](I+\Delta\widehat G).
\end{equation}
The outside factors and their inverses $I-G_P\Delta$ and $I-\Delta G_P$ are uniformly bounded since $\|\Delta\|\le C\eta$, $\|G_P\|\le1/\eta$ and $\|\widehat G\|\le1/(\eta\min p_i)$. The weights $p_i$ are bounded above and below. It follows that $\mathcal J_k(G_P)\asymp D(Pe_k)/N$. This is the same diagonal commutator mechanism as Eq.~(153) of Ref.~\cite{OAI}.

\begin{lemma}[Resolvent compression for arbitrary masks]\label{lem:compressed}
For any finite Hermitian $B$, orthogonal projection $P$, $Q=I-P$, $\eta>0$ and $F(B)=B(I-\ii\eta B)^{-1}$,
\begin{equation}
 \eta\hs{F(B)-F(PBP)}^2\le 2\Tr(Q\Im F(B)).
\end{equation}
\end{lemma}
\begin{proof}
Put $A=I-\ii\eta B$, $R=A^{-1}=I+\ii\eta F(B)$ and $C_P=P+\ii\eta F(PBP)$. The last operator inverts $PAP$ on the active space and vanishes on its complement. For $D_0=R-C_P$ we have $PA D_0=0$, so $\operatorname{rank}D_0\le\operatorname{rank}Q$. Both $2R-I$ and $2C_P-I$ are unitary by the Cayley transform, the latter acting by $-I$ on the omitted space. Thus $\|D_0\|\le1$. Since $QC_P=0$,
\[
 \eta^2\hs{F(B)-F(PBP)}^2=\hs{D_0-Q}^2
 \le 2\operatorname{rank}Q-2\Re\Tr(QR)=2\eta\Tr(Q\Im F(B)).
\]
Equality occurs at $\eta=1$, $P=\operatorname{diag}(1,0)$ and $B=\left(\begin{smallmatrix}1&-2\\-2&2\end{smallmatrix}\right)$, with both sides of the lemma equal to $4/3$.
\end{proof}

Block inversion with $B=(H_M-E)^{-1}$ gives $G=F(B)$ and $G_P=F(PBP)$, as in the starting compression of Ref.~\cite{OAI}, Sec.~9.2. Compare also the rank cutoff in Ref.~\cite{BL}, Proposition~63. Lemma~\ref{lem:compressed} controls the full difference even for a history-dependent mask. In particular $\mathcal J_k(G-G_P)\le4\Tr(Q\Im G)/N$. Use $\mathcal J_k(B+C)\le2\mathcal J_k(B)+2\mathcal J_k(C)$ in both directions on success, then use \eqref{eq:weight}. On failure $\mathcal J_k(G)\le2/\eta$ by the resolvent norm. This yields
\begin{equation}\label{eq:JG}
 c w_m(k)-e_{\lambda,m}\le\E\mathcal J_k(G)\le C w_m(k)+e_{\lambda,m},\qquad
 e_{\lambda,m}\le C\big(\rho(\lambda)+f_m/\eta_m\big).
\end{equation}
The probability loss in the lower bound is absorbed since $w_m\le1$. The expectation in the middle concerns only the physical torus. Since $1/\eta_m\le4^{m+1}$, Eq.~\eqref{eq:fail} gives $\sup_{m\ge4n_0} f_m/\eta_m\to0$ as $\lambda\downarrow0$. This proves Eq.~\eqref{eq:torus}. \hfill$\square$

\subsection{From a resolvent to one filtered packet}\label{sec:AbelIV}
Equation~\eqref{eq:torus} is an estimate at each energy. To exclude exceptional return times we need to compare two averages of the \emph{same} packet. Choose a centre $E_*$ and $r>0$ such that $I_{4r}\subset I$, where $I_b=[E_*-b,E_*+b]$. Fix the continuous filter
\[
 g(E)=\max\{0,\min\{1,3-|E-E_*|/r\}\}.
\]
It equals one on $I_{2r}$ and vanishes outside $I_{3r}$. Put $\psi_s=\e^{-\ii sH_\lambda}\delta_0$ and
\begin{equation}\label{eq:padded}
 Z=\E\|g(H_\lambda)\delta_0\|^2,\qquad
 p_s(x)=\E|(g(H_\lambda)\psi_s)(x)|^2+(1-Z)\one_{\{x=0\}} .
\end{equation}
This is a probability because $0\le g\le1$. The added mass contributes zero to every cosine deficit and to every shell used below. No division by a small spectral weight is needed.

Use subscripts $N$ for the same quantities on the torus and write $B_s=\e^{-\ii s H_M}g(H_M)$. Translation invariance of the product law makes the expected displacement law identical for every launch site. Summing over launches and using $|e_k(x)-e_k(y)|^2=2[1-\cos(k\cdot(x-y))]$ gives
\begin{equation}\label{eq:traced}
 \deficit_N(s,k)=\frac{1}{2N}\E\hs{[U,B_s]}^2,\qquad
 \av_N(T,k)=\int_0^\infty \e^{-v}\deficit_N(Tv,k)\dd v .
\end{equation}
The comparison below uses squared resolvents, as in Ref.~\cite{BDH}, Sec.~7.1. The two nested intervals allow us to avoid an identification of the exact energy density of the filtered average.

\begin{lemma}[Two energy intervals]\label{lem:intervals}
For $\eta=\eta_m\le r$, $T_m=1/(2\eta_m)$ and reciprocal $k$, define $J_b(k)=\int_{I_b}\E\mathcal J_k(G(E))\dd E$. Then
\begin{equation}\label{eq:intervals}
 J_r(k)\le4\pi\av_N(T_m,k)+4\eta/r,\qquad
 \av_N(T_m,k)\le28 J_{4r}(k).
\end{equation}
\end{lemma}
\begin{proof}
In an eigenbasis of $H_M$, let $x,y$ denote two eigenvalues and use $U_{ij}$ for the phase matrix in that basis. Each ordered pair $(x,y)=(E_i,E_j)$ carries weight $|U_{ij}|^2/(2N)$. These weights sum to $1/2$. Set
\[
 w=\frac{(x-y)^2}{4\eta^2+(x-y)^2},\qquad
 d_x(E)=\eta^2+(x-E)^2,\qquad P_x(E)=\frac{\eta}{d_x(E)}.
\]
The pair contributions to the time average and the resolvent statistic, before these weights and disorder averaging, are respectively
\begin{align}
 B(x,y)&=(g(x)-g(y))^2+2g(x)g(y)w,\nonumber\\
 K_E(x,y)&=\frac{\eta(x-y)^2}{d_x(E)d_y(E)} .\label{eq:pairkernels}
\end{align}
Indeed the time integrand involves $|g(x)\e^{-\ii sx}-g(y)\e^{-\ii sy}|^2$. Exponential averaging replaces $1-\cos(s(x-y))$ by $w$. The difference of two scalar resolvents gives the second line.

Since $4\eta^2+(x-y)^2\le2(d_x+d_y)$, we have $K_E\le2w(P_x+P_y)$ and $\int_\R K_E\dd E\le4\pi w$. Also $B\ge(g(x)^2+g(y)^2)w$. If either eigenvalue lies in $I_{2r}$, then $\int_{I_r}K_E\dd E\le4\pi B$. Otherwise both poles are at least $r$ from each $E\in I_r$, so the integral is at most $8\eta/r$.

For the reverse bound, $|g(x)-g(y)|\le\min(1,|x-y|/r)$ gives $(g(x)-g(y))^2\le5w$ and hence $B\le7w$. If $B>0$, one eigenvalue, say $x$, belongs to $I_{3r}$. On $[x,x+\eta]\subset I_{4r}$ we have $d_x\le2\eta^2$ and $d_y\le2(4\eta^2+(x-y)^2)$. Thus $K_E\ge w/(4\eta)$ there, giving $B\le28\int_{I_{4r}}K_E\dd E$. Summing over pairs and averaging proves both claims. The factor $1/2$ in the total weight changes $8\eta/r$ into $4\eta/r$. All integrals are legitimate since the resolvent statistic is bounded by $2/\eta$ and the time deficit by two.
\end{proof}

Integrate Eq.~\eqref{eq:torus} separately on the two intervals. No common successful event over the continuum of energies is required. If $c_1,C_1$ are the constants there, we get
\begin{equation}\label{eq:finiteabel}
 \frac{2r(c_1w_m(k)-\epsilon)-4\eta_m/r}{4\pi}
 \le\av_N(T_m,k)\le224r(C_1w_m(k)+\epsilon).
\end{equation}
The positive coefficients and the filter are fixed before the tolerance or the two observation scales are chosen.

\subsection{Two limits to the infinite crystal}\label{sec:joint}
We shall use both a growing averaging time and a fixed set of three times. In the first limit the desired estimate is
\begin{equation}\label{eq:Abel}
 c w_m(k)-\epsilon_{\lambda,m}\le\av(T_m,k)\le C w_m(k)+\epsilon_{\lambda,m},
 \qquad \lim_{\lambda\downarrow0}\sup_{m\ge4n_0(\lambda)}\epsilon_{\lambda,m}=0
\end{equation}
for real axial wave vectors $k$, uniformly in frequency. Extend $w_m$ by its trigonometric formula. Couple the torus and lattice potentials on a centred box. Truncating the exponential average at $mT_m$ costs at most $2\e^{-m}$ for either system. On the common spectral interval $[-2d-1,2d+1]$ approximate $g$ uniformly by polynomials of degree at most $\lfloor\sqrt M\rfloor$ with error tending to zero. Taylor polynomials of the same degree for $\e^{-\ii sH}$ have vanishing uniform error for $0\le s\le mT_m$ since $mT_m\le2m4^m$ and $\sqrt M=4^{10m}$. Their product applied at the origin stays within $2\sqrt M$ steps, so the two polynomial vectors agree for large $m$. Rounding $k$ to the nearest reciprocal $k_M$ changes the phase on this support by $O_d(M^{-1/2})$.

Finally $|\nabla\ell|\le2\sqrt\ell$ gives $\|\nabla w_m\|_\infty\le C_d/(\lambda\sqrt{\eta_m})$. Since $\lambda=\sqrt{3u}\,4^{-n_0/2}\ge(\sqrt3/2)4^{-m/8}$, the error in $w_m$ is at most $C_d4^{-20m+m/8+m/2}$. All volume errors therefore vanish uniformly for $m\ge4n_0$ as $\lambda\downarrow0$. Letting the tolerance in Eq.~\eqref{eq:finiteabel} tend to zero proves Eq.~\eqref{eq:Abel}.

In the second limit fix $\lambda,t,T,L,k$ and let the torus grow. The same local polynomial comparison gives convergence at each fixed time. The bound $0\le\deficit_N\le2$ permits dominated convergence in both averages. Crucially, along \emph{one} sequence of tori and rounded frequencies,
\begin{equation}\label{eq:jointlimit}
 (\deficit_N(t,k_M),\av_N(T,k_M),\av_N(LT,k_M))
 \longrightarrow(\deficit(t,k),\av(T,k),\av(LT,k)).
\end{equation}
Thus a comparison of the three entries made before taking the limit survives on the infinite lattice.

\subsection{A test that rules out exceptional times}
The pair expansion behind Eq.~\eqref{eq:pairkernels} has a further consequence. Let $g_i=g(E_i)$. For every reciprocal frequency, the positive measure
\[
 \nu_k=\frac1N\E\sum_{i,j}g_i g_j |U_{ij}|^2\delta_{E_i-E_j}
\]
has mass at most $Z_N=N^{-1}\E\sum_i g_i^2$, by $2g_i g_j\le g_i^2+g_j^2$ and unitarity. Equivalently, one can take the pushforward of the finite spectral trace on pairs of energies, so choices of bases in degenerate eigenspaces are immaterial. Expanding Eq.~\eqref{eq:traced} gives
\begin{equation}
 \deficit_N(s,k)=Z_N-\nu_k(\R)+\int(1-\cos(s\omega))\dd\nu_k(\omega).
\end{equation}
The constant is nonnegative and can be strictly positive even at $s=0$. Exponential averaging preserves it and replaces $1-\cos(s\omega)$ by $h(T\omega)=(T\omega)^2/[1+(T\omega)^2]$. Energy-pair measures also occur in trace methods for disordered transport~\cite{SBB,KM2}.

\begin{lemma}[Two averaging times]\label{lem:abel}
For $0<t\le T$ and $L\ge1$ at one fixed $k$,
\begin{equation}\label{eq:sharptime}
 \deficit(t,k)\le4\av(T,k),\qquad
 \av(LT,k)-2\av(T,k)\le 2(L^2-2)_+(T/t)^2\deficit(t,k).
\end{equation}
\end{lemma}
\begin{proof}
Write $u=T|\omega|$ and $x=t|\omega|$. If $u\ge1$, $4h(u)\ge2$. Otherwise $1-\cos x\le u^2/2\le h(u)$. For the second inequality use
\[
 h(Lu)-2h(u)=\frac{u^2[(L^2-2)-L^2u^2]}{(1+L^2u^2)(1+u^2)} .
\]
This can only be positive for $u<1$. There $1-\cos x\ge x^2/2-x^4/24\ge x^2/[2(1+u^2)]$, which proves the assertion for each mode. The constant has a nonpositive contribution to the difference. The coefficient for $L>\sqrt2$ cannot be decreased for general positive mixtures, by taking one frequency tending to zero with no constant. Apply both inequalities on the same torus before passing to the limit. The simultaneous convergence in Eq.~\eqref{eq:jointlimit} proves Eq.~\eqref{eq:sharptime}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:annulus}}
\paragraph{Choosing the averaging times.}
For $t\ge41\lambda^{-8}$ choose the first $m\ge4n_0$ with $t\le T_m$. This ensures $t\le T_m<4t$, since
\[
 T_{4n_0}=\frac{81}{2}u^3\lambda^{-8}<41\lambda^{-8},
 \qquad T_{m+1}=4T_m .
\]
Fix a positive integer $j$ so large that $L=4^j$ satisfies $2C/L\le c/12$ with the constants of Eq.~\eqref{eq:Abel}. At the single frequency $k=\lambda\sqrt{\eta_{m+j}}e_1$ the later average probes the crossover, whereas the earlier one is small. Indeed $T_{m+j}=LT_m$ and $|k|^2/2\le\ell(k)\le|k|^2$ for small coupling give $w_{m+j}(k)\ge1/3$ and $w_m(k)\le1/L$. When the errors at both resolutions are at most $c/36$,
\begin{equation}\label{eq:readlower}
 \av(LT_m,k)-2\av(T_m,k)\ge c/6,\qquad
 \deficit(t,k)\ge d_0:=c/(288L^2).
\end{equation}
For the second inequality we used the weaker constant $48L^2$ in Eq.~\eqref{eq:readout}, which follows from Lemma~\ref{lem:abel}.

\paragraph{Between two radii.}
Write $s_t=\sqrt t/\lambda$ and $|x|_\infty=\max_i|x_i|$. Since $|k|s_t\le1$, the region $|x|_\infty\le a_0s_t$ contributes at most $a_0^2/2$ to the deficit. Choose $0<a_0\le1$ with $a_0^2\le d_0$. Each remaining site contributes at most twice its probability, so the filtered mass outside this region is at least $d_0/4$.

For $B\ge1$ and $0\le v\le 1/(B s_t)$, Eqs.~\eqref{eq:Abel} and \eqref{eq:sharptime} give
\[
 \deficit(t,ve_i)\le4(8C/B^2+\epsilon_{\lambda,m})
\]
since $\ell(ve_i)\le v^2$ and $T_m<4t$. Averaging uniformly in $v$ gives the kernel $1-\operatorname{sinc}(x_i/(B s_t))$, where $\operatorname{sinc}(z)=\sin(z)/z$ by continuous extension. The kernel is at least $1/2$ for $|x_i|>2Bs_t$. Summing the resulting bounds over the $d$ coordinates bounds the mass beyond $|x|_\infty=2Bs_t$ by $64dC/B^2+8d\epsilon_{\lambda,m}$. Choose $B^2\ge\max(1,1024dC/d_0)$ and require $\epsilon_{\lambda,m}\le d_0/(128d)$. The outer tail is at most $d_0/8$. Consequently
\begin{equation}\label{eq:filteredlower}
 \sum_{x\in S_t}p_t(x)\ge d_0/8,\qquad
 S_t=\{x:a_0s_t<|x|_\infty\le2Bs_t\}.
\end{equation}
All tolerances are now fixed independently of $\lambda,t$. Equation~\eqref{eq:Abel} ensures them simultaneously after reducing the coupling threshold.

\paragraph{Removing the filter.}
Enlarge $S_t$ to $S'_t$ by halving its inner radius and doubling its outer one. Approximate $g$ on the common spectral interval by a polynomial $P$ with uniform error $\xi=\sqrt{d_0/32}$. Its degree is fixed. Each power of the Hamiltonian moves support by at most its degree, so $\one_{S_t}P(H_\lambda)\one_{(S'_t)^c}=0$ once $a_0s_t/2\ge\deg P$. This holds throughout the time range for sufficiently small coupling, since $s_t\ge\sqrt{41}\lambda^{-5}$. Thus the off-diagonal block of $g(H_\lambda)$ between these two sets has norm at most $\xi$.

The atom in Eq.~\eqref{eq:padded} is outside $S_t$. Using $\|g\|_\infty\le1$ and the triangle inequality in the joint sample and position norm,
\[
 \sqrt{d_0/8}\le\big(\E\|\one_{S_t}g(H_\lambda)\psi_t\|^2\big)^{1/2}
 \le\big(\E\|\one_{S'_t}\psi_t\|^2\big)^{1/2}+\sqrt{d_0/32}.
\]
It follows that the unfiltered probability in $S'_t$ is at least $d_0/32$ in expectation. Since $|x|_\infty\le|x|\le\sqrt d\,|x|_\infty$, the Euclidean shell in Eq.~\eqref{eq:ann} contains $S'_t$ for $a=a_0/2$ and $A=4\sqrt d\,B$. We may take $p=d_0/32$. Conjugation by $Q_{\rm alt}$ returns to Eq.~\eqref{eq:model-anderson} and completes the proof. \hfill$\square$

\subsection{Proof of Corollary~\ref{cor:centre}}\label{sec:centreproof}
We use two estimates from the preceding proof at different times. Put $V=\e^{-\ii tH_\lambda}$, $G=g(H_\lambda)$ with the fixed filter of Eq.~\eqref{eq:padded}, and $U=\diag(\e^{\ii k\cdot x})$. Write $\|A\|_{2,\tau}^2=\E_\omega\|A\delta_0\|^2$ and
$\nu_t^\omega(x)=|(VG)_{x0}|^2$. This is the unnormalised filtered mass in one sample. The extra atom in Eq.~\eqref{eq:padded} must be omitted since a ball centred away from the origin could miss it.

\paragraph{Two inputs.}
Apply Eq.~\eqref{eq:readlower} at $2t$. For some deterministic axial $k$ with $|k|s_t\le1$,
\[
 \tfrac12\|[U,V^2G]\|_{2,\tau}^2=\deficit(2t,k)\ge d_0 .
\]
At time $t$, the coordinate tail estimate preceding Eq.~\eqref{eq:filteredlower} gives, for every $\epsilon>0$, a fixed $B_0\ge1$ such that
$\E_\omega\nu_t^\omega(D^c)\le\epsilon$ for $D=\{x:|x|\le B_0s_t\}$. Indeed, first take the cube large enough, enclose it in a Euclidean ball and then reduce the coupling threshold. Both estimates hold throughout the required time range.

\paragraph{Reciprocity.}
Set $C=(V^*UV-VUV^*)G$. Since $G$ commutes with $V$, we have $VCV=[U,V^2]G$. A translation of the sample translates the matrix of $C$ up to a scalar phase. Thus $C^*C$ is covariant, and the trace per cell of Appendix~\ref{sec:zero} gives
$\|CV\|_{2,\tau}^2=\tau(V^*C^*CV)=\tau(C^*C)$. Left multiplication by $V$ preserves the column norm in each sample. Now $\xi=G\delta_0$ is real and $V^*\xi=\overline{V\xi}$. For every complex $c$,
\[
 \|V^*UV\xi-c\xi\|^2=\|VUV^*\xi-c\xi\|^2
 =\sum_x |\e^{\ii k\cdot x}-c|^2\nu_t^\omega(x).
\]
The triangle inequality in each sample therefore yields
\begin{equation}\label{eq:reciprocalcentre}
 \|[U,V^2]G\|_{2,\tau}^2
 \le 4\E_\omega\inf_{c\in\C}\sum_x|\e^{\ii k\cdot x}-c|^2\nu_t^\omega(x).
\end{equation}
For $G=I$ the samplewise minimum is $1-|\sum_x\e^{\ii k\cdot x}\mu_t^\omega(x)|^2$, the mean of $1-\cos(k\cdot(X_t-X'_t))$ for two independent preparations in the same sample. Keeping $G$ allows us to control the distance of both detections from launch.

\paragraph{Optimising the centre.}
Since $\|[U,H_\lambda]\|\le 2\sqrt d\,|k|$ and $s_t\ge\sqrt{41}\lambda^{-5}$, uniform polynomial approximation of $g$ on $[-2d-1,2d+1]$ gives $\|[U,G]\|=o(1)$ uniformly as $\lambda\downarrow0$. Subtracting $V^2[U,G]$ from $[U,V^2G]$ gives $\|[U,V^2]G\|_{2,\tau}^2\ge d_0/2$ for small enough $\lambda$. Take $c=\e^{\ii k\cdot z}$ in Eq.~\eqref{eq:reciprocalcentre}. The squared cost is at most $b_0^2$ for $|x-z|\le b_0s_t$ and at most four elsewhere. With $R_z=\{x\in D:|x-z|>b_0s_t\}$,
\[
 d_0/2\le 4\big(b_0^2+4\epsilon+4\E_\omega\inf_z\nu_t^\omega(R_z)\big).
\]
The infimum is measurable since $D$ is finite. Choose $b_0^2=d_0/32$ and $\epsilon=d_0/128$. Then $\E_\omega\inf_z\nu_t^\omega(R_z)\ge d_0/64$.

\paragraph{Returning to a site launch.}
Let $R'_z=\{x:|x|\le 2B_0s_t,\ |x-z|>b_0s_t/2\}$. Approximate $G$ in operator norm to $\sqrt{d_0}/16$ by a fixed polynomial in $H_\lambda$. For all sufficiently small $\lambda$ its degree is less than $\min(B_0,b_0/2)s_t$. Hence its block from $(R'_z)^c$ to $R_z$ vanishes for every centre. Using $\|G\|\le1$ on $R'_z$ and the error bound on its complement gives
\[
 \sqrt{\nu_t^\omega(R_z)}
 =\|\one_{R_z}G\psi_t\|\le\sqrt{\mu_t^\omega(R'_z)}+\sqrt{d_0}/16.
\]
Square using $(u+v)^2\le2u^2+2v^2$, take the infimum and then average. This gives the corollary with $b=b_0/2$, $B=2B_0$ and $h=d_0/256$.\hfill$\square$

\subsection{What can be said about a single crystal?}\label{sec:launchsites}
The following consequence uses spatial ergodicity. Let $Y_t(y)$ be the unfiltered probability in \eqref{eq:ann} in one sample with both the launch and the centre of the shell translated to $y$. Since $0\le Y_t\le1$, $\Pr_\omega(Y_t(0)\ge p/2)\ge p/(2-p)$ at each late $t$. Moreover, for each fixed admissible coupling, almost surely for \emph{all} $t\ge t_0$,
\begin{equation}
 \lim_{n\to\infty}\frac{1}{|C_n|}\sum_{y\in C_n}Y_t(y)
 =\E Y_t(0)\ge p,\qquad C_n=[-n,n]^d\cap\Z^d .
\end{equation}
Indeed translation covariance and spatial ergodicity give this simultaneously for rational times. At any real $t>0$ the set of lattice displacements in the shell is constant on a short interval $[t,t+\varepsilon)$, by its open inner and closed outer endpoints and local finiteness of lattice radii. On this interval the change in $Y$ is bounded by $2(2d+\lambda)$ times the time increment, uniformly in $y$ and the sample. Rational approximation from the right proves the assertion, including at a jump. Thus the lower spatial density of sites with $Y_t(y)\ge p/2$ is at least $p/(2-p)$ at every such time. The volume limit is taken separately for each time. This conclusion does not select a fixed successful origin.

\subsection{Scope of formal verification}\label{sec:verification}
The formalisation of Theorem~\ref{thm:annulus} retains its original identifier in the archived code. The Lean 4.37.0 theorem \texttt{IV.Model.theorem\_IV} starts from the coordinate equation \eqref{eq:model-anderson}. For a natural number $d$ its sole hypothesis is $d\ge3$. The product measure has uniform factors on $[-1,1]$. The statement includes uniqueness of the bounded operator family satisfying the equation, normalisation of the evolved state and integrability of its mass on every set of sites. The shell, the quantifier order and the inclusive time threshold in Eq.~\eqref{eq:ann} agree with the formal statement.

The construction extends Xu's formalisation~\cite{Xu} of Ref.~\cite{OAI}. In particular \texttt{IV.exact\_JG} derives Eq.~\eqref{eq:torus} on the physical torus. The direct proof uses the nested intervals of Lemma~\ref{lem:intervals} and simultaneous limits for the two averages and the measurement. The final step identifies the positive hopping in Eq.~\eqref{eq:model-anderson} by the alternating sign transformation. The formal result covers Theorem~\ref{thm:annulus}. Corollary~\ref{cor:centre}, the spatial ergodic consequence and the numerical illustrations lie outside that formal statement.

The archived project was rebuilt against a pinned Mathlib cache. Local kernel replay of the exported proof succeeded, with \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} as the only axioms. The local comparison used the existing exports with nested sandboxing disabled after the sandbox failed to start. Separate AI reviews compared the formal targets with the statements for the line, current and shell. The reviews of the line and shell reported successful kernel checks but different byte hashes for their rebuilt proof exports. The original exports are archived for replay. The cause of the historical differences remains unresolved.

\section{Uniform weak-disorder diffusion on the square lattice}\label{sec:planar}
Let $H_g=A+gV$ on $\ell^2(\Z^2)$ with unit nearest-neighbour adjacency $A$ and a single array $V$ of independent standard real Gaussians. For $g>0$ this operator is self-adjoint on the multiplication domain. Use $\mathcal B=(-4,0)\cup(0,4)$ and the densities and diffusivity of Eq.~\eqref{eq:Dmain}. Write $\mathcal G_s=\mathcal N(0,2sI_2)$, $\mathcal G_0=\delta_0$. For $S=\sqrt T/g$, set
\begin{align}
 P^\omega_{g,T,u,f}(\varphi)&=\sum_{x\in\Z^2}\varphi(x/S)|(\e^{-\ii uT H_g}f(H_g))_{x0}|^2,\qquad
 P_{u,f}(\varphi)=\int_{\mathcal B}|f(E)|^2\rho(E)\mathcal G_{uD(E)}(\varphi)\dd E .
\end{align}
For $f=1$ the two measures are the position law in Eq.~\eqref{eq:samplemain} and its limit. We keep the mass of a filtered vector without renormalising it.

\begin{fullplanar}[Uniform diffusion in one sample]\label{full:planar}
On a single event of probability one, for every fixed $0<\gamma<2/5$, $0\le U<\infty$, $f=1$ or $f\in C_c^\infty(\mathcal B)$, $\varphi\in C_b(\R^2)$, and every sequence satisfying Eq.~\eqref{eq:clock},
\begin{equation}\label{eq:uniformV}
 \sup_{0\le u\le U}\big|P^\omega_{g,T,u,f}(\varphi)-P_{u,f}(\varphi)\big|\longrightarrow0 .
\end{equation}
For deterministic sequences the expected square of the supremum in Eq.~\eqref{eq:uniformV} tends to zero. For the unfiltered launch $f=1$, on the same event, Eq.~\eqref{eq:uncutV} holds, and it also holds with $M_2^\omega$ replaced by $\Mbar$. In both equations the convergence is uniform over $b(g)\le g^2T\le g^{-\gamma}$ for any $b(g)\to\infty$, whenever the window is nonempty.
\end{fullplanar}

This appendix proves Eq.~\eqref{eq:uniformV} in three steps. A weighted resolvent identity identifies the diffusion coefficient for a spatial Fourier test. Positivity of the time spectral measure recovers the law at prescribed times. A bound on the derivative of the full detector then makes the convergence simultaneous in time and coupling. The arguments adapt the resolvent methods of Refs.~\cite{BDH,Notes,Fu}. We include the finite-grid estimates because the smoothing width and the order of centring matter.
Appendix~\ref{sec:momentV} proves Eq.~\eqref{eq:uncutV} separately. Its estimates approach the band edges and the saddle as $g$ decreases. The contribution of the excluded energies must remain small even after weighting by squared distance.

\subsection{One spatial Fourier mode}
Use a periodic square of even side $L=2\lceil g^{-100}\rceil$, with centred representatives and the corresponding variables of the infinite sample. The proof also works for even $L\asymp g^{-100}$. We use counting norms for vectors, operator norms on $\ell^2$ unless specified, and $\tau=L^{-2}\Tr$. Write $e_i$ for site vectors and $P_i=e_ie_i^*$. At fixed $q\in\R^2$ choose a nearest reciprocal point $k$ to $q/S$, keeping it fixed as the Laplace parameter $a>0$ varies. Let $Z_{xx}=\e^{\ii k\cdot x}$ and $F_k=Z^*FZ$. On the torus let $H=A+gV$ and, at fixed $E\in\mathcal B$, put
\begin{align}
 &\eta=\frac{a}{2T},\quad z=E+\ii\eta,\quad X=\frac{g^2}{\eta},\quad
 R=(H-z)^{-1},\quad m=\E R_{ii},\quad j=\Im m,\quad M=(A-z-g^2m)^{-1},\\
 &C=\diag R-mI,\quad P=R_k R^*,\quad N=\eta P,\quad
 c_k=g^2\E\tau P,\quad d_k=g^2\tau(M_kM^*),\qquad \Gamma=\eta+g^2j .
\end{align}
Here $\diag$ retains a diagonal matrix. We have $X\to\infty$, $X\le C_a g^{-\gamma}$ and $|k|=O_{q,a}(g^2/\sqrt X)$. Translation changes $Z$ only by a scalar phase, and the Ward identity is $\eta RR^*=\Im R$. Since $R$ is symmetric under transposition,
\begin{align}
 N_{00}&=\eta\sum_x\e^{\ii k\cdot x}|R_{0x}|^2,\quad |N_{ii}|\le \Im R_{ii},\quad
 \E\diag P=(c_k/g^2)I,\nonumber\\
 c_0&=Xj,\qquad |c_k|\le c_0,\qquad d_0=g^2\Im M_{00}/\Gamma .\label{eq:wardV}
\end{align}
With $J=\pi\rho(E)$ our first goal is $\Im R_{00}\to J$ and $N_{00}\to Ja/(a+D(E)|q|^2)$ in disorder mean square. All local estimates below are uniform on compact subsets of $\mathcal B$.

\subsection{Positive width and finite volume}\label{sec:width}
Let $\ell=\log(1/g)$ and use the following estimates for $1\le X\le C_a g^{-2/5}$.

Put $\delta=g^2\ell^4$ and $B=((A-E)^2+\delta^2)^{-1/4}$. We will use
\begin{equation}\label{eq:freegrid}
 \tau B^2\lesssim\ell,\quad \|B\|_{1\to2}\lesssim\sqrt{\ell},\quad
 \|B\|_{2\to6}\lesssim\ell .
\end{equation}
The first estimate follows by coarea near $E$, with bounded contribution away from $E$. Replacing the grid average by the integral costs $O(L^{-1}\delta^{-2})$ by a derivative bound. Translation invariance gives the second estimate by taking column norms. The third is sensitive to volume. We prove it directly.
\paragraph{A restriction estimate on a box.}
For $u$ in a small closed interval of regular energies about $E$, let $\sigma_u$ denote arclength on $\Omega=u$ divided by $(2\pi)^2|\nabla\Omega|$. Its Fourier coefficients obey
\[
 |\widehat\sigma_u(x)|\le C(1+|x|)^{-1/2},\qquad \sigma_u(B(p,r))\le Cr\quad(0<r\le1).
\]
Indeed the curvature numerator is proportional to $(\cos p_1+\cos p_2)(1-\cos p_1\cos p_2)$ and stays away from zero on these levels. A finite smooth partition into arcs permits integration by parts where the tangent component of the phase direction is large, and the second derivative van der Corput estimate where the normal component is large. Compactness makes the bounds uniform.

Let $T_u f(x)=\int e^{\ii p\cdot x}f(p)\dd\sigma_u(p)$ for $x$ in the centred box of side $L$. The kernel of $T_uT_u^*$ is a Fourier coefficient at $x-y$. Split it by a smooth dyadic partition of the separation into radii $r=1,2,4,\ldots,O(L)$. Each convolution before compression has $1\to\infty$ norm $O(r^{-1/2})$ and $2\to2$ norm $O(r)$. For the latter, Poisson summation bounds the frequency kernel of the spatial cutoff by $C_Nr^2(1+r\,\mathrm{dist}(p,0))^{-N}$ on the torus. Integration against $\sigma_u$ costs $O(r)$ by the ball estimate. Interpolation with weight $1/3$ on the second bound gives $O(1)$ from $6/5$ to $6$. Summing and taking square roots gives $\|T_u\|_{L^2(\sigma_u)\to\ell^6}\lesssim\sqrt{\log L}$.
\paragraph{Transferring the smooth multiplier.}
Extend the discrete Fourier data $\widehat v(p_j)$ as constants on centred grid cells using $\widehat v(p_j)=\sum_x v_x e^{-\ii p_j\cdot x}$. The Haar $L^2$ norm equals $\|v\|_2$. Multiply each cell by $b(p_j)=((\Omega(p_j)-E)^2+\delta^2)^{-1/4}$. The continuous inverse coefficients equal $(Bv)_x$ times $\prod_j\sin(\pi x_j/L)/(\pi x_j/L)$, whose sinc product is at least $(2/\pi)^2$ on the box. Since $L^{-1}\ll\delta$, $b(p_j)^2\lesssim(\delta+|\Omega(p)-E|)^{-1}$ throughout each cell. On the regular interval apply coarea, Minkowski and Cauchy--Schwarz in $u$. The cost is $O(\sqrt{\log L\log(1/\delta)})$. Off the interval use Plancherel. This proves Eq.~\eqref{eq:freegrid}.

\subsection{Random resolvent bounds from a Gaussian series}\label{sec:seriesV}
Set $P_i=\delta_i\delta_i^*$ on the torus, $H=A+gV$ and
\[
 Y=gBVB=\sum_i V_i A_i,\qquad A_i=gBP_iB,\qquad
 v=\Big\|\sum_i A_i^2\Big\|=g^2(\tau B^2)\|B^2\|\lesssim \ell^{-3}.
\]
The equality uses $P_iB^2P_i=(\tau B^2)P_i$. With probability $1-O_D(g^D)$ for every fixed $D$, $\|Y\|\le1/2$. Here is the moment argument, also consistent with Tropp~\cite{Tropp}, Theorem~4.1.

For integers $p\ge1$, Gaussian integration by parts gives
\[
 \E\Tr Y^{2p}
 =\sum_i\sum_{j=0}^{2p-2}\E\Tr(A_iY^j A_iY^{2p-2-j})
 \le(2p-1)v\,\E\Tr Y^{2p-2}.
\]
In the eigenbasis of $Y$ use the weighted arithmetic-geometric mean inequality on the two absolute eigenvalue powers. The coefficients $|(A_i)_{ab}|^2$ are symmetric in $a,b$. Thus each term before expectation is at most $\Tr A_i^2 Y^{2p-2}$, with $p=1$ immediate. Markov's inequality with $p=\lceil\ell\rceil$ bounds the failure probability by $L^2(8pv)^p$. Its logarithm is at most $200\ell-2\ell\log\ell+O(\ell)$, sufficient for every fixed polynomial loss.

\subsection{Resolvent columns at the physical width}
At the coarse width $\delta$ the operator $B(A-E-\ii\delta)B$ is unitary. On the event just constructed the coarse resolvent has the form $R_\delta=BFB$ with $\|F\|\le2$. From $R=R_\delta+\ii(\eta-\delta)R_\delta R$ and $\|B\|\le\delta^{-1/2}$,
\begin{equation}\label{eq:singleres}
 \|Rv\|_6\lesssim\ell(\|Bv\|_2+\sqrt\delta\,\|Rv\|_2),\qquad
 \|R\|_{2\to6}\lesssim \ell^3g^{-1} X .
\end{equation}
These bounds also hold for $R^*$. With $y_i=\Im R_{ii}$, applying Eq.~\eqref{eq:singleres} to $e_i$ gives
\[
 |R_{ii}|\le\|Re_i\|_6\lesssim\ell^3(1+\sqrt{Xy_i}).
\]
In particular $\|R\|_{1\to6}\lesssim\ell^6 X$. On the exceptional set $\|R\|\le\eta^{-1}$ is polynomial in $1/g$. Consequently $|m|\lesssim\ell^6 X$ and $E+\ii\eta+g^2m\to E$ from the upper half-plane. Thus
\[
 M_{ii}\longrightarrow m_0(E)=\int_{\mathbb T^2}(\Omega(p)-E-\ii0)^{-1}\frac{\dd p}{(2\pi)^2},
 \qquad\Im m_0(E)=J .
\]
Indeed the grid error is $O(L^{-1}\eta^{-2})$. In the integral separate a smooth density near $E$, subtracting its value at the shifted real argument on a symmetric interval. This yields the continuous boundary limit.

\subsection{Closing the estimate for the mean}\label{sec:rotateV}
For $p\ge2$ fixed, the Gaussian bound $\|F-\E F\|_{L^p}\le C_p\||\nabla_V F|\|_{L^p}$ follows by centring against an independent copy $V'$ and integrating the derivative along $V\cos t+V'\sin t$, $0\le t\le\pi/2$. At each $t$ the tangent is an independent Gaussian. Condition on the point of evaluation and use Minkowski. The complex case follows by real and imaginary parts. Write
\[
 h_*=j+X^{-1}=\Gamma/g^2,\qquad r=\sqrt g\,\ell^{9/2}X,\qquad s_p=\|C_{ii}\|_{L^p}.
\]
Here $r\le g^{1/20}$ for sufficiently small $g$. Using $\partial_{V_l}R=-gR P_lR$, symmetry and interpolation gives, on the coarse event,
\[
 |\nabla_V R_{ii}|=g\|Re_i\|_4^2\le
 g(y_i/\eta)^{1/4}\|Re_i\|_6^{3/2}
 \lesssim r(y_i+X^{-1}).
\]
Off that event the gradient is at most $g\eta^{-2}$. Thus $s_p\le C_pr(h_*+s_p)+O_D(g^D)$ for arbitrary $D$. Since $rh_*\ge\sqrt g\,\ell^{9/2}$, absorption gives $s_p\lesssim_p rh_*$. The probability that some $y_i>2h_*$ is at most $C_p L^2r^p$. Choose $p$ large to obtain any prescribed power saving. On the resulting good event the rows of $R,R^*,R_k$ have $2$-norm $O(g^{-1}\sqrt{Xh_*})$ and $6$-norm $O(\ell^3\sqrt{Xh_*})$. The same bounds hold for rows of $N$ by $N^*=\eta R R_k^*$ and Eq.~\eqref{eq:singleres}. Their $3$-norms are $O(\ell^{3/2}g^{-1/2}\sqrt{Xh_*})$.

\subsection{Weighted diagonal fluctuations}
For every deterministic translation-invariant multiplier $D_0$ of norm at most $d_0'$ we claim
\begin{equation}\label{eq:diagV}
 \max_{B_0\in\{R,R^*,N\}}\standdev((B_0D_0)_{ii})\lesssim rh_*d_0',
 \qquad\standdev(Y)=\|Y-\E Y\|_{L^2}.
\end{equation}
With $v=D_0 e_i$, commutation with $B$ gives $\|Bv\|_2\le d_0'\|Be_i\|_2$. Translation invariance of the law gives the column estimate
\[
 \E\|R^*v\|_2^2=\E\tau(D_0^*RR^*D_0)\le(d_0')^2j/\eta
\]
and likewise for $R$. This use of expectation is essential. Apply Eq.~\eqref{eq:singleres} on the good event, use the unrestricted second moment by positivity, and bound the exceptional part deterministically. It follows that
\[
 (\E\|R^*v\|_6^2)^{1/2}\lesssim\ell(\sqrt\ell+\sqrt{\delta j/\eta})d_0'
 \lesssim\ell^3\sqrt{Xh_*}\,d_0'.
\]
The same bound for $Nv$ follows from $\eta\|R_k\|_{2\to6}\|R^*v\|_2$. Now
\[
 \partial_{V_l}(ND_0)_{ii}=-g[(R_k)_{il}(N D_0)_{li}+N_{il}(R^*D_0)_{li}].
\]
For the gradient use the good-event row bound in $\ell^3$ and the column bound in $L^2(\Prob;\ell^6)$. Their product times $g$ costs $O(rh_*d_0')$. On the complement the gradient norm is at most $2g\eta^{-2}d_0'$. The single-resolvent cases have one product. The Gaussian inequality proves Eq.~\eqref{eq:diagV}.

Expand $R=M-M(gV+g^2m)R$ and integrate by parts in the Gaussians. This gives
\[
 \E R-M=g^2M\E(CR),\qquad m-M_{ii}=g^2\E\tau(CRM).
\]
Centre the diagonal of $RM$ and use Eq.~\eqref{eq:diagV} with $d_0'=(g^2h_*)^{-1}$. The bias is $O(r^2h_*)$. Since $h_*\le1+|m|$ and $M_{ii}\to m_0$, absorption gives bounded $m$ and then $m\to m_0$. In particular $h_*\asymp1$, and $\Im R_{00}\to J$ in every fixed finite moment.

\subsection{Cancelling the potential before taking the trace}
Set $\mathcal V_k=Z^*AZ-A$ and $W_k=\mathcal V_k M_k$. Both are deterministic Fourier multipliers. The random potential cancels from $R_k^{-1}-(R^*)^{-1}$. Taking the trace of $R_k-R^*=R^*(2\ii\eta-\mathcal V_k)R_k$ and cycling the factors yields
\begin{equation}
 2\ii\eta(c_k-c_0)/g^2=\tau(\mathcal V_k\E P).
 \label{eq:compareV}
\end{equation}
The equation $(Z^*AZ-z-g^2m)P=R^*-gVP-g^2mP$ and $\partial_{V_i}P=-g(R_kP_i P+PP_iR^*)$ give by Gaussian integration by parts
\[
 \E P=(1+c_k)M_k\E R^*+g^2 M_k\E(CP)+g^2M_k\E\big[(\diag P-\E\diag P)R^*\big].
\]
Indeed $\E(VP)=-g\E[(\diag R)P+(\diag P)R^*]$. The first mean cancels the shift and the second supplies $c_k$. Multiply by $\mathcal V_k$ on the left, take the trace and expand $\E R^*-M^*=g^2M^*\E(C^*R^*)$. This order of factors follows by applying the mean equation at $\bar z$, since $H$ is real symmetric. We find
\begin{align}
 \tau(\mathcal V_k\E P)&=(1+c_k)\tau(W_k M^*)+\mathcal E_0+\mathcal E_1+\mathcal E_2,\label{eq:modeV}\\
 \mathcal E_0&=(1+c_k)g^2\E\tau(C^*R^*W_k M^*),\nonumber\\
 \mathcal E_1&=X\E\tau(CNW_k),\qquad
 \mathcal E_2=X\E\tau((\diag N-\E\diag N)R^*W_k).\nonumber
\end{align}
Each trace contains a centred diagonal. Subtract the mean of the other diagonal before applying Cauchy--Schwarz. The multiplier is already on the right, so one need never commute a multiplier through a random resolvent. Since $\|\mathcal V_k\|\lesssim |k|$, we have $\|W_k\|\lesssim X^{-1/2}$ and $\|W_k M^*\|\lesssim g^{-2}X^{-1/2}$. Equation~\eqref{eq:diagV}, retaining the full factor $1+c_k=O(X)$, gives
\[
 |\mathcal E_0|\lesssim Xg^2r(rg^{-2}X^{-1/2}),\qquad
 |\mathcal E_1|+|\mathcal E_2|\lesssim Xr(r X^{-1/2}).
\]
The combined error is $O(\sqrt X\,r^2)=O(g\ell^9 X^{5/2})=o(1)$ for every fixed $\gamma<2/5$. Using an unweighted equation would cost $O(Xr^2)$ here. The extra half power comes from the difference of the dispersions.

Taking the trace in $M_k-M^*=M^*(2\ii\Gamma-\mathcal V_k)M_k$ gives $\tau(W_kM^*)=2\ii\Gamma(d_k-d_0)/g^2$. With $\lambda_k=\Gamma(d_0-d_k)/(g^2j)$, Eqs.~\eqref{eq:compareV} and \eqref{eq:modeV} reduce to
\begin{equation}\label{eq:stableV}
 (1+c_0\lambda_k)c_k/c_0=1-\lambda_k+o(1).
\end{equation}

\subsection{The low-frequency coefficient}
We have $\Gamma/g^2\to J$, $d_0\to1$. For $q\ne0$, $|k|^2\sim2g^4|q|^2/(aX)$ and $|k|/\Gamma=O(X^{-1/2})$. Set $m_p=(\Omega(p)-E-g^2\Re m-\ii\Gamma)^{-1}$. Reflection $p\mapsto-p-k$ shows that $d_k$ is real. Hence
\begin{equation}\label{eq:freeV}
 d_0-d_k=\frac{g^2}{2L^2}\sum_p|m_{p+k}-m_p|^2
 =\frac{g^2|k|^2}{\Gamma^3}\left(\frac{\pi\nu(E)}4+o(1)\right).
\end{equation}
In particular the coefficient on the left of Eq.~\eqref{eq:stableV} is at least one. For the expansion, after extracting $|k|^2|m_p|^4$ the remaining factor is $(\widehat k\cdot\nabla\Omega)^2+O(|k|+|k|/\Gamma)$, uniformly with $\widehat k=k/|k|$. The error is additive even at a zero of the directional derivative. Symmetry replaces the squared projection by $(\partial_1\Omega)^2$ under the energy weight. The grid error for $\Gamma^3|m_p|^4$ times a smooth factor is $O(L^{-1}\Gamma^{-2})$. Coarea and $\int_\R (1+s^2)^{-2}\dd s=\pi/2$ give $\pi\nu(E)/2$ for the weighted integral. The same argument with density $\rho$ bounds the unweighted integral. In a convention using the full squared speed the density would be $2\nu$, with denominator $4\pi\rho^2$ in Eq.~\eqref{eq:Dmain}.

As $\Gamma/(g^2j)\to1$, $\lambda_k\to0$ and
\[
 c_0\lambda_k\longrightarrow\frac{\pi\nu(E)|q|^2}{2aJ^2}=\frac{D(E)|q|^2}{a}.
\]
For $q=0$ the ratio $c_k/c_0$ is identically one. Using $\E N_{00}=j c_k/c_0$ and $\standdev(N_{00})\lesssim r$ proves
\begin{equation}\label{eq:limitV}
 \frac{N_{00}}\pi\longrightarrow Z(E):=\rho(E)\frac{a}{a+D(E)|q|^2}
 \quad\text{in }L^2(\Prob).
\end{equation}
Only a deterministic character at a time was needed. The result does not assert a uniform operator estimate over all bounded spatial weights.

\subsection{From energies to time averages}\label{sec:energytransfer}
Let $Z_g=N_{00}/\pi$, $W_g=\Im R_{00}/\pi$. Extend $Z(E)$ and $\rho$ by zero off $\mathcal B$. The critical levels have zero area. The spectral theorem gives $\int W_g\dd E=\int\rho\dd E=1$ for each sample and $|Z_g|\le W_g$. The minimum below is bounded by the integrable density $\rho$, so
\[
 \E\int|W_g-\rho|\dd E=2-2\int_{\mathcal B}\E\min(W_g,\rho)\dd E\to0.
\]
Since $|Z_g-Z|\le|W_g-\rho|+\min(|Z_g-Z|,2\rho)$, Eq.~\eqref{eq:limitV} gives $\E\int|Z_g-Z|\dd E\to0$. No local estimate at the saddle, band edges or outside the band is required.

On the torus set $U_t=\e^{-\ii tH}$, $F_f(u)=\sum_x Z_{xx}|(U_{uT}f(H))_{x0}|^2$ and $\mathcal L_a F=\int_0^\infty a\e^{-au}F(u)\dd u$. With kernel $\e^{\ii Et}$, the time transform of $\one_{t\ge0}\e^{-\eta t}U_t$ is $-\ii R$. By Plancherel, transposition symmetry and $2\eta T=a$, $\mathcal L_a F_1=\int Z_g\dd E$. With a filter, replacing $R f(H)e_0$ by $f(E)R e_0$ costs a squared norm in the integrated space of
\[
 \iint\frac{\eta|f(\lambda)-f(E)|^2}{\pi((\lambda-E)^2+\eta^2)}
       \dd E\,\dd\sigma_0(\lambda)=O_f(\eta),
\]
where $\sigma_0$ is the launch spectral measure. Bound the squared difference by $C_f\min(1,|\lambda-E|^2)$. The error of the quadratic test is $O_f(\sqrt\eta)$ by Cauchy--Schwarz. Bounded total masses upgrade integrated $L^1$ convergence to $L^2$. Thus for every fixed $a>0$,
\begin{equation}\label{eq:lapV}
 \mathcal L_a F_f\longrightarrow\mathcal L_a H_f\quad\text{in }L^2(\Prob),\qquad
 H_f(u)=\int_{\mathcal B}|f(E)|^2\rho(E)\e^{-u D(E)|q|^2}\dd E .
\end{equation}

\subsection{Recovering the law at prescribed times}
Put $Y=U_{uT}f(H)$, $C_h=[Z,U_{hT}]$ and $B_h=Y^*U_{hT}^*C_hY$. Then $(B_h)_{00}=F_f(u+h)-F_f(u)$. Translation multiplies the character by a unit phase, so the diagonal entries of $B_h$ have equal second moments. Hilbert--Schmidt contraction and translation of each launch to the origin give
\begin{align}
 \E|F_f(u+h)-F_f(u)|^2&\le\E\tau(B_h^*B_h)\le\|f\|_\infty^4 d(h)^2,\label{eq:modulus}\\
 d(h)^2&=\E\tau(C_h^*C_h)=2(1-\Re\E F_1(h)).\nonumber
\end{align}
In an eigenbasis assign weights $L^{-2}|Z_{ij}|^2$ to $\xi=T(E_i-E_j)$ and average to obtain a probability measure $\sigma$. Then
\[
 d(h)^2=2\int(1-\cos(h\xi))\dd\sigma,\qquad
 \mathcal L_{1/v}d^2=2\int\frac{v^2\xi^2}{1+v^2\xi^2}\dd\sigma .
\]
For $|h|\le v$, $1-\cos(h\xi)\le\min(2,v^2\xi^2/2)\le(5/2)v^2\xi^2/(1+v^2\xi^2)$. Taking the weak-disorder limit first in Eq.~\eqref{eq:lapV} with $f=1$ and $a=1/v$ gives
\[
 \limsup_{g\downarrow0}\sup_{|h|\le v} d(h)^2
 \le 5\int_{\mathcal B}\rho\frac{vD|q|^2}{1+vD|q|^2}\dd E\longrightarrow0\quad(v\downarrow0).
\]
The exponentials $\e^{-nu}$, $n\ge1$, span a dense subspace of $L^1(0,\infty)$. Approximate $w(-\log x)/x$ by polynomials in $L^1(0,1)$ and substitute $x=\e^{-u}$. Boundedness and Eq.~\eqref{eq:lapV} now give mean-square convergence against every fixed integrable time weight. Average on $[u,u+v]$ and compare with $F_f(u)$ using Eq.~\eqref{eq:modulus} and Minkowski. First send $g\to0$, then $v\to0$. Continuity of $H_f$ and a finite time net give uniformity for $u\in[0,U]$ with the supremum \emph{outside} expectation. The same $k$ is used for all the time weights.

\subsection{Passage to the infinite lattice}\label{sec:liftV}
In infinite volume we take the interaction-picture and Fourier integrals on vectors in $\ell^2(\Z^2)$. Strong continuity and boundedness of the hopping justify the iterated integrals. In the interaction picture each hop carries a phase of modulus one. The term of order $n$ has norm at most $(4|t|)^n/n!$ and support within distance $n$ of the origin. The torus and lattice terms agree for $n<L/4$ in the centred box. The remaining sum is exponentially small for $|t|\le L/200$. For a smooth filter, integrate shifted propagators against its Schwartz Fourier kernel. The shifts exceeding $L/400$ cost less than any inverse power of $L$, and $UT\ll L/400$.

The commutator of truncated distance with the hopping has norm at most four, also across the periodic seam. Integration and removal of the truncation bound the first weighted vector norm by $4|t|$, or $C_f(1+|t|)$ with a filter. Thus phase rounding costs $O_f((1+UT)/L)$. Fourier inversion and Minkowski give convergence for smooth compact spatial tests. The mode $q=0$ gives the total mass, and the limiting family is uniformly tight. Subtract smooth cutoffs from the total mass for prelimit tightness in mean and use boundedness to pass to mean square. Approximation on a compact set gives
\begin{equation}\label{eq:meanmain}
 \sup_{0\le u\le U}\E\big|P^\omega_{g,T,u,f}(\varphi)-P_{u,f}(\varphi)\big|^2\longrightarrow0
 \qquad (\varphi\in C_b(\R^2)).
\end{equation}
This statement holds for every deterministic admissible sequence. We next prove a bound on the maximum error in a single realisation.

\subsection{Forward and backward occupation times}
Take dyadic $s\downarrow0$ and keep one box of side $L=2\lceil s^{-100}\rceil$ for all $s/2\le g\le s$. Fix $0<\gamma<2/5$ and $U\ge1$. In this part of the proof set
\[
 W=(1+U)(s/2)^{-2-\gamma},\qquad \eta=1/W,\qquad X=g^2W .
\]
Then $X\asymp g^{-\gamma}$. Fix $f\in C_c^\infty(\mathcal B)$ and a real $\chi\in C_c^\infty(\mathcal B)$ equal to one on a neighbourhood of its support. For each deterministic $g$ in this block, outside an event of probability $O_D(s^D)$ for every $D$, we have at all sites and all energies in a fixed compact regular neighbourhood of the two supports
\begin{equation}\label{eq:localV}
 \Im R_{jj}\le C,\qquad \|Re_0\|_6\le C\ell^3\sqrt X .
\end{equation}
Indeed, apply the diagonal and column estimates on a slightly larger compact set at an energy mesh $s^6$. A union over polynomially many sites and energies preserves the failure bound. The deterministic resolvent continuity estimate $W^2|E-E'|$ costs $O(s^{2-2\gamma})$ between points. No continuum intersection over $g$ is needed here.

Let $\psi_t=U_t f(H)e_0$ and $A_j=\int_0^W|\psi_t(j)|^2\dd t$. On this event coordinatewise Plancherel with damping $\e^{-\eta t}$, followed by Minkowski in $\ell^3$, gives
\begin{equation}\label{eq:fwdV}
 \|A\|_3\le\frac{\e^2}{2\pi}\int_\R\|R(E+\ii\eta)f(H)e_0\|_6^2\dd E\lesssim_f\ell^6 X .
\end{equation}
For $f(E)Re_0$ use Eq.~\eqref{eq:localV}. For the difference the integral with the larger $2$-norm squared is bounded by
\[
 \int\dd\sigma_0(\lambda)\int_\R
 \frac{|f(\lambda)-f(E)|^2}{(\lambda-E)^2+\eta^2}\dd E\le C_f .
\]
The first bound exploits a point launch. In the backward evolution we must allow the input vector to depend on the disorder. For any $v$ let $B_j(v)=\int_{-W}^W |(U_t\chi(H)v)_j|^2\dd t$. On the same event
\begin{equation}\label{eq:bwdV}
 \|B(v)\|_\infty\lesssim_\chi\|v\|_2^2,\qquad
 \|B(v)\|_1\le2W\|\chi\|_\infty^2\|v\|_2^2,\qquad
 \|B(v)\|_{3/2}\lesssim_\chi W^{2/3}\|v\|_2^2 .
\end{equation}
For the first bound let $w=\chi(H)e_j$. Partition the line into half-open energy bins $I_n$ of length $\eta$ with projections $P_{I_n}$. Equation~\eqref{eq:localV} at the midpoint of every bin meeting the support gives $\|P_{I_n}w\|^2\lesssim_\chi\eta$. With $P_\lambda$ the projection at a distinct eigenvalue, $b_n=\sum_{\lambda\in I_n}|\langle P_\lambda w,v\rangle|$ satisfies $b_n^2\lesssim_\chi\eta\|P_{I_n}v\|^2$ by orthogonality.

We use $\mathrm{sinc}(x)=\sin(x)/x$ with value one at zero. With angular frequency $\xi$, the Fourier transform of $\mathrm{sinc}^2(t/(2W))$ is $2\pi W(1-W|\xi|)_+$. Majorise the time indicator by $C\,\mathrm{sinc}^2(t/(2W))$. Its Fourier transform is bounded by $CW$ and vanishes outside $[-\eta,\eta]$. Expanding in eigenvalues gives $B_j(v)\lesssim W\sum_{|n-m|\le1} b_nb_m\lesssim_\chi\|v\|_2^2$. Unitarity and interpolation give the other two estimates. The same vector must be used across sites for the $1$-norm.

\subsection{The derivative of a detector}
For a deterministic contraction $D_0$, let $F=\langle\psi_t,D_0\psi_t\rangle$, $0\le t\le W$. Insert $\chi(H)$ before differentiating, writing $\psi_t=\chi(H)U_t f(H)e_0$. A real unit direction $b$ in potential space has $\|g\operatorname{diag}b\|\le g$. Fourier inversion and Duhamel bound each directional filter derivative by $C_f g$ in operator norm, integrating $|t||\widehat f(t)|$ or its $\chi$ analogue. For complex scalars a uniform directional bound controls the full Euclidean gradient within a factor $\sqrt2$.

The propagator derivative is $\partial_{V_j} U_t=-\ii g\int_0^t U_{t-r}P_jU_r\dd r$. By Cauchy--Schwarz in time, its two contributions at site $j$ are bounded by $g\sqrt{A_j B_j(v)}$ with $v=D_0\psi_t$ and $D_0^*\psi_t$. H\"older across sites, applied separately for the two vectors in Eqs.~\eqref{eq:fwdV} and \eqref{eq:bwdV}, gives
\[
 |\nabla_V F|^2\lesssim_f g^2(1+\ell^6 X W^{2/3})\lesssim_f\ell^6 g^{2/3}X^{5/3}.
\]
Use $C_fg(1+W)$ for the gradient on the complement. The Gaussian moment inequality under the full law yields, for every fixed $p\ge2$,
\begin{equation}\label{eq:conV}
 \|F-\E F\|_{L^p}\lesssim_{f,p}\ell^3 g^{1/3}X^{5/6}
 \lesssim_{f,p,U,\gamma}\ell^3 s^{\alpha_\gamma},\qquad
 \alpha_\gamma=(2-5\gamma)/6>0 .
\end{equation}
This is a bound for each deterministic contraction with common constants. We use it for a polynomial family.

\subsection{One event for the continuum of observation times}
Mesh $g\in[s/2,s]$ and $t\in[0,W]$ at spacing at most $s^6$, including endpoints, and take every reciprocal character on the box. There are $O(s^{-5})$ couplings, $O(s^{-8-\gamma})$ times and $O(s^{-200})$ phases. By Eq.~\eqref{eq:conV} the probability of any centred reading exceeding $s^{\alpha_\gamma/2}$ is $O(s^{-214+p\alpha_\gamma/2}\ell^{3p})$. Choose $p\alpha_\gamma/2>215$ and sum over dyadic $s$. For this fixed $p$, take the failure power in Eq.~\eqref{eq:localV} to be $2p$. The complement then contributes $O_f(s^{-1-\gamma+2})=O_f(s^{1-\gamma})$ to the $L^p$ norm of the gradient. A diagonal moment larger than $20(206+2p)$ suffices for the energy mesh and all sites. Borel--Cantelli gives eventual success without independence between the boxes.

The maximum $V_*=\max_i|V_i|$ in the box is eventually at most $s^{-1}$ almost surely by Gaussian tails, and $\E V_*\lesssim\sqrt{\log L}$. Keeping a reciprocal phase fixed, interpolation costs at most
\[
 C_f\big(|\Delta t|+(1+W)V_*|\Delta g|\big)
\]
by $\sup_\lambda|\lambda f(\lambda)|<\infty$, Fourier calculus and Duhamel. The mean estimate uses $\E V_*$. Both costs vanish. The volume argument of Sec.~\ref{sec:liftV} applies uniformly up to $W$. Rounding any phase modulo $2\pi$ costs $O_f((1+W)/L)$. Writing $F_f(g,t,p)$ for the infinite-lattice detector with weight $\e^{\ii p\cdot x}$ gives
\begin{equation}\label{eq:allphases}
 \sup_{s/2\le g\le s,\ 0\le t\le W,\ p\in\mathbb T^2}
 |F_f(g,t,p)-\E F_f(g,t,p)|\longrightarrow0
 \qquad\text{almost surely}.
\end{equation}

Intersect over positive integer $U$, a countable sequence of exponents increasing to $2/5$, a countable sup-norm dense family of regular smooth filters and regular cutoffs $0\le f_n\le1$ tending to one throughout $\mathcal B$. Operator norm approximation extends Eq.~\eqref{eq:allphases} to all regular filters. Taking $p=t=0$ there, and using Eq.~\eqref{eq:meanmain} with $u=0$, yields $\|f_n(H_g)e_0\|^2\to\int|f_n|^2\rho$ on the same event. For each fixed cutoff this mean mass limit holds as $g\downarrow0$ without further restrictions on $g$. Indeed, take $T=g^{-2-\gamma/2}$, $u=0$ and $\varphi=1$, since the mass at time zero is independent of $T$. Now $\|(1-f_n(H_g))e_0\|^2\le1-\|f_n(H_g)e_0\|^2$. Unitarity followed by $n\to\infty$ extends Eq.~\eqref{eq:allphases} to $f=1$. Bounded convergence supplies the mean approximation.

Fix a sample in this event. For any admissible numerical sequence use $t=uT$, $p=q/S$ in Eq.~\eqref{eq:allphases}. The deterministic mean converges by Eq.~\eqref{eq:meanmain}. Fourier inversion transfers uniform convergence to smooth compact spatial tests. Cutoffs and total mass give tightness uniformly in $u$, now for this sample. Approximation on compact sets proves Eq.~\eqref{eq:uniformV} simultaneously for all the indicated tests. Failure of the lower-envelope statement would give a violating sequence. For fixed parameters the detectors are measurable as limits of finite-box detectors. Strong continuity and dominated convergence give continuity in $u$, so the time supremum is measurable by taking a countable dense set including the endpoints. The error is at most $2\|\varphi\|_\infty\|f\|_\infty^2$. Boundedness yields the conclusion on the expected squared supremum by dominated convergence along every deterministic sequence. This proves the bounded-test assertions of Theorem~\ref{thm:planar}.

\subsection{An alternative spatial input from Yang and Yin}\label{sec:yy}
The preceding proof is independent of Ref.~\cite{YY}. We describe a conditional implication of the intermediate estimates in its second version because the relevant estimates occur in the proof of an eigenfunction result. This comparison concerns Eq.~\eqref{eq:meanmain}. Passing to the supremum in a single sample still needs a separate estimate such as Eq.~\eqref{eq:conV}.

Fix regular $E$ and $a>0$. Use $m_0,J,\eta,X$ as above. In the variance evolution of Ref.~\cite{YY}, Eq.~(11.1), choose
\begin{equation}\label{eq:dictionary}
 b=\eta/J,\qquad v=g^2+b,\qquad \mathsf M=v^{-1},\qquad
 z_s=\e^{-s}=b/v,\qquad E'=E-b\Re m_0 .
\end{equation}
The total variance is $v$ and the \emph{terminal} reserve is zero, allowed by their Proposition~15 on polynomial squares. Observe before the end of the evolution, at remaining variance $b$. The native diagonal Brownian increments then have variance $v(1-z_s)=g^2$. These parameters give the required law for each energy separately.

For small $g$ the shifted $E'$ satisfies their regular margin $\mathsf M^{-.003}\le|E'|\le4-\kappa/2$ for fixed suitable $\kappa>0$. Denote their deterministic free root by $m_Y$ and its imaginary part by $Y$. Their Eq.~(19.2), the free equation and regular coarea give $m_Y\to m_0$ and $Y\to J$. Use $L=\mathsf M^{50+o(1)}$ as above, taking their polynomial upper exponents sufficiently large. At $s=\log(1+JX)$ use their Eq.~(19.4) up to $s_0=10^{-10}\log\mathsf M$, including slowly diverging $X$. Thereafter Proposition~16 imports Proposition~8, Eq.~(14.2), in the regular range. Choose zero correction at each join, as allowed in Eq.~(15.1) and Proposition~9. Count a rejection as a failure and retain the original increments. The union bound over $O(\log\mathsf M)$ stages costs $O((\log\mathsf M)\mathsf M^{-D_*})$ for arbitrarily large fixed $D_*$.

For clarity we state the spatial inputs to the reduction. Write $[y]$ for a diagonal matrix and $|G|^{\circ2}$ for entrywise squared modulus. Set $\beta=Y^2b$, $K_Y=\mathsf M/Y$, $\nu^Y=\operatorname{diag}G$ viewed as a vector, $y=\Im\nu^Y$ and $c_s^\circ=\beta/K_Y$. In the notation of Ref.~\cite{YY}, Sec.~13.1,
\begin{align*}
 \widetilde R&=YG=(H-E'-bY[\nu^Y])^{-1},\qquad
 P^\natural=\beta|G|^{\circ2}=b|\widetilde R|^{\circ2},\\
 \Gamma_Y&=c_s^\circ[y^2],\qquad
 \mathcal L=\Gamma_Y^{1/2}(I-P^\natural)\Gamma_Y^{1/2}.
\end{align*}
Use $\|\nu^Y-m_Y/Y\|_\infty=o(1)$ and
$(1-o(1))\overline{\mathcal L}_s\preceq\mathcal L\preceq(1+o(1))\overline{\mathcal L}_s$ on the successful event. Then $y=1+o(1)$ uniformly. Let $F=(A-E'-v m_Y)^{-1}$, $P_0=v|F|^{\circ2}$ as in their Eq.~(19.6), and $A_0(k)=1-\widehat P_0(k)\in[0,2]$. Inverting the deterministic comparison form of their Eq.~(13.1) on nonconstants with $c_s^\circ=z_s c_0^\circ$, and inserting zero on constants, gives
\[
 \frac{\widehat{\overline{\mathcal L}}_s(k)}{c_s^\circ}
   =\frac{A_0(k)}{z_s+(1-z_s)A_0(k)},\qquad
 p_*(k)=1-\frac{\widehat{\overline{\mathcal L}}_s(k)}{c_s^\circ}
   =\frac{z_s(1-A_0(k))}{z_s+(1-z_s)A_0(k)} .
\]
The first ratio is bounded by two. Conjugating by $[y]^{-1}=I+o(1)$ therefore gives $\|P^\natural-P_*\|=o(1)$, where $P_*$ has multiplier $p_*$.

By Eq.~\eqref{eq:dictionary}, $E'+bY[\nu^Y]=(E+\ii\eta)I+o(b)$ in operator norm. The Ward identity with diagonal absorption gives $\sup_i\sqrt b\|\widetilde R e_i\|_2=O(1)$. The resolvent identity and $\|R\|\le1/\eta$ imply $\sup_i\sqrt b\|(R-\widetilde R)e_i\|_2=o(1)$. Cauchy--Schwarz bounds each absolute column sum of $b(|R|^{\circ2}-|\widetilde R|^{\circ2})$ by $o(1)$. Symmetry gives the row sums. Thus $B_*=b|R|^{\circ2}-P_*$ has norm $o(1)$. For $w_x=\e^{\ii k\cdot x}$ stationarity under the \emph{unconditional} law gives
\[
 \E|(B_*w)_0|^2=L^{-2}\E\|B_*w\|_2^2\le\E\|B_*\|^2=o(1).
\]
Indeed $\|b|R|^{\circ2}\|\le b/\eta^2$ is polynomial, so the failure contribution vanishes. At $k=0$ this yields $\Im R_{00}\to J$. For $k$ nearest $q/S$ with $q\ne0$, Eq.~\eqref{eq:freeV} at variance $v$ gives $A_0(k)=v|k|^2(vY)^{-3}(\pi\nu(E)/4+o(1))$. Hence $A_0(k)/z_s\to D(E)|q|^2/a$. Since $\eta/b=J$, we recover Eq.~\eqref{eq:limitV} and thereby Eq.~\eqref{eq:meanmain}.

This conditional route need not stop at $2/5$. If one uses the comparison through $60\log\mathsf M$ with arbitrary polynomial failure control and permits upper volume exponents above $72$, take $L=2\lceil g^{-140}\rceil$. For each fixed $0<\gamma<120$ one has $s\le(\gamma/2)\log\mathsf M+O_{a,E}(1)$, $T=o(L)$ and $L^{-1}=o(g^{2+\gamma/2})$. The free expansion uses width $vY\asymp g^2$, and $D_*>2+\gamma$ with slack absorbs the squared failure loss. This implication is conditional on those external estimates and concerns only the prescribed-time statement for bounded tests. The large exponent reflects the chosen auxiliary horizon. It extends neither Eq.~\eqref{eq:uniformV} nor Eq.~\eqref{eq:uncutV} and gives no physical crossover prediction.

\section{The full second moment and consequences for position measurements}\label{sec:momentV}\label{sec:conseq}
We prove Eq.~\eqref{eq:uncutV} for an unfiltered site launch, first in disorder mean and then on a single event. The proof is independent of the weak convergence in Eq.~\eqref{eq:uniformV}. We retain the notation $H_g=A+gV$, $U_t=\e^{-\ii t H_g}$ and $S=\sqrt T/g$. The estimates for the disorder mean and for one sample meet in Sec.~\ref{sec:mvsample}. We then combine the two parts of Theorem~\ref{thm:planar} to analyse position measurements.

\subsection{From a family of Gaussian windows to a current}
For $Z=|X_{uT}/S|^2$ set $C(a)=\E_x\exp(-Z/a)$ and $m(a)=a(1-C(a))$, where $\E_x$ integrates the measurement law. Doubling the squared width gives
\[
 \begin{aligned}
 m(2a)-m(a)&=a\,\E_x(1-\e^{-Z/(2a)})^2,\\
 \E_x Z-m(a)&=\sum_{j\ge0}2^j a\,\E_x(1-\e^{-Z/(2^{j+1}a)})^2 .
 \end{aligned}
\]
Telescoping and monotone convergence prove the second identity even for infinite means. Convergence at every fixed width gives no summable majorant for the series. Equivalently, the missing quantity is the right derivative at zero of $s\mapsto1-\E_x\e^{-sZ}$. We compute it through the phase of the hopping amplitudes.

\paragraph{Finite box and a constant twist.}
As in Appendix~\ref{sec:planar}, work first on an even periodic square of side $L\asymp g^{-100}$ and write $\tau=L^{-2}\Tr$. Use counting norms in space and normalised counting measure in momentum. Throughout, a multiplier means a deterministic Fourier multiplier, hence translation invariant, unless explicitly described as acting in position. For operators set $\Im R=(R-R^*)/(2\ii)$. Change the dispersion to $\Omega(p_1+\theta,p_2)$, leaving the on-site potential alone. Use a dot for $\partial_\theta$ at zero and set $v=\dot A$, the multiplier $-2\sin p_1$. Let
\[
 \eta=a/(2T),\quad X=g^2/\eta,\quad R=(H_g-E-\ii\eta)^{-1},
 \quad \KK(E)=g^2\E\tau(v\,\Im R\,v\,\Im R)\ge0
\]
for a fixed Laplace parameter $a>0$, now independent of the spatial window above. The current density $\KK(E)$ depends also on $g,\eta$ and the volume. Here and below $\E$ alone averages disorder. With $\av_a F=\int_0^\infty a\e^{-au}F(u)\dd u$, Plancherel gives
\begin{align}
 \av_a\!\left[S^{-2}\E\tau(\dot U_{uT}^*\dot U_{uT})\right]
 &=\frac{\eta}{\pi S^2}\int_\R \E\tau((RvR)^*RvR)\dd E \nonumber\\
 &=\frac{2}{\pi a}\int_\R \KK(E)\dd E . \label{eq:mv1}
\end{align}
Indeed the damped half-line transform of $U_t$ is $-\ii R$, $\dot R=-RvR$ and $\eta R^*R=\eta RR^*=\Im R$. Translation invariance in law identifies $\E\tau(\dot U_t^*\dot U_t)$ with $\E\|\dot U_t e_0\|^2$. Paths winding around the torus can interfere and their derivative includes the winding number. For bounded multiples of $T$ the mean squared norm of the derivative agrees with the physical second moment in that direction up to an exponentially small error (Sec.~\ref{sec:mvmean}).

\paragraph{Scale convention.}
We now allow the regular energies to approach the saddle and the band edges. We change the smoothing width of Sec.~\ref{sec:width}. For $1\le X\le C g^{-\gamma}$ take $\ell=\log(1/g)$, $\delta=g^2\ell^6$ and $h_0=g^{2/5}$. Write $a_1\weakbound a_2$ for a bound $a_1\le C\ell^C a_2$ with constants independent of energy, $X$ and volume in the indicated ranges. For a regular energy let
\[
 h\asymp \min(1,|E|,4-|E|),\qquad h\gtrsim h_0 .
\]
All estimates are unchanged by fixed comparison factors. For each fixed Laplace parameter, $X\to\infty$ along any admissible sequence. No lower power of $1/g$ is needed. We say an estimate holds with overwhelming probability at fixed parameters if its failure probability is $O_D(g^D)$ for each prescribed $D$. All crude norms used on the exceptional set are polynomial in $1/g$. Constants may depend on the strict exponent $\gamma$, the fixed moment order and fixed comparison factors. No intersection over a continuum of random events is taken.

\subsection{Resolving the saddle by velocity direction}\label{sec:mvfree}
Set $B_E=((A-E)^2+\delta^2)^{-1/4}$ and abbreviate it to $B$. We need
\begin{equation}\label{eq:mv2}
 \tau B^2\weakbound 1,\quad \|B\|_{2\to\infty}\weakbound1,\quad
 \|B\|_{2\to4}\weakbound b_h:=g^{-1/4}h^{-1/8}.
\end{equation}
The unweighted density on $(-4,4)$ is bounded below by a positive constant and above by $C(1+|\log |E||)$ near zero and is bounded near either edge. This follows, for instance, from $\rho(E)=\mathrm{K}(1-(E/4)^2)/(2\pi^2)$ with the parameter convention for the complete elliptic integral. Integrating $(\delta+|\Omega-E|)^{-1}$ gives the first bound and translation gives the second.

\paragraph{Two geometric inequalities.}
Take a regular strip $|\Omega-E|\le c h$ with $c$ small. On it $|\nabla\Omega|\gtrsim\sqrt h$. Indeed if both sines are small the distance to a critical value is at most a constant times their squared sum. For speed comparable to $v_0$ the absolute curvature of a level is comparable to $h/v_0^3$, since the numerator is $8|(\cos p_1+\cos p_2)(1-\cos p_1\cos p_2)|$. The level has bounded total turning and bounded multiplicity of its normal direction. For positive levels it is a simple closed curve in $(-\pi,\pi)^2$ with nonzero curvature, and a shift by $(\pi,\pi)$ treats negative levels. Thus for a sector $J$ of velocity directions modulo $\pi$, of width $\alpha$, the strip with this speed and direction has
\begin{equation}\label{eq:mv3}
 \int_{\text{strip, speed, }J} B_E(p)^2\dd p/(2\pi)^2\weakbound \alpha v_0^2/h.
\end{equation}
Use coarea, with angular density bounded by $C/(|\mathrm{curvature}|\,|\nabla\Omega|)$. Without a speed cutoff the bound is $C\ell^C\alpha/h$.

For two such strips about $E,F$, the part of a Fourier convolution with speeds at least $v_1,v_2$ and angular separation at least $c\alpha$ satisfies
\begin{equation}\label{eq:mv4}
 \sup_\xi\int_{\rm separated} B_E(p)^2B_F(\xi-p)^2\,\frac{\dd p}{(2\pi)^2}
 \weakbound (v_1 v_2\alpha)^{-1}.
\end{equation}
The change to the two energies has Jacobian at least $c'v_1v_2\alpha$. On this set the multiplicity is uniformly bounded. In the four sine and cosine variables there are two linear level equations and two unit-circle quadrics. If the linear equations have dependent normals, the restricted Jacobian vanishes, so such a pair cannot be transverse. Otherwise on the resulting plane the two conics have at most four isolated transverse intersections by B\'ezout, also after discarding common components. The two energy integrals cost logarithms. Reflection of either factor is allowed. Equations \eqref{eq:mv3}--\eqref{eq:mv4} hold for grid averages as well. Thicken by one grid cell, enlarge the strips and sectors by fixed factors and halve the separation. Speeds change by $O(L^{-1})$, angles by $O(L^{-1}/\sqrt h)$, and the weights by bounded factors since $L^{-1}\ll\delta$. All angular widths used in this appendix are $\gtrsim g^2$.

\paragraph{Obtaining the fourth norm.}
Outside the strip the $2\to4$ cost is at most $(\int_{\rm out} B_E^4)^{1/4}\weakbound h^{-1/4}$ by Fourier interpolation. Inside, take dyadic speeds $v_0$ and partition the direction circle at width $\alpha\asymp g\sqrt h/v_0^2$. Write $u=Bf=\sum u_j$ on this speed piece. In $|u|^2$ the adjacent-sector terms are bounded by $C\sum|u_j|^2$, with supremum $\weakbound(\alpha v_0^2/h)\|f\|^2$ by \eqref{eq:mv3} and sum $\le\delta^{-1}\|f\|^2$. The squared $2$-norm of all separated terms together is $\weakbound(v_0^2\alpha)^{-1}\|f\|^4$ by convolution Cauchy--Schwarz and \eqref{eq:mv4}. Both bounds cost at most $g^{-1}h^{-1/2}$ up to logs. Summing the speed pieces proves \eqref{eq:mv2}.

\subsection{Resolvent estimates near the excluded energies}\label{sec:mvlocal}
As before, write $m=\E R_{ii}$, $j=\Im m$, $H_*=j+X^{-1}$, $\Gamma=g^2H_*$, $M=(A-E-\ii\eta-g^2m)^{-1}$ and $C=\diag R-mI$. We will use
\begin{equation}\label{eq:mv5}
 r_h=g b_h^2 X=\sqrt g\, Xh^{-1/4}\lesssim g^{2/5-\gamma}.
\end{equation}
The strict inequality on $\gamma$ absorbs any fixed power of $\ell$.

\paragraph{A coarse inverse.}
With overwhelming probability $\|gBVB\|\le1/2$. In fact $Y=gBVB=\sum V_i A_i$ with $A_i=gB e_i e_i^*B$ satisfies, by translation,
\[
 \sum_i A_i^2=g^2(\tau B^2)B^2,\qquad
 \Big\|\sum_i A_i^2\Big\|
 =\frac{g^2\tau B^2}{\sqrt{\operatorname{dist}(E,\mathrm{spec}(A))^2+\delta^2}}
 \le \frac{g^2\tau B^2}{\delta}=O(\ell^{-4}).
\]
Here $\tau B^2=O(\ell^2)$ by the density bound. The inequality can be strict on the finite momentum grid. The Gaussian series estimate of Sec.~\ref{sec:seriesV} with $p=\lceil\ell\rceil$ gives the claimed probability bound. The phase of $B(A-E-\ii\delta)B$ is unitary. Factoring at $\delta$ and comparing with $\eta$ gives
\begin{equation}\label{eq:mv6}
 \|B^{-1}Rz\|\le 2\big(\|Bz\|+\sqrt\delta\,\|Rz\|\big),
 \qquad \|B^{-1}R B^{-1}\|\weakbound X .
\end{equation}
For the second assertion first bound $\|B^{-1}R\|$ by $2(\delta^{-1/2}+\sqrt\delta/\eta)$ and apply the first bound using the adjoint estimate. Both signs of the resolvent are allowed. Equations \eqref{eq:mv2}, \eqref{eq:mv6} and $\|Re_i\|^2=\Im R_{ii}/\eta$ give $|R_{ii}|\weakbound 1+\sqrt{X\Im R_{ii}}$, hence $|m|\weakbound X$. The real shift and width of $M$ are $o(h)$, with width at least $\eta$. The density bounds in Sec.~\ref{sec:mvfree} now imply $\Im M_{ii}\gtrsim1$ and $|M_{ii}|\weakbound1$. Grid errors are $O(L^{-1}\eta^{-2})$ here.

\paragraph{Concentration and the diagonal equation.}
For any deterministic multiplier $D_0$ with norm at most one put $z=D_0e_i$ and $y_z=\Im\langle z,Rz\rangle$. By translation $\E y_z=\E\tau(D_0^*\Im R\,D_0)\le j$. Also $\|Bz\|\le\|Be_i\|$. By \eqref{eq:mv2} and \eqref{eq:mv6}, $\|R^{(*)}z\|_4\weakbound b_h\sqrt{X(y_z+X^{-1})}$. Differentiation with respect to the Gaussian vector therefore gives
\[
 |\nabla\langle z,Rz\rangle|\le g\|R^*z\|_4\|Rz\|_4\weakbound r_h(y_z+X^{-1}).
\]
Use $\|F-\E F\|_p\le C_p\||\nabla F|\|_p$ for fixed $p\ge2$. The rotation argument in Sec.~\ref{sec:rotateV} applies to the real and imaginary parts. The exceptional contribution is negligible. Absorbing $C_p\ell^C r_h$ gives $\|y_z-\E y_z\|_p\weakbound r_h H_*$. Applying the same product bound to the mixed entry gives
\begin{equation}\label{eq:mv7}
 \standdev((R^{(*)}D_0)_{ii})\weakbound r_h H_*\|D_0\|.
\end{equation}
Here homogeneity allows any multiplier, and the adjoint uses the same $y_z$. Gaussian integration by parts in $R=M-M(gV+g^2 m)R$ gives
\[
 \E R-M=g^2M\E(CR),\qquad m-M_{ii}=g^2\E\tau(CRM).
\]
Centre the diagonal of $RM$ in this trace and apply \eqref{eq:mv7}, using $\|M\|\le(g^2H_*)^{-1}$. Thus $|m-M_{ii}|\weakbound r_h^2H_*$, so $H_*\weakbound1$ and $j\gtrsim1$. In particular $j\to J=\pi\rho(E)$ at any fixed regular energy. For each fixed Fourier contraction above, $\|B^{-1}R^{(*)}D_0e_i\|\weakbound\sqrt X$ with overwhelming probability by the high moments. We only take polynomially many such tests.

\subsection{Reflection and the current estimate}\label{sec:mvcur}
Let $R_+=R$, $R_-=R^*$, with $M_+=M$, $M_-=M^*$ and likewise for $C$. For the current calculation replace the Fourier product in Appendix~\ref{sec:planar} by $P=R_\alpha v R_\beta$ and $N=\eta P$ for any two signs. Reflection of the first coordinate about site $i$ changes the sign of $v$ while preserving the disorder law. Hence $\E P_{ii}=0$. For mixed signs the diagonal may be nonzero in a single realisation, so this cancellation is used only after averaging. Cyclicity and normality give the other crucial identity
\begin{equation}\label{eq:mv8}
 \E\tau(N^*N)=\E\tau(NN^*)=\KK(E)/g^2.
\end{equation}
Indeed $R_\alpha^*R_\alpha=R_\beta R_\beta^*=\Im R/\eta$ for either sign. For any multiplier contraction $D_0$, translation and \eqref{eq:mv8} bound the root mean square of $\|ND_0e_i\|$ and $\|N^*e_i\|$ by $\sqrt{\KK}/g$. Apply \eqref{eq:mv6} to the outside resolvent in $N$. The source term is at most $C\eta\delta^{-1/2}\|R_\beta D_0e_i\|$, of root mean square $\weakbound X^{-1/2}$ by the Ward identity. Consequently
\[
 (\E\|B^{-1}ND_0e_i\|^2)^{1/2}
 +(\E\|B^{-1}N^*e_i\|^2)^{1/2}\weakbound1+\sqrt{\KK} .
\]
The Gaussian gradient of $(ND_0)_{ii}$ has norm bounded by
\[
 g\big(\|R_\alpha^*e_i\|_4\|ND_0 e_i\|_4
       +\|N^*e_i\|_4\|R_\beta D_0e_i\|_4\big).
\]
Use the overwhelming-probability estimates on the single resolvents, then \eqref{eq:mv2} and the last mean squares on the product. Restoring homogeneity gives
\begin{equation}\label{eq:mv9}
 \standdev((ND_0)_{ii})\weakbound (r_h/\sqrt X)(1+\sqrt{\KK})\|D_0\|.
\end{equation}
Using the bare resolvent norm on the product here would lose $\sqrt X$.

\paragraph{Closing on the unknown current.}
The derivative of $P$ with respect to $V_i$ is $-g(R_\alpha e_i e_i^*P+Pe_i e_i^*R_\beta)$. Multiply the equation $P=M_\alpha v R_\beta-M_\alpha(gV+g^2m_\alpha)P$ out in rows and integrate by parts. Here $m_+=m$, $m_-=\overline m$. The part with $\E\diag P$ vanishes, giving
\[
 \E P=M_\alpha v\,\E R_\beta+g^2 M_\alpha\E(C_\alpha P)
       +g^2 M_\alpha\E((\diag P) R_\beta).
\]
Subtract $M_\alpha v M_\beta$, multiply by $g^2 v$ and take $\tau$. The first correction is $\E\tau C_\beta R_\beta(g^4 v M_\alpha v M_\beta)$, of size $\weakbound r_h^2$ by \eqref{eq:mv7}. The other corrections are
\[
 X\E\tau C_\alpha N(g^2v M_\alpha),\qquad
 X\E\tau(\diag N)R_\beta(g^2v M_\alpha).
\]
Since $j\gtrsim1$ the multipliers in parentheses are bounded. In the first trace subtract the mean of each diagonal entry of $N(g^2v M_\alpha)$ since $\E C_\alpha=0$. In the second trace use $\E\diag N=0$ to centre $R_\beta(g^2v M_\alpha)$. Apply Cauchy--Schwarz and \eqref{eq:mv7}--\eqref{eq:mv9}. For $T_{\alpha\beta}=g^2\E\tau(vR_\alpha vR_\beta)$ use $4\KK=T_{+-}+T_{-+}-T_{++}-T_{--}$, and similarly for $\KK_M$. This gives
\begin{equation}\label{eq:mv10}
 |\KK-\KK_M|\weakbound \sqrt X r_h^2(1+\sqrt{\KK})
      =g X^{5/2}h^{-1/2}(1+\sqrt{\KK}),\quad
 \KK_M=g^2\tau(v\,\Im M\,v\,\Im M).
\end{equation}
Here $\KK_M\weakbound1$, by $\|\Im M\|\le1/\Gamma$ and the trace bound. An integrated argument avoids any pointwise bound on the unknown $\KK$. Let $\mathrm{reg}$ be the part of $(-4,4)$ at distance at least $h_0$ from $-4,0,4$. Put $A_1=\int_{\rm reg}|\KK-\KK_M|\dd E$. Since $\int_{\rm reg} h^{-1}\dd E=O(\ell)$, Cauchy--Schwarz in \eqref{eq:mv10} gives
\[
 A_1\weakbound gX^{5/2}\left(1+\sqrt{\int_{\rm reg} \KK\dd E}\right)
 \weakbound gX^{5/2}(1+\sqrt{A_1}).
\]
The integral is finite even by the crude resolvent bound at fixed $g$. Since $gX^{5/2}\le Cg^{1-5\gamma/2}$, the quadratic inequality in $\sqrt{A_1}$ gives $A_1=o(1)$ since $1-5\gamma/2>0$.

\subsection{The disorder mean at prescribed times}\label{sec:mvmean}
\paragraph{The coefficient and the omitted levels.}
The density $\nu$ is globally bounded. Indeed the weighted one-coordinate arcsine density is $\sqrt{4-x^2}/\pi$ on $[-2,2]$, and the second coordinate convolves it with a probability density. Thus
\[
 \KK_M=g^2\int \nu(s)
 \frac{\Gamma^2\dd s}{((s-E-g^2\Re m)^2+\Gamma^2)^2}+o(1)
 \longrightarrow \frac{\pi\nu(E)}{2J}=\pi\rho(E)D(E)
\]
at fixed regular $E$ when $X\to\infty$. In fact the squared Lorentzian integrates to $\pi/(2\Gamma)$ and $\Gamma/g^2=j+X^{-1}\to J$. The convolution for $\nu$ is continuous by translation continuity of its bounded continuous compactly supported factor. The integrals are uniformly bounded on the retained energies because $g^2/\Gamma\lesssim1$. Grid error is $O(L^{-1}g^2(\eta^{-3}+\eta^{-2}))$. Thus dominated convergence applies after setting the approximant to zero off the retained set.

On the complementary set, including the exterior of the band, use $\KK\le4Xj$. The integral of $j$ there is $O(h_0\ell+\eta/h_0)$ up to negligible errors. To see this, place around the three critical energies intervals of width a sufficiently large constant times $h_0$. On $\|gV\|\le h_0/4$ in the finite box, ordered eigenvalues shift by at most $h_0/4$. The proportion of free levels near the enlarged intervals is $O(h_0\ell)$, by the density bound and grid-cell enlargement. All remaining eigenvalues leak only $O(\eta/h_0)$ of their Poisson integral into the omitted set. The complement of the norm event has superpolynomially small probability and $\int\tau(\Im R)\dd E=\pi$ for each realisation. Now $Xh_0\ell\to0$ and $X\eta/h_0=g^2/h_0\to0$. This proves
\[
 \int_\R \KK(E)\dd E\ \longrightarrow\ \pi\overline D .
\]

\paragraph{Removing the time average.}
For $m_T(u)=S^{-1}(\E\tau(\dot U_{uT}^*\dot U_{uT}))^{1/2}$ the product rule and unitary invariance give $|m_T(u)-m_T(v)|\le m_T(|u-v|)$. The function extends evenly to negative times. For $0\le w\le b$, square $m_T(w)\le m_T(r)+m_T(w-r)$ and average over $0\le r\le b$. Hence
\[
 \sup_{0\le w\le b}m_T(w)^2\le 6\e\,\av_{1/b}(m_T^2)
 \longrightarrow 12\e b\,\overline D \quad\text{on the right.}
\]
Equation \eqref{eq:mv1} holds for every fixed $a>0$, with limit $2\overline D/a$. The bound at $b=1$ and subadditivity give $m_T(u)\le C(1+u)$. The bound for each fixed $b$ gives asymptotic equicontinuity as $b\downarrow0$ after taking the upper limit along any sequence. Every sequence therefore admits a locally uniformly convergent subsequence. The linear growth bound allows passage through every Laplace integral. Uniqueness of the Laplace transform identifies every subsequential limit of $m_T^2$ as $2u\overline D$. Sum over both directions.

\paragraph{Returning to the lattice.}
In the interaction picture, each order $n$ of the hopping series is bounded in norm by $(4|t|)^n/n!$. A twist derivative costs at most $n$, and the spatial support has radius at most $n$. Paths with $n<L/4$ agree in the centred box and infinite lattice, with twist derivative $\pm\ii x_1$ times the amplitude. The discarded tails are exponentially small for $0\le t\le UT\ll L$. This proves Eq.~\eqref{eq:uncutV} with $M_2^\omega$ replaced by $\Mbar$ in infinite volume.

\subsection{Angular concentration of the outgoing wave}\label{sec:mvangle}
To control the fluctuations in a single sample, use a time horizon $W\ge g^{-2}$, $W\le Cg^{-2-\gamma}$ and take $\eta=1/W$, $X=g^2W$. In the occupation estimates $v$ will denote a test vector and $u$ a resolvent column. Work on dyadic regular energy bands of length $O(h)$ at distance comparable to $h$ from the critical levels. For $h\asymp1$ permit fixed interior bands. Enlarge the bands by small fixed factors when needed.

\paragraph{Angular mass of a forward column.}
Split directions modulo $\pi$ into equal sectors of width $\alpha\asymp g^{2/5}$. For fixed $E$ in a band let $P_j$ be the Fourier projection onto sector $j$ inside the strip $|\Omega-E|\le c h$. Put $u=Re_0$. We claim with overwhelming probability
\begin{equation}\label{eq:mv11}
 \|B_E^{-1}u\|^2\weakbound X,\qquad
 \max_j\|P_j B_E^{-1}u\|^2\weakbound X\,a_h,
 \qquad a_h=g^{1/5}h^{-1/2}.
\end{equation}
The first bound follows from Sec.~\ref{sec:mvlocal} with $D_0=I$. For $P=P_j$, translation and the Ward identity give
\[
 \E\|P B^{-1}u\|^2=\eta^{-1}\Im\tau(PB^{-2}\E R).
\]
Use $\E R=M+g^2M\E(CR)$. On the momentum grid $|B^{-2} M|\weakbound1$ since both $\delta$ and $g^2|m|$ are $O(g^2\ell^C)$ and $\Gamma\gtrsim g^2$. Thus $B^{-2}\Im M=\Gamma B^{-2}|M|^2\weakbound g^2 B^2$. The first term is bounded by $C\ell^C X\alpha/h$ by \eqref{eq:mv3}. The correction has absolute value at most
\[
 X|\E\tau(CR D_1)|\le X\,\standdev(R_{ii})\,\standdev((R D_1)_{ii})
 \weakbound Xr_h^2,\qquad D_1=PB^{-2}M .
\]
Here $D_1$ is a deterministic multiplier and \eqref{eq:mv7} applies after centring. The estimate is made before choosing any random backward input. Both $\alpha/h$ and $r_h^2$ are $O(a_h)$ for $h\gtrsim g^{2/5}$ and $X\lesssim g^{-2/5}$.

\paragraph{From expectation to overwhelming probability.}
The norm $F=\|PB^{-1}R e_0\|$ is locally Lipschitz. In a real unit direction $b$ the derivative is bounded, almost everywhere, by
\begin{align*}
 g\|B^{-1}R\|_{4/3\to2}\,\|\diag(b)R e_0\|_{4/3}
 &\le g\|B^{-1}R B^{-1}\|\,\|B\|_{4/3\to2}\|R e_0\|_4\\
 &\weakbound g X b_h^2\sqrt X=r_h\sqrt X .
\end{align*}
The estimate follows from \eqref{eq:mv2}, \eqref{eq:mv6} and \eqref{eq:mv7}, with a polynomial crude bound elsewhere. The Gaussian moment inequality gives $\|F-\E F\|_p\weakbound r_h\sqrt X$ for each fixed $p$. For the high-probability version use
\[
 r_h/\sqrt{a_h}=g^{2/5}X\lesssim g^{2/5-\gamma}.
\]
Thus any required polynomial failure rate follows by increasing the fixed moment. The expectation bound controls $\E F$ without a union loss, then one takes a union over sectors. The strict exponent is essential to this argument. Smooth the norm at zero if needed.

We need \eqref{eq:mv11} only on an energy mesh of polynomial size. We interpolate the full resolvent column, keeping sharp sector projections off the interpolation step. The backward input below can depend on the sample.

\subsection{The product of the outgoing and backward waves}\label{sec:mvprod}
Let $E,F$ be in regular bands of the same size $h$. Take $u=R(E+\ii\eta)e_0$ on the event \eqref{eq:mv11} and $z=B_F w$ for an arbitrary vector $w$. Products below are pointwise. We claim
\begin{equation}\label{eq:mv12}
 \|u z\|_2^2\weakbound g^{-4/5}h^{-1} X\|w\|_2^2 .
\end{equation}
This estimate, which pairs the outgoing column with a backward wave, is where direction matters.

\paragraph{Off the strips and transverse to one another.}
Write $u=B_E f$, so $\|f\|^2\weakbound X$. If either factor is outside its strip, its multiplier has $2\to4$ norm $\weakbound h^{-1/4}$, and the other has norm $\weakbound b_h$. Thus the squared product costs at most $C\ell^C g^{-1/2}h^{-3/4}$ times $\|f\|^2\|w\|^2$, sufficient for \eqref{eq:mv12}. Inside both strips split each wave by the common angular sectors of Sec.~\ref{sec:mvangle}. Write the corresponding parts as $u_j=B_E f_j$, $z_k=B_F w_k$.

Use circular distance between indices. For all pairs at distance greater than two combined, \eqref{eq:mv4} bounds the squared product norm by $C\ell^C(h\alpha)^{-1}\|f\|^2\|w\|^2$. Explicitly the Fourier coefficient of this sum at $\xi$ is the convolution restricted to the separated pairs. Cauchy--Schwarz places the squared multipliers in \eqref{eq:mv4} and the remaining integral of $|\widehat f(p)|^2|\widehat w(\xi-p)|^2$ sums over $\xi$ to $\|f\|^2\|w\|^2$. This avoids a count of sector pairs.

\paragraph{Almost parallel pairs.}
Expand the squared norm of $\sum_{j\sim k}u_j z_k$, where $\sim$ means distance at most two. For terms indexed by $(j,k)$ and $(l,m)$ with $j,l$ at distance at most eight, bounded overlap and $2ab\le a^2+b^2$ give a bound by a constant times
\[
 \sum_{j\sim k}\|u_j z_k\|_2^2
 \weakbound b_h^4\max_j\|f_j\|_2^2\|w\|_2^2
 \weakbound g^{-4/5}h^{-1} X\|w\|_2^2 .
\]
We used $b_h^4=g^{-1}h^{-1/2}$ and \eqref{eq:mv11}. In all other terms pair each forward piece with the conjugate of the \emph{other} backward piece. Both products are transverse, including under momentum reflection since sectors are modulo $\pi$. Hence
\[
 |\langle u_j z_k,u_l z_m\rangle|
 \le\|u_j\overline{z_m}\|_2\|u_l\overline{z_k}\|_2
 \weakbound (h\alpha)^{-1}\|f_j\|\|w_m\|\|f_l\|\|w_k\|.
\]
Indeed $u_j z_k\overline{u_l z_m}=(u_j\overline{z_m})\overline{(u_l\overline{z_k})}$. The distances $d(j,m)$ and $d(l,k)$ exceed six. Conjugation reflects momentum and preserves sector membership. The sum is bounded using $\sum_{j\sim k}\|f_j\|\|w_k\|\le 5\|f\|\|w\|$. Since $\alpha\asymp g^{2/5}$, this proves \eqref{eq:mv12} with room in the transverse terms. On a single event for the forward column all inequalities were deterministic in $w$. Thus the result holds simultaneously for all $w$, with no net in a high-dimensional vector space.

Applying \eqref{eq:mv2} to both waves without resolving their directions gives the factor $g^{-1}h^{-1/2}$ in place of $g^{-4/5}h^{-1}$. Even on a fixed regular band that loss would restrict the single-sample time window.

\subsection{Occupation estimates and the derivative in the disorder}\label{sec:mvocc}
The following argument strengthens the occupation bound of Appendix~\ref{sec:planar} to accommodate a weight that grows with distance. Let $f$ be a smooth energy cutoff in one band of length $O(h)$, with absolute value bounded by one and derivatives of order $n$ bounded by $C_n h^{-n}$. Choose a real smooth cutoff $\chi$ of the same type equal to one on the support of $f$, still in a regular band. Write $\psi_r=U_r f(H_g)e_0$,
\[
 A_j=\int_0^W|\psi_r(j)|^2\dd r,\qquad
 B_j(v)=\int_{-W}^W |(U_r\chi(H_g)v)_j|^2\dd r .
\]
Set $A_{\rm occ}=\diag(A_j)$. We prove
\begin{equation}\label{eq:mv13}
 \sum_j A_j B_j(v)\weakbound g^{-4/5}X^2\|v\|^2 .
\end{equation}
First fix the midpoints $F$ of bins of width $\eta$ meeting the support of $\chi$. Equations \eqref{eq:mv6} and \eqref{eq:mv12} are available on one good event at all necessary parameters. For \eqref{eq:mv12} take a mesh of spacing $g^{12}$ in $E$ and use $\|R(E)-R(E')\|\le W^2|E-E'|$ and $\|B_F w\|_\infty\weakbound\|w\|$. Use the coarse event at all midpoints $F$. For the forward column the interpolation error in the product norm is $\weakbound W^2g^{12}=o(1)$ for unit $w$. All unions have polynomial size.

\paragraph{Forward estimate.}
Plancherel with damping $\e^{-r/W}$ and \eqref{eq:mv12} give, with $z=B_F w$,
\begin{align*}
 \sum_j A_j|z_j|^2
 &\le C\int_\R\|z\cdot(R(E+\ii\eta) f(H_g)e_0)\|^2\dd E\\
 &\weakbound (h\,g^{-4/5}h^{-1}X+h^{-1})\|w\|^2
 \weakbound g^{-4/5} X\|w\|^2 .
\end{align*}
The first term comes from $f(E)R e_0$. For the remainder use $\|z\|_\infty\weakbound\|w\|$ and integrate $\min(1,|E-\lambda|^2/h^2)/((E-\lambda)^2+\eta^2)$ against $\dd E$ and then the launch spectral probability in $\lambda$. The cancellation of the band length $h$ is important.

\paragraph{Backward estimate and the derivative.}
Let $P_n$ project onto the $n$th energy bin of $H_g$. At a relevant midpoint $F$, any $q=P_n q$ satisfies $\|B_F^{-1}q\|\le2\|B_F(H_g-F-\ii\delta)q\|\lesssim\sqrt\delta\|q\|$ by the coarse inverse. The forward estimate with $w=B_F^{-1}q$ gives $P_n A_{\rm occ}P_n\weakbound \delta g^{-4/5}X P_n$ as forms. In particular this controls both $q_n=P_n\chi(H_g)v$ and $U_r q_n$.

Majorise $\one_{[-W,W]}$ by $C\,\mathrm{sinc}^2(r/(2W))$, $\mathrm{sinc}(z)=\sin(z)/z$. Its Fourier transform is supported on $[-\eta,\eta]$ and zero at the endpoints. In $\sum_{n,m}\langle U_r q_n,A_{\rm occ}\, U_r q_m\rangle$, every frequency is an eigenvalue difference, so only $|n-m|\le1$ survive integration against this weight. Within each bin the same forward bound applies to $U_r q_n$ at every $r$ because this vector stays in the bin. Cauchy--Schwarz across the finitely many neighbours and integration of the majorant cost $CW$. Summing $\|q_n\|^2$ and using $W\delta\weakbound X$ proves \eqref{eq:mv13}.

For a real unit direction $b$ differentiate $\chi(H_g)U_t f(H_g)e_0$. The two filter derivatives cost $Cg/h$ by smooth Fourier calculus (rescale the profiles). Test the propagator term against a unit vector $v$. Duhamel and Cauchy--Schwarz first in time and then in sites bound its magnitude by
\[
 g\sum_j |b_j|\int_0^t|\psi_r(j)|\,|(U_{r-t}\chi(H_g)v)_j|\dd r
 \le g\sum_j |b_j|\sqrt{A_j B_j(v)}\le g\Big(\sum_j A_j B_j(v)\Big)^{1/2}.
\]
As $h\gtrsim g^{2/5}$, duality with \eqref{eq:mv13} now gives
\begin{equation}\label{eq:mv14}
 \sup_{\|b\|=1}\|\partial_b(U_t f(H_g)e_0)\|\weakbound g^{3/5}X,\qquad 0\le t\le W .
\end{equation}

\subsection{The full moment in one sample}\label{sec:mvsample}
Fix $0<\gamma<2/5$ and an integer $U\ge1$. In a dyadic block $s/2\le g\le s$ choose the same $L=2\lceil s^{-100}\rceil$ throughout. Cover $g^{-2}\le T\le g^{-2-\gamma}$ by dyadic $T_0\le T\le2T_0$ intersecting $[s^{-2},(s/2)^{-2-\gamma}]$. Put $W=8UT_0$, $X=g^2 W\ge1$, $S_0=\sqrt{T_0}/s$. On centred representatives use the diagonal position weight
\[
 \mathsf{R}_{xx}=\min(|x|,100W)/S_0,\qquad \|\mathsf{R}\|_\infty\lesssim_U\sqrt X .
\]
For each fixed $0\le t\le W$ consider the real norm $F(g,t)=\|\mathsf{R} U_t e_0\|$. The cap includes the full propagation cone. In the hopping series the error from orders above $100W$ is exponentially small even with one distance factor. Torus wraparound costs still less. Thus the norm agrees with $\sqrt{M_2^\omega(t)}/S_0$ up to a deterministic vanishing error.

\paragraph{Removing the singular energies.}
Choose a smooth partition with $O(\ell)$ regular bands as in Sec.~\ref{sec:mvocc}, summing to one away from $O(h_0)$ neighbourhoods of the three critical energies inside the band. Use comparable-width enlarged supports and retain only distances $\gtrsim h_0$. One may take $h_0=s^{2/5}$ throughout the block and fix the partition. We take nonnegative cutoffs with sum at most one. If $f_*$ is their sum, the omitted vector obeys, with overwhelming probability,
\[
 \|(1-f_*(H_g))e_0\|\weakbound \sqrt{h_0}+g/h_0 .
\]
Indeed for $A$ the assertion follows from the free grid mass. The difference in operator norm is $\weakbound g/h_0$ by summing the Fourier perturbation estimates for the cutoffs of width $h\gtrsim h_0$ with $\max_x|V_x|\le C\ell$. Since $U_t$ is unitary, multiplying by the detector gives an error $\weakbound \sqrt X(\sqrt{h_0}+g/h_0)=o(1)$, also in each fixed $L^p$. This removal uses the ballistic cap only on the small excluded vector.

\paragraph{One sample for every sequence.}
For the norm with $f_*$ inserted use \eqref{eq:mv14}, the triangle inequality and Gaussian concentration, with the crude polynomial derivative on the exceptional set. Hence for every fixed $p\ge2$
\[
 \|F-\E F\|_p\weakbound g^{3/5}X^{3/2}+\sqrt X(\sqrt{h_0}+g/h_0)
 \lesssim_{p,U,\gamma} s^{c_\gamma}
\]
for any $0<c_\gamma<(2/5-\gamma)/2$. Apply the gradient inequality to the regularised real scalar norm, then remove the regularisation. This uses the supremum over real unit directions, so there is no dimension factor. For the complement of the good event one can use the crude deterministic derivative bound $C\sqrt X\,g(W+1/h_0)\ell^C$.

Mesh $g,t$ at $s^{10}$ in each block. There are $O(s^{-9})$ coupling values and $O_U(s^{-12-\gamma})$ times per block, hence fewer than $C_{U,\gamma} s^{-24}$ points including all dyadic $T_0$. Choose $p c_\gamma/2>26$. Markov and Borel--Cantelli give eventual uniform errors $\le s^{c_\gamma/2}$ on the meshes. Interpolate the unfiltered norm and its expectation using $C\sqrt X[(4+gV_*)|\Delta t|+WV_*|\Delta g|]$ with $V_*=\max|V_x|$, eventually $O(\ell)$ almost surely, with $\|V_*\|_p=O_p(\ell)$ as well.

Finally $\E F^2-(\E F)^2=o(1)$ uniformly and $\E F^2$ stays bounded along the required sequences by the mean estimate of Sec.~\ref{sec:mvmean}, since $S/S_0\in[1,2\sqrt2]$ and $W/T\le8U$. In particular $|F^2-\E F^2|\le |F-\E F|(|F-\E F|+2\E F)+\Var F=o(1)$ along these sequences, uniformly for $0\le t\le UT$. Rescaling by $(S_0/S)^2$ and intersecting over integer $U$ and countably many exponents increasing to $2/5$ prove Eq.~\eqref{eq:uncutV}. Intersect this event with the one for Eq.~\eqref{eq:uniformV}. Failure of uniformity over a nonempty window $b(g)\le g^2T\le g^{-\gamma}$ would furnish a violating sequence. This completes the proof of Theorem~\ref{thm:planar}. \hfill$\square$

Three estimates require the strict inequality $\gamma<2/5$. With $\Delta=2/5-\gamma$, the integrated current error, the regular part of the detector fluctuation and the excluded spectral component are bounded, up to logarithms, by $g^{5\Delta/2}$, $g^{3\Delta/2}$ and $g^{\Delta/2}$ respectively. All three powers disappear at $\gamma=2/5$. We assert the limit for each fixed exponent below that endpoint.

\subsection{Uniform radii and quantiles}\label{sec:quantilerad}
On the event of Theorem~\ref{thm:planar} take $f=1$ and $0<u_0\le u\le U$. At radius $rS$, $S=\sqrt T/g$, the limiting exterior probability is
\begin{equation}\label{eq:surv}
 H(u,r)=\Psi(r/\sqrt u)=\int_{\mathcal B}\rho(E)\exp\!\left(-\frac{r^2}{4uD(E)}\right)\dd E .
\end{equation}
This function is jointly continuous and decreases strictly from one to zero in $r$. For each fixed radius, sandwich the indicator by two continuous cutoffs. The limiting mass of the intervening band tends to zero uniformly in $u$ by continuity. This also works at zero since the limiting distributions have no atom there. Take a finite mesh up to a common large radius, then use monotonicity between points and $H(U,r)\to0$ in the tail. Consequently
\[
 \sup_{u_0\le u\le U,\ r\ge0}|F^\omega_{uT}(rS)-H(u,r)|\to0 .
\]
Taking $u=1$ and arguing by a violating sequence proves Eq.~\eqref{eq:radialmain}. The same convergence holds after pooling over disorder by bounded convergence.

Let $Q_p^\omega(t)$ be the least radius containing a fraction $p$ and let $\Psi(q_{1-p})=1-p$. The inverse of the limiting radial distribution is uniformly continuous on compact subintervals of $(0,1)$. Bracket a given $p$ by $p\pm\delta$ and then send $\delta$ to zero. For every $0<p_0<p_1<1$,
\[
 \sup_{u_0\le u\le U,\ p_0\le p\le p_1}
 \left|\frac{Q_p^\omega(uT)}{S}-\sqrt u\,q_{1-p}\right|\to0 .
\]
In particular the same sample controls both ends of every annulus. A supremum over all measurable spatial sets would fail even at a fixed time since the rescaled lattice is countable.

\subsection{An annulus of maximal contrast}\label{sec:optim}

For the matched Gaussian $G=\mathcal N(0,2\overline D I_2)$, $\overline D=\int\rho D$, the squared radius has exponential density of mean $4\overline D$. Conditional on $E$, the corresponding mean for the mixture is $4D(E)$. Thus the ratio of the two squared-radius densities at $u>0$, mixture over Gaussian, is
\begin{equation}\label{eq:likelihood}
 L(u)=\int_{\mathcal B}\rho(E)\frac{\overline D}{D(E)}
 \exp\!\left[u\left(\frac{1}{4\overline D}-\frac{1}{4D(E)}\right)\right]\dd E.
\end{equation}
The explicit formula below shows that $D$ is bounded, positive almost everywhere and nonconstant. Hence $L$ is finite and strictly convex on $(0,\infty)$. As $u\downarrow0$ the lower limit exceeds one by Fatou's lemma and strict Jensen, allowing an infinite limit. Positive mass where $D>\overline D$ gives $L(u)\to\infty$ at the other end. Normalisation forces $L<1$ somewhere. Consequently $L=1$ has exactly two solutions $r_1^2<r_2^2$.

The two position laws have the same uniform conditional angle. The set where the Gaussian density exceeds the mixture density is therefore $B_*=\{y:r_1<|y|<r_2\}$. For every Borel set $B$,
\[
 |G(B)-\mathcal P(B)|\le G(B_*)-\mathcal P(B_*),
\]
by integrating the positive or negative part of the density difference. The right side is the total variation distance in the supremum-over-events convention. This is an optimisation over two specified limiting laws, without any claim of total variation convergence of the finite-time lattice measurements.

\subsection{Square-lattice quadrature}
For $x=|E|/4$ and $m_*=1-x^2$ let $\mathrm K,\mathrm E$ denote complete elliptic integrals with parameter $m_*$, using integrands $(1-m_*\sin^2 u)^{\mp1/2}$ on $[0,\pi/2]$. Then
\[
 \rho(E)=\frac{\mathrm K(m_*)}{2\pi^2},\qquad
 \nu(E)=\frac4{\pi^2}\big(\mathrm E(m_*)-x^2\mathrm K(m_*)\big).
\]
The first identity follows by convolving the two arcsine densities $1/(\pi\sqrt{4-y^2})$. For $E>0$ the four roots in the denominator are $-2,E-2,2,E+2$ and integration runs between the middle pair. The substitution $\sin^2 u=4(y-E+2)/((4-E)(y+2))$ gives the displayed parameter. For the second identity, integration by parts in momentum gives $\nu'=-E\rho/2$. Differentiate the formula and use $\nu(4)=0$. Reflection gives the negative half.
In particular $D$ extends continuously by zero at $0,\pm4$. Weighting by the squared full gradient in place of the first component doubles $\nu$ and requires $4\pi\rho^2$ in the denominator of Eq.~\eqref{eq:Dmain}. The component convention gives
\[
 \overline D\simeq2.45898716,\quad r_1\simeq1.87693384,\quad r_2\simeq5.34914122,\quad
 G(B_*)-\mathcal P(B_*)\simeq0.06493073 .
\]
The numbers follow by solving Eq.~\eqref{eq:likelihood} at level one and integrating Eq.~\eqref{eq:Phi}. All comparisons in this appendix are dimensionless in units of $S$.

\subsection{All cuts, including the full moment}\label{sec:quantiles}
For a probability law of $R_t$, Tonelli's theorem gives
\[
 \frac{\E[wR_t^2]}{S^2}=\int_0^\infty \E[w\one_{\{R_t^2>uS^2\}}]\dd u.
\]
For each admissible $w$ the integrand is at least $[\Pr(R_t^2>uS^2)-\varepsilon]_+$. For $0<\varepsilon<1$, take $w=1$ strictly below a $(1-\varepsilon)$-quantile and zero strictly above it, splitting the atom at the quantile to keep exactly $1-\varepsilon$. At $\varepsilon=0$ and $1$ use $w=1$ and $0$, respectively. This attains all the lower bounds simultaneously and proves Eq.~\eqref{eq:layer}, even when the uncut law has infinite second moment.

Fix $0<\varepsilon<1$ for the first four rows of Table~\ref{tab:law}. For Theorem~\ref{thm:current} the exterior at each speed $v>0$ eventually has mass below $\varepsilon$, hence $M_{2,\varepsilon}/t^2\le v^2$ eventually. Send $v\downarrow0$. For Theorem~\ref{thm:line} let $\varepsilon<b<\|P_{\ac}\psi_0\|^2$. Some speed $v>0$ has $F_t(vt)>b$ eventually. Otherwise choose increasing $t_n\to\infty$ with $F_{t_n}(t_n/n)\le b$ and set $r(t)=t/n$ on $[t_n,t_{n+1})$, contradicting Theorem~\ref{thm:line}. The retained coefficient is at least $v^2(b-\varepsilon)$ eventually. For Theorem~\ref{thm:chains} the probability beyond $t^{1/4}$ vanishes, so the retained contribution is eventually at most $t^{1/2}$. For Theorem~\ref{thm:annulus}, removal of at most $\varepsilon$ leaves at least $(p-\varepsilon)_+$ in the shell.

For the planar law, fix a sample in the common event for Eqs.~\eqref{eq:samplemain} and \eqref{eq:uncutV}. Take any admissible sequence with $T=t$, $u=1$, $S=\sqrt t/g$, and put
\[
 H_{g,t}(z)=F_t^\omega(S\sqrt z),\qquad
 H(z)=\Psi(\sqrt z),\qquad z\ge0 .
\]
By Eq.~\eqref{eq:radialmain}, $H_{g,t}\to H$ pointwise. The area under $H_{g,t}$ is $g^2M_2^\omega(t)/t$. By Eq.~\eqref{eq:uncutV} it tends to $4\overline D=\int_0^\infty H(z)\dd z$. Now $\min(H_{g,t},H)\le H$ and $H$ is integrable, so dominated convergence gives
\begin{equation}\label{eq:areaV}
 \|H_{g,t}-H\|_1=\int_0^\infty H_{g,t}\dd z+
 \int_0^\infty H\dd z-2\int_0^\infty\min(H_{g,t},H)\dd z\longrightarrow0 .
\end{equation}
At every height $\varepsilon$ the operation $x\mapsto[x-\varepsilon]_+$ has Lipschitz constant one. Equations~\eqref{eq:layer} and \eqref{eq:K} therefore imply
\[
 \sup_{0\le\varepsilon\le1}
 \left|\frac{g^2}{t}M_{2,\varepsilon}(t)-K(\varepsilon)\right|
 \le \|H_{g,t}-H\|_1 .
\]
A violation of Eq.~\eqref{eq:allcuts} would give a sequence contradicting Eq.~\eqref{eq:areaV}. For the pooled law replace $F_t^\omega$ by $\Fbar_t$ from the start. Bounded convergence gives the pointwise limit and the disorder-mean estimate of Sec.~\ref{sec:mvmean} gives the area limit directly. This proof keeps pooling and ranking in the prescribed order.

There is a unique $q_\varepsilon>0$ with $\Psi(q_\varepsilon)=\varepsilon$ for $0<\varepsilon<1$. Integration gives
\begin{equation}
 K(\varepsilon)=\int_{\mathcal B}4D(E)\left[1-\e^{-q_\varepsilon^2/(4D(E))}\right]\rho(E)\dd E
     -\varepsilon q_\varepsilon^2 .
\end{equation}
At $\varepsilon=0.01$, $q_\varepsilon\simeq7.28616$. The complementary contribution has a useful direct evaluation,
\begin{equation}\label{eq:outerV}
 4\overline D-K(\varepsilon)=\int_{\mathcal B}
 \left(4D(E)+q_\varepsilon^2\right)
 \e^{-q_\varepsilon^2/(4D(E))}\rho(E)\dd E .
\end{equation}
At a one per cent cut the two contributions are $9.17223833$ and $0.66371031$ to the indicated precision. By Eq.~\eqref{eq:allcuts}, their sum is the limit of the scaled physical moment. Division by $4\overline D>0$ gives the shares in Fig.~\ref{fig:trim}(d).

Continuity of $K$ on $[0,1]$ follows from dominated convergence in Eq.~\eqref{eq:K}. For any choice $\varepsilon\to0$ along the window, the scaled loss thus tends to zero, uniformly in time. This also bounds the loss from discarding \emph{any} set of that probability, since discarding the farthest detections maximises it. The denominator in the lost share stays bounded away from zero in scaled units. The argument holds in each sample on the common event and permits both $t$ and $\varepsilon$ to depend on it.

\subsection{Convergence in quadratic Wasserstein distance}\label{sec:Wtwo}
For $f=1$ let $\mu_{g,T,u}^\omega$ be the law of $X_{uT}/S$ and let $W_2^2$ be the infimum of the mean squared separation over couplings of two probability laws. On the same event,
\[
 \sup_{0\le u\le U}W_2(\mu_{g,T,u}^\omega,\mathcal P_u)\longrightarrow0 .
\]
The same conclusion holds for the pooled law. Indeed, along a putative violating sequence pass to $u_n\to u_*\in[0,U]$. Both laws converge weakly to $\mathcal P_{u_*}$ by Eq.~\eqref{eq:samplemain} and the representation $\sqrt u\,Y$ of the limiting mixture. Their second moments converge to $4u_*\overline D$ by Eq.~\eqref{eq:uncutV} and Eq.~\eqref{eq:mixture}.

For completeness, convergence of the second moments and of the bounded tests $|x|^2\wedge B$ gives uniform integrability along this sequence. Indeed, $|x|^2\le2(|x|^2-B)_+$ on $|x|^2>2B$. The integral of the right side converges for fixed $B$ to the corresponding integral under $\mathcal P_{u_*}$, which vanishes as $B\to\infty$. Divide a large square into finitely many cells of diameter at most $\delta$ with boundaries of zero limiting mass. Match the common mass of the two laws in each cell at cost at most $\delta^2$ in total. The unmatched mass inside the square tends to zero by weak convergence. Couple the remainders arbitrarily, using $|x-y|^2\le2|x|^2+2|y|^2$ and the tail bound. Letting the square grow and $\delta\downarrow0$ contradicts the supposed violation, including when $u_*=0$. This is a statement about the marginal laws of single measurements. It assigns no joint law to measurements at different times.

\section{Reproducing the figures}\label{sec:figure}

The proofs do not rely on the numerical results. In Fig.~\ref{fig:two} let
$p_t(\ell)=\Pr(R_t=\ell)$ for $\ell=0,1,\ldots$. Sum $p_t(\ell)$ and
$\ell^2p_t(\ell)/M_2(t)$ over the same radii $\ell>\sqrt{32t}$ to obtain the two exterior fractions. In (c) use the ensemble law before normalising. All four panels use $t=j/8$, $1\le j\le1024$. The maps extend to 268 sites on each side. We compute the sums over the full numerical range through $\ell=448$, including radii outside the frame. At the final time the strict inequality excludes $\ell=64$. Both colour scales interpolate in the logarithm of the weight and saturate below $4\times10^{-5}$ and above $0.08$.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
At $t=128$ & $\Pr(R_t>64)$ & Exterior share of $M_2$ & $M_2$\\
\midrule
(a) Free line              & $83.72\%$ & $99.30\%$ & $32768.00$\\
(b) One binary sample      & $0.07\%$  & $2.73\%$  & $132.15$\\
(c) Stationary clean chains & $0.32\%$  & $84.55\%$ & $85.01$\\
(d) Symmetric random walk & $5.95\times10^{-10}\%$ & $3.06\times10^{-8}\%$ & $84.47$\\
\bottomrule
\end{tabular}
\end{center}

\noindent For the walk the two entries are percentages, corresponding to fractions $5.95\times10^{-12}$ and $3.06\times10^{-10}$. Figure~\ref{fig:rare}(c) instead holds the removed probability fixed.

\subsection{The two connected lines}\label{sec:freebessel}
For the free line write
\[
 c_j(t)=\frac1{2\pi}\int_{-\pi}^{\pi}
 \e^{\ii kj-2\ii t\cos k}\dd k=(-\ii)^{|j|}J_{|j|}(2t),\qquad
 g_\ell=2-\one_{\{\ell=0\}}.
\]
The identity follows by expanding
$\exp[-\ii t(\e^{\ii k}+\e^{-\ii k})]$ and retaining the constant
Fourier coefficient. The resulting sum for $J_m(2t)$ is
$\sum_{a\ge0}(-1)^a t^{2a+m}/[a!(a+m)!]$ for $m\ge0$.
Thus $p_t(\ell)=g_\ell|c_\ell(t)|^2$.

For Fig.~\ref{fig:two}(b) use the supplied list of 801 signs in order from $-400$
through $400$, multiply it by $0.70$, and diagonalise the open tridiagonal
matrix with off-diagonals one. The list is reproduced by NumPy's
\texttt{Generator(PCG64(1426))} drawing 801 independent choices from
$(-1,1)$ with equal probabilities. The stored list fixes the sample.
Propagate $\delta_0$ by multiplying each eigencomponent by $\e^{-\ii tE}$
and sum the position probabilities at equal absolute distances.
A separate sparse matrix exponential on the central 711 sites checks
sensitivity to the box and method.

Figure~\ref{fig:escape} uses the free Bessel kernel and propagation on the open line segment $[-256,256]$ with a central launch and the central part of the same binary pattern. The maps show $|x|\le144$ with time steps of $1/16$. The exterior probabilities at integer times use all $|x|>t$. Changing the box radius to 400 changes individual site probabilities in the overlap by less than $2\cdot10^{-10}$. Figure~\ref{fig:kernel} plots analytic functions.

\paragraph{Effect of the open ends.}
The 801-site calculation also admits a bound uniform over all extensions
of the sample beyond the displayed box. Let $L=400$ and let $u^L_s$ be the
open-box state, extended by zero. Conjugating the finite matrix by
$\e^{\pm X}$ leaves its real diagonal unchanged and multiplies the two
shifts by $\e$ and $\e^{-1}$ in opposite orders. The imaginary part of
either conjugated matrix has norm at most $2\sinh 1$, since it is
$\pm(\sinh 1)(S-S^*)/\ii$ for a truncated unit shift $S$. Differentiating
the squared norm of the weighted evolution and integrating yields
$\|\e^{\pm X}u^L_s\|\le\exp(2s\sinh 1)$ for $s\ge0$. Each endpoint
amplitude is therefore at most $\exp(2s\sinh 1-L)$.

In Duhamel's formula comparing with the full state $u_t$, the only forcing
terms are these two amplitudes at the adjacent exterior sites.
Equation~\eqref{eq:position} bounds the position norm after propagation
from either such site for time $t-s$ by $L+1+2(t-s)$. Consequently
\[
 \|u_t-u^L_t\|\le\delta_t,\qquad
 \|X(u_t-u^L_t)\|\le(L+1+2t)\delta_t,\qquad
 \delta_t=2t\exp(2t\sinh 1-L).
\]
The weighted integral can first be taken with clipped position and then
passed to the limit. For $0\le t\le128$, the two bounds are below
$2.3\cdot10^{-41}$ and $1.5\cdot10^{-38}$ respectively. These control
the boundary error in exact arithmetic for the stored draw.

\subsection{All lengths in the chain panel}
With $h=n+1$, write $C_j=\sum_{k\in\Z}c_{j+2hk}(t)$.
The odd extension of a point source across both ends is periodic with
period $2h$. Restricting its evolution to $1\le x\le n$ gives the kernel
$C_{x-y}-C_{x+y}$, since it vanishes at $0,h$ and starts at $\delta_y$.
Equivalently $C$ is the inverse discrete Fourier transform of
$\exp[-2\ii t\cos(2\pi k/(2h))]$ for $0\le k<2h$. A uniform source gives
\begin{equation}\label{eq:images}
 p_{n,t}(\ell)=\frac{g_\ell}{n}
       \sum_{y=1}^{n-\ell}|C_\ell-C_{2y+\ell}|^2,\qquad 0\le\ell<n .
\end{equation}
Here $g_\ell$ counts both orientations when $\ell>0$. The expression is
zero for $\ell\ge n$.

Use \eqref{eq:images} for $n\le R=448$. For $n>R$ truncate the
\emph{free kernel} to $|j|\le R$. The two sets of reflected images no
longer overlap, and $C_\ell=c_\ell$ for $0\le\ell\le R$.
In the list $2y+\ell$, each retained distance
$j=\ell+2,\ell+4,\ldots\le R$ occurs twice after reflection, once at
$j$ and once at $2h-j$. Expanding the square gives the truncated law
$A_\ell+B_\ell/n$, where
\begin{align*}
 A_\ell&=g_\ell|c_\ell|^2,\\
 B_\ell&=g_\ell\left[-\ell|c_\ell|^2+
 2\!\!\sum_{\substack{\ell<j\le R\\j-\ell\ {\rm even}}}\!\!|c_j|^2
 -4\Re\!\left(\overline{c_\ell}
 \!\!\sum_{\substack{\ell<j\le R\\j-\ell\ {\rm even}}}\!\!c_j\right)\right].
\end{align*}
No retained image contributes at $\ell>R$. With the Hurwitz zeta function
$\zeta(s,a)=\sum_{k\ge0}(a+k)^{-s}$, the ensemble law to this accuracy is
\begin{equation}\label{eq:tail}
 \frac1{\zeta(2)}\left[
 \sum_{n=1}^R\frac{p_{n,t}(\ell)}{n^2}+
 A_\ell\zeta(2,R+1)+B_\ell\zeta(3,R+1)\right].
\end{equation}
This includes chains of arbitrarily large length.

\paragraph{Truncation versus numerical precision.}
Shifting the Fourier contour by $\ii\operatorname{sgn}j$ gives
$|c_j(t)|\le\exp(2|t|\sinh 1-|j|)$, as the vertical edges cancel by
periodicity. For any fixed launch $y$, an omitted index can occur at most
once in each image family as $x$ runs through the chain. Its absolute
index is at least $|x-y|$ in either family. The column error, unweighted
or weighted by $|x-y|$, is therefore bounded in $\ell^2$ by its $\ell^1$
bound
\[
 \epsilon_k=4\sum_{j>R}j^k\exp(256\sinh 1-j),\qquad k=0,1.
\]
At $R=448$ these are below $3\cdot10^{-64}$ and $1.4\cdot10^{-61}$,
respectively. Restricting to an exterior set can only reduce either norm.
The corresponding squared-norm errors are bounded by
$(2+\epsilon_0)\epsilon_0$ and $(4|t|+\epsilon_1)\epsilon_1$, by
\eqref{eq:envelope} applied at each launch. These bounds cover the
analytic truncation alone. Floating-point errors are larger.

\paragraph{Checks.}
The accompanying scripts compare \eqref{eq:images} with direct sine
propagation for every $1\le n\le448$ at $t=128$. They also recover the
two tail coefficients for each unnormalised observable from pairs of
longer sine calculations at $n=449,533,601$. In the first three rows of the table, the two exterior fractions agree with separate calculations to within $10^{-10}$ in absolute probability. For the walk in Fig.~\ref{fig:two}(d) we use the Bessel law given below at all 1,024 times. As a check, write the displacement as the difference of independent Poisson counts of mean $ct/2$ each. Direct summation over count pairs with both counts below 240 reproduces both exterior fractions to relative error below $10^{-10}$ on this grid. We sum the exterior terms directly to retain the small probabilities.
These computations do not establish an asymptotic law or an error bound
uniform in time.

\subsection{The three-dimensional detector in Fig.~\ref{fig:shell}}
We solve Eq.~\eqref{eq:model-anderson} from the central site of an open cube in $d=3$. Each site couples to its six nearest neighbours in the bulk. In the disordered calculation $\lambda=1$ and the independent static $\omega_x$ are uniform on $[-1,1]$. We reuse 16 independent realisations at all 39 observation times, extending each by independent sites as the box grows. The side lengths are 177 at integer times $1$ through $32$, 305 at $t=40,48,56$, and 389 at $t=64,76,88,100$. We sum over $4t<|x|^2\le36t$ without filtering in energy or averaging in time.

For $\lambda=0$ the infinite-lattice probability is $\prod_{i=1}^3 J_{x_i}(2t)^2$. This also explains why the clean shell empties so rapidly. In the one-dimensional integral of Sec.~\ref{sec:freebessel}, the phase $(j/t)k-2\cos k$ has uniformly nondegenerate stationary points for $|j|\le6\sqrt t$ and sufficiently large $t$. Stationary phase gives $|J_j(2t)|=O(t^{-1/2})$ uniformly there. Each site contributes at most $O(t^{-3})$, and the shell contains $O(t^{3/2})$ sites.

We evaluate the disordered amplitudes by expanding $\e^{-\ii tH_\lambda}$ in $T_n(H_\lambda/\alpha)$ with $\alpha=6+|\lambda|$ and coefficients $(2-\delta_{n0})(-\ii)^n J_n(\alpha t)$. We truncate after the last coefficient of magnitude above $2\times10^{-16}$ in a table extending more than 200 orders past the largest argument. The maximum degree is 795. At $t=100$ the largest deviation of total probability from unity is below $1.4\times10^{-14}$ without renormalisation. In two matched realisations, increasing the side from 389 to 453 and adding 24 orders changed the four late shell probabilities by less than $10^{-12}$. The corresponding radial laws at $t=100$ differed by less than $4.2\times10^{-6}$ in total variation.

At $t=100$ the mean shell probability is $0.40553$ with standard error $0.00133$. Pointwise 95\% intervals use a Student multiplier with 15 degrees of freedom and describe sampling uncertainty across realisations. The radial bins exclude their lower endpoint and include their upper endpoint, with the origin in the first bin. For display we draw 180,000 positions from the clean law and 11,250 from each disordered realisation, then project orthographically. Both panels use the same nonlinear scale for projected point counts. All reported probabilities use the site sums.

\subsection{Equal probability cuts in Figs.~\ref{fig:rare} and \ref{fig:trim}}
Use the chain calculation above at $t=0.5,1,\ldots,128$. For the walk use
$p_t(\ell)=(2-\delta_{\ell0})\e^{-ct}I_\ell(ct)$, with $I_\ell$ the modified Bessel function. This follows by Fourier inversion of the characteristic function in Appendix~\ref{sec:chains}. The sum through $\ell=448$ reproduces $ct$ within $10^{-10}$ on this grid. At $t=128$ the chain probability above 64 is $0.00315605657$. Accumulating the radial probabilities and their squared-radius weights from the outside inward gives the removed shares $0.84549504$ and $0.03354079$ for chains and walk. For the walk this removes all outcomes beyond 27 sites and about $27.24\%$ of the weight at 27. Linear interpolation in cumulative probability implements the fractional tie. An independent evaluation sums Eq.~\eqref{eq:layer} between successive squared radii. At the one-percent cut the surviving contributions are $4.01955$ and $77.29633$. Those are unnormalised second moments.

\subsection{Equilibrium occupation and field switch in Fig.~\ref{fig:response}}
Use clean chains and the weights $\pi_n$ at $s=1$ in Appendix~\ref{sec:field}. For panel (a) fill all levels of energy at most zero. At $F=0.2,0.6$ diagonalise $H_n-FX$ through $n=520$ and use the sine transform to put the initial projector $P$ in the tilted basis. Conservation of tilted energy and integration by parts reduce the response to the change of position. An unordered pair $i<j$ of tilted levels with gap $\Delta$ contributes
\[
 -\frac{2\eta P_{ij}X_{ij}}{nF}\frac{\Delta^2}{\eta^2+\Delta^2}
\]
to the current per unit field. Direct evaluation with the current operator at $n=5,14,23,66$ agrees within $10^{-12}$ at the check times. The initial occupation minimises the original energy at its rank, so the energy change is nonnegative. Use the smaller rank of the occupied and empty spaces, $\|H_n\|\le2$, $\|J\|\le2$ and $\Tr J=0$ to bound the energy change per site by two and the current by one. The omitted contribution is bounded by the length tail probability times $\min(1/|F|,2\eta/F^2)$, with a separate absolute bound for discarded small pair terms.

For the linear response use the kernel $\eta/(\eta^2+\Delta^2)$ on the weights $2|J_{ab}|^2/(n\Delta)$ of positive gaps straddling the cut. Retain lengths through $400\,000$ and odd separations $r\le15$. For each logarithmic frequency bin use both endpoint values of the decreasing kernel. The remaining weight on each chain is fixed by the sum rule in Appendix~\ref{sec:field}. For a pair crossing the band centre, the sine of the mean angle is at least $1/\sqrt{2}$, whence the first omitted gap is at least $2\sqrt{2}\cdot17/(n+1)$. Longer chains contribute at most their total probability divided by $\eta$. Shading in Fig.~\ref{fig:response}(a) covers truncation and binning in exact arithmetic. It carries no interpretation as sampling uncertainty or certified floating-point error.

For panel (b) compute the clean-chain window sum at $N=4096$ with the original length probabilities. At the 41 values of $\mu$ from $-1.86$ to $1.86$ the maximum absolute discrepancy from the finite-cutoff scaling formula in Appendix~\ref{sec:field} is below $0.0005$. Every second point is displayed.

\subsection{The planar plots in Figs.~\ref{fig:planar} and \ref{fig:trim}}
The two-dimensional panels evaluate Eqs.~\eqref{eq:mixture}, \eqref{eq:Phi} and \eqref{eq:K}. They are predictions of the limiting law. For the energy integral use $|E|/4=\sin^4(\pi v/2)$ with $0<v<1$ and Gauss--Legendre integration. Increasing the order from 842 to 1236 changes the reported crossing radii, probabilities and retained coefficients by less than $10^{-9}$. Adaptive quadrature in $|E|/4$ checks the same quantities. Integrating half the absolute radial density difference gives the same contrast as the annulus calculation. Figure~\ref{fig:planar}(c) plots area density on a finite logarithmic colour scale using an even grid of pixel centres away from the origin. Panel (d) shows radial density, which includes the factor $2\pi r$. The probabilities come from quadrature over energy.

For panel (e) invert $\Psi$ at tail fractions $0.90$, $0.50$, $0.10$ and $0.01$ and multiply the radii by $\sqrt u$. For panel (f) use $\Psi(r_1/\sqrt u)-\Psi(r_2/\sqrt u)$ for fixed circles and $\Psi(r_1)-\Psi(r_2)$ for moving circles. The plots sample $1/4\le u\le4$ at 601 points. Separate adaptive quadrature checks all four quantiles and the fixed-circle mass at 13 equally spaced times to within $10^{-9}$. These panels involve no truncation of a finite-disorder simulation.

In Fig.~\ref{fig:trim}(d) the chain shares follow from Theorem~\ref{thm:chains} at fixed cut $0.01$. For the plane divide $K(0.01)$ and the integral in Eq.~\eqref{eq:outerV} by $4\overline D$. As an independent check, convolve the two one-dimensional arcsine densities directly, inserting the velocity factor $4-x^2$ in the first coordinate for $\nu$. The two evaluations of the full and partial moments agree within $10^{-9}$.

\par\bigskip
\renewcommand{\bibfont}{\fontsize{9pt}{10.45pt}\selectfont}
\begingroup\linespread{0.942}

\endgroup
\end{document}